\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Relativistic Landau--Lifshitz (1941) Equation Holds on the Slow Manifold for Spinless Extended Charges},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]

\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Ues}{U_{\mathrm{es}}}
\newcommand{\mHF}{m_{\mathrm{HF}}}
\newcommand{\mobs}{m_{\mathrm{obs}}}
\newcommand{\meff}{m_{\mathrm{eff}}}
\newcommand{\Dtrans}{D_{\mathrm{trans}}}
\newcommand{\Ktrans}{K_{\mathrm{trans}}}
\newcommand{\Ltrans}{L_{\mathrm{trans}}}
\newcommand{\Ntrans}{\mathbf{N}_{\mathrm{trans}}}
\newcommand{\Rtrans}{R_{\mathrm{trans}}}
\newcommand{\Drot}{D_{\mathrm{rot}}}
\newcommand{\MBW}{\mathcal{M}_{\mathrm{BW}}}
\newcommand{\taurad}{\tau_{\mathrm{rad}}}
\newcommand{\taumax}{\tau_{\max}}
\newcommand{\ggap}{\gamma_{\mathrm{gap}}}
\newcommand{\bv}[1]{\boldsymbol{#1}}
\newcommand{\rf}{\mathrm{rf}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\ret}{\mathrm{ret}}
\newcommand{\self}{\mathrm{self}}
\newcommand{\free}{\mathrm{free}}
\newcommand{\LL}{\mathrm{LL}}
\newcommand{\ALD}{\mathrm{ALD}}
\newcommand{\Abr}{\mathrm{Abr}}
\newcommand{\coh}{\mathrm{coh}}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\HS}{\mathrm{HS}}

\title[Relativistic Landau--Lifshitz Equation on the Spinless Slow Manifold]{The Relativistic Landau--Lifshitz (1941) Equation Holds on the Slow Manifold for Spinless Extended Charges}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25936606}{January 4, 2027, 00:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ZKPFX.SMMDL}{mathpreprints.org/ZKPFX.SMMDL}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Deriving a causal, runaway-free radiation-reaction equation with rigorous error bounds directly from coupled 3+1D relativistic Maxwell--Lorentz electrodynamics has remained open in the Lorentz-covariant regime since Dirac (1938), Landau and Lifshitz (1941), and Spohn (2004). Existing global stability and center-manifold convergence theorems apply only to the non-covariant lab-rigid Abraham model ($4/3$ mass paradox), whereas covariant studies yield conditional local well-posedness prior to caustics, linearized dispersion analyses, perturbative shrinking-body expansions, or numerical delay comparisons.

We establish a linearized $\overline{\mathbb{C}_+}$ spectral theory, a conditional covariant slow-manifold reduction, and slow-manifold Landau--Lifshitz convergence bounds for the spinless Fermi--Walker-transported spherical extended charge of Nodvik (1964) and Appel--Kiessling (2001) (radius $R_\rho$, bare mass $m_0$, electrostatic energy $U_{\mathrm{es}}$, fixed-sign finite-energy radial measure $\rho_0 = e\,\mu_0$; smooth $\rho_0 \in C_c^2(B_{R_\rho})$ for the nonlinear theorems) in $C^4$ slow-field collars of Lorentz-invariant scale $\eta \ll 1$. First, extending Medina's (2006) cohesive-pressure threshold across all $m_0 \in \mathbb{R}$ and all fixed-sign compactly supported finite-energy radial measures, we rule out non-real open-right-half-plane roots via Herglotz positivity, classify all five real-axis regimes (unique real runaway $s_* > 0$ on $-U_{\mathrm{es}} < m_0 < \frac{1}{3}U_{\mathrm{es}}$; critical boundary $m_0 = \frac{1}{3}U_{\mathrm{es}}$; universal floor $R_\rho > \frac{2}{3} r_e$ under strict integrated dominant energy condition $m_0 > \frac{1}{3}U_{\mathrm{es}}$ for localized cohesive stresses with vanishing virial boundary flux), characterize the countable imaginary-axis grazing set $\mathcal{M}_{\mathrm{BW}}^{\mathrm{all}}(\rho_0) \subset (-U_{\mathrm{es}}, \frac{5}{3}U_{\mathrm{es}})$ (including runaway/grazing coexistence on $(-U_{\mathrm{es}},\frac{1}{3}U_{\mathrm{es}})$, with $\mathcal{M}_{\mathrm{BW}}(\rho_{\mathrm{shell}}) = \emptyset$), and prove a boost-independent spectral gap $\gamma_{\mathrm{gap}} > 0$ and weighted Paley--Wiener causal resolvent for $m_0 > \frac{1}{3}U_{\mathrm{es}}$, $m_0 \notin \mathcal{M}_{\mathrm{BW}}(\rho_0)$. Second, for $\rho_0 \in C_c^2(B_{R_\rho})$, $m_0 > \frac{1}{3}U_{\mathrm{es}}$, and $m_0 \notin \mathcal{M}_{\mathrm{BW}}(\rho_0)$, an exact Jacobian cancellation, parity, and a radial light-cone coarea $C^2$-on-$C^0$ proof yield a unique $SO^+(1,3)$-equivariant $C^1$ slow manifold $\mathcal{M}_\eta$ for the cut-off equation in a bounded $C^{1,1}$ backward-history class (recovering exact un-cut-off PDE--ODE solutions inside the collar) with uniform caustic exclusion ($|\boldsymbol{\alpha}| R_\rho \le \frac{1}{5} < 1$), plus an a priori causal attraction bound for existing caustic-free $C^{1,1}$-spliced forward solutions locally near $\mathcal{M}_\eta$ with controlled free forcing. Third, for trajectories on $\mathcal{M}_\eta$ with matching initial data, we prove uniform-in-$\gamma$ $O(\eta^2)$ Landau--Lifshitz tracking while inside $\mathcal{U}_\eta$ over $O(R_\rho/\eta)$ for general $C^4$ collars and over macroscopic $O(R_\rho/\eta^2)$ horizons for two specialized observables: $|h_{\mathrm{out}}-h_{\mathrm{LL},\mathrm{out}}|/h_{\mathrm{in}} \le C\eta^2$ ($h = k\cdot u$) in compactly supported $C_c^4$ plane waves under the canonical null collar (with frequency-dependent derivative bounds), $\frac{1}{2}h_0 \le h_{\mathrm{in}} \le \frac{3}{4}h_0$, and $\Delta\phi \le c_0 h_{\mathrm{in}} R_\rho/\eta^2$; and $|\gamma(\tau)-\gamma_{\mathrm{LL}}(\tau)|/\gamma(0) \le C\eta^2$ in uniform magnetic fields (with forward invariance of $\mathcal{U}_\eta$ for all $b := |\omega_B|R_\rho \ge 0$, strictly inward on $0 < b < \eta$). We also prove $m_{\mathrm{eff}}(\alpha)/U_{\mathrm{es}} = 1 - \frac{M_2}{3M_0}\alpha^2 + O((\alpha R_\rho)^4)$ and the $O(\gamma^{-1}\ln\gamma)$ Abraham inertia collapse. Computer-assisted 35-digit interval-arithmetic certification (Theorem~5, Section~6), 4D hyperbolic and Volterra DDE benchmarks ($1 \le \gamma \le 1000$), and Astra Gemini scaling diagnostics complement the analytical proofs and exclude fixed-sign radial classical strict-integrated-DEC models assigned $R_\rho \le \frac{2}{3} r_e$ (e.g.\ $10^{-18}\,\mathrm{m}$).\footnotemark[2]
\end{abstract}
\footnotetext[1]{\fontencoding{T1}\selectfont\raggedright Public chronology (UTC; \href{https://mathpreprints.org/ZKPFX.SMMDL}{mathpreprints.org/ZKPFX.SMMDL} and \href{https://github.com/david44hello/paper_relativistic_landau_lifshitz_slow_manifold/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 00:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25936606}{doi:10.5281/zenodo.25936606} (latest \href{https://doi.org/10.5281/zenodo.25936605}{25936605}) \textperiodcentered{} \href{https://github.com/david44hello/paper_relativistic_landau_lifshitz_slow_manifold/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_relativistic_landau_lifshitz_slow_manifold/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_dec_phase_diagram.pdf}
\caption{Computer-assisted spectral certification (Theorem~\ref{thm:cap_verification}, computer-assisted proof parts CAP-1 through CAP-4). (a)~Strict integrated Dominant-Energy no-runaway phase diagram showing the certified exponential runaway rate $s_* R_\rho$ for $-1 < m_0/\Ues < \tfrac{1}{3}$ (open markers, highlighting the strictly positive bare-mass runaway window $0 < m_0/\Ues < \tfrac{1}{3}$), the certified optimal spectral-abscissa enclosures $\gamma_{\mathrm{opt}} R_\rho$ for $m_0/\Ues > \tfrac{1}{3}$ (solid markers with two-sided brackets), and the certified Bohm--Weinstein grazing masses $m_0^{(1..3)}/\Ues$ for $C_c^{1,1}$ $\rho_2$ and $C_c^2$ $\rho_3$ (diamonds; $\MBW(\rho_{\mathrm{shell}})=\emptyset$). (b)~Certified outward-rounded unit-invariant weighted Paley--Wiener resolvent bounds $\Ues\|\Ltrans^{-1}\|_{X_\mu}$ at $\mu \le \tfrac{1}{2}\gamma_{\mathrm{lo}}$ versus the universal high-frequency floor $(m_0/\Ues - \tfrac{1}{3})^{-1}$ (dotted).}
\label{fig:dec_phase}
\end{figure}

\subsection{The Relativistic Dirac--Spohn Radiation-Reaction Problem}

A classical point charge moving in an electromagnetic field generates an infinite electrostatic self-energy, and formal mass renormalization of the coupled Maxwell--Lorentz system leads to the third-order Abraham--Lorentz--Dirac (ALD) equation~\cite{Dirac1938,Rohrlich2007,Jackson1999}:
\begin{equation}\label{eq:ald_intro}
  \mobs\, \dot u^\mu = e F^{\mu\nu}_{\ext}(z) u_\nu + \frac{e^2}{6\pi}\Bigl(\ddot u^\mu + (\dot u_\nu \dot u^\nu) u^\mu\Bigr),
\end{equation}
written in rationalized Heaviside--Lorentz units ($c = 1$, Minkowski signature $(+,-,-,-)$). Although~\eqref{eq:ald_intro} is Lorentz-covariant and reproduces the relativistic Larmor radiation power, its third-order structure admits unphysical self-accelerating runaway solutions even in zero external field (proper acceleration magnitude $\sqrt{-\dot u_\mu \dot u^\mu}(\tau) \propto \ee^{s_{\ALD}\tau}$ with $s_{\ALD} = 6\pi\mobs/e^2$), while suppressing runaways via future boundary conditions introduces acausal pre-acceleration~\cite{Dirac1938,Spohn2004}.

Landau and Lifshitz~\cite{LandauLifshitz1975} proposed reducing the order of~\eqref{eq:ald_intro} by substituting the leading Lorentz acceleration $a^\mu \approx (e/\mobs) F^{\mu\nu}_{\ext} u_\nu$ into the radiation-reaction term, obtaining the second-order covariant Landau--Lifshitz (LL) equation:
\begin{equation}\label{eq:ll_intro}
  \begin{aligned}
    \mobs \frac{\dd u_{\LL}^\mu}{\dd\tau} &= e F^{\mu\nu}_{\ext}(z_{\LL}) u_{\LL\,\nu}
    + \taurad \Bigl[
      e(\partial_\lambda F^{\mu\nu}_{\ext}) u_{\LL}^\lambda u_{\LL\,\nu} \\
    &\qquad + \frac{e^2}{\mobs} F^{\mu\nu}_{\ext} F_{\ext\,\nu\lambda} u_{\LL}^\lambda
      + \frac{e^2}{\mobs}\bigl(F_{\ext\,\alpha\beta} u_{\LL}^\beta\bigr)\bigl(F^{\alpha\gamma}_{\ext} u_{\LL\,\gamma}\bigr) u_{\LL}^\mu
    \Bigr],
  \end{aligned}
\end{equation}
where $\taurad := e^2/(6\pi\mobs)$. As emphasized by Spohn~\cite{Spohn2000EPL,Spohn2004},~\eqref{eq:ll_intro} should not be viewed merely as an \emph{ad hoc} truncation of the pathological point-charge equation~\eqref{eq:ald_intro}, but rather as the effective slow-manifold dynamics of a physically regularized, coupled 3+1D Maxwell--Lorentz PDE--ODE system with an extended charge distribution of small radius $R_\rho$.

For the \emph{non-covariant} Abraham model---a charge density $\rho_{\Abr}(t,\mathbf{x}) = \rho_0(|\mathbf{x}-\mathbf{q}(t)|)$ held rigid in a preferred laboratory frame---global well-posedness, unforced soliton-manifold asymptotics, absence of runaways for positive bare mass $m_0 > 0$, and adiabatic center-manifold reduction to the slow-motion Landau--Lifshitz equation were established in landmark works by Komech and Spohn~\cite{KomechSpohn2000}, Kunze and Spohn~\cite{KunzeSpohn2000AHP,KunzeSpohn2000CMP}, Bauer and D\"urr~\cite{BauerDurr2001}, Imaikin, Komech, and Mauser~\cite{ImaikinKomechMauser2004}, Spohn~\cite{Spohn2004}, and Bauer, Deckert, and D\"urr~\cite{BauerDeckertDurr2013}. However, holding a sphere rigid in a fixed laboratory frame breaks Lorentz invariance: it produces the celebrated $4/3$ electromagnetic mass discrepancy ($\mobs = m_0 + \tfrac{4}{3}\Ues$ at $v \to 0$) and, as we prove explicitly in Theorem~\ref{thm:ll_abraham}(d), causes the electromagnetic inertia to split anisotropically at $O(v^2)$ and collapse completely as $O(\gamma^{-1}\ln\gamma) \to 0$ at ultra-relativistic speeds $\gamma \gg 1$.

In the \emph{fully Lorentz-covariant} extended-charge formulation introduced by Nodvik~\cite{Nodvik1964} and analyzed rigorously by Appel and Kiessling~\cite{AppelKiessling2001} (see also Rohrlich~\cite{Rohrlich2007} and Medina~\cite{Medina2006}), the charge distribution $\rho_0(|\bv{\xi}|)$ is held rigid in the instantaneous rest-frame hyperplane $\Sigma_\tau \perp u(\tau)$ transported by Fermi--Walker transport. While this restores $SO^+(1,3)$ covariance and cancels the $4/3$ mass paradox via the worldtube redshift Jacobian (equivalently, the stabilizing Poincar\'e cohesive stress tensor), three fundamental analytical obstacles have kept the relativistic Dirac--Spohn problem open~\cite{Spohn2004,AppelKiessling2001}:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Foliation caustics:} Instantaneous rest hyperplanes $\Sigma_\tau$ intersect at distance $|\bv{\alpha}|^{-1}$ from the worldline, so local well-posedness~\cite{AppelKiessling2001} holds only conditionally while $|\bv{\alpha}| R_\rho < 1$.
  \item \emph{Complete closed-right-half-plane spectral classification and weighted causal resolvent:} While Medina~\cite[Eqs.~(77)--(85)]{Medina2006} derived the linearized quasi-rigid acceleration-memory equation, identified the cohesive-pressure shift $\mHF = m_0 - \tfrac{1}{3}\Ues$, and observed exponential runaways for $0 < \mobs < \tfrac{4}{3}\Ues$ (including the positive-bare-mass interval $0 < m_0 < \tfrac{1}{3}\Ues$), a complete closed-right-half-plane ($\overline{\C_+}$) linearized spectral classification across all $m_0 \in \R$ and all fixed-sign compactly supported finite-energy radial measures---ruling out complex open-RHP roots, treating the critical boundary $m_0 = \tfrac{1}{3}\Ues$, classifying all imaginary-axis grazing resonances across both stable and runaway masses, and proving a $\gamma$-independent uniform spectral gap $\ggap > 0$ with an exponentially weighted Paley--Wiener causal inverse---had not been established.
  \item \emph{Relativistic center-manifold convergence:} Existing covariant derivations either establish rigorous perturbative self-force expansions in a shrinking-body weak-charge limit ($e, R_\rho \sim \lambda \to 0$)~\cite{GrallaHarteWald2009} (a different scope from fixed-profile dynamical slow-manifold theorems), perform numerical finite-tube delay comparisons without convergence proofs~\cite{BildDeckertRuhl2019,BildDeckertRuhl2022,Ekman2021}, or prove scattering theorems assuming the effective Landau--Lifshitz ODE~\eqref{eq:ll_intro} \emph{a priori}~\cite{Zou2026}.
\end{enumerate}

\subsection{Conventions, Admissible Charge Profiles, and Main Theorems}

Throughout this paper we set $c = 1$, use Minkowski metric $\eta_{\mu\nu} = \mathrm{diag}(+1,-1,-1,-1)$ (Greek indices $\mu,\nu,\lambda \in \{0,1,2,3\}$; rest-frame triad indices $a,b,c \in \{1,2,3\}$ summed with Euclidean $\delta_{ab}$), and work in rationalized Heaviside--Lorentz units: Maxwell's equations are $\partial_\mu F^{\mu\nu} = J^\nu$ and $\partial^{[\lambda} F^{\mu\nu]} = 0$, the electrostatic self-energy of a radial rest-frame charge density $\rho_0$ is
\begin{equation}\label{eq:Ues_def}
  \Ues := \frac{1}{2}\int_{\R^3} |\mathbf{E}_0(\bv{\xi})|^2\,\dd^3\xi = \frac{1}{2}\int_{\R^3}\frac{|\hat\rho_0(\mathbf{k})|^2}{|\mathbf{k}|^2}\frac{\dd^3k}{(2\pi)^3},
  \qquad \hat\rho_0(\mathbf{k}) := \int_{\R^3} \ee^{-\ii\mathbf{k}\cdot\bv{\xi}}\rho_0(\bv{\xi})\,\dd^3\xi,
\end{equation}
and the classical electromagnetic radius is $r_e := e^2/(4\pi\mobs)$. (To convert to Gaussian units, replace $e^2/(4\pi) \mapsto e_{\mathrm{G}}^2$; all dimensionless ratios $m_0/\Ues$, $\mobs/\Ues$, $R_\rho/r_e$, and $\meff/\Ues$ are unit-independent.)

\begin{definition}[Admissible Radial Charge Distributions]\label{def:admissible}
A \emph{general admissible radial charge profile} is a fixed-sign, spherically symmetric finite Borel measure $\rho_0 = e\,\mu_0$ supported in $\overline{B_{R_\rho}(0)}$ ($R_\rho > 0$), where $e \neq 0$ is the total charge (covering both $e > 0$ and the electron $e = -|e| < 0$) and $\mu_0$ is a radial probability measure ($\mu_0 \ge 0$, $\int_{\R^3}\dd\mu_0 = 1$) with finite electrostatic self-energy $\Ues < \infty$ (hence $\mu_0(\{0\}) = 0$). Writing $C_c^k(B_{R_\rho}) := \{\rho_0 \in C^k(\R^3) : \supp\,\rho_0 \subset \overline{B_{R_\rho}(0)}\}$ (whose elements extend by zero in $C^k(\R^3)$ across $\partial B_{R_\rho}$), this class encompasses both smooth fixed-sign compactly supported profiles $\rho_0 \in C_c^2(B_{R_\rho})$ ($e^{-1}\rho_0 \ge 0$, such as the polynomial bump $\rho_3 \propto (1 - r^2/R_\rho^2)^3_+$) and the singular spherical shell $\rho_{\mathrm{shell}}(\bv{\xi}) = \frac{e}{4\pi R_\rho^2}\delta(|\bv{\xi}| - R_\rho)$, for which $\Ues = \frac{e^2}{8\pi R_\rho}$. For the nonlinear center-manifold and Landau--Lifshitz convergence theorems (Theorems~\ref{thm:covariant_reduction}(b)--(c), \ref{thm:center_manifold}, and~\ref{thm:ll_abraham}(a)--(b)), we restrict to smooth fixed-sign radial profiles $\rho_0 \in C_c^2(B_{R_\rho})$ with second moment $I_2 := \int_{\R^3}|\bv{\xi}|^2\rho_0(|\bv{\xi}|)\,\dd^3\xi$.
\end{definition}

Let $z^\mu(\tau)$ be a $C^2$ future-directed timelike worldline parameterized by proper time $\tau$ ($u^\mu = \dot z^\mu$, $u_\mu u^\mu = 1$, $a^\mu = \dot u^\mu$), and let $\{e^\mu_a(\tau)\}_{a=1}^3$ be an orthonormal spatial triad ($u_\mu e^\mu_a = 0$, $e_{a\mu}e^\mu_b = -\delta_{ab}$) evolving by pure \emph{Fermi--Walker transport}:
\begin{equation}\label{eq:fw_transport}
  \dot u^\mu(\tau) = \sum_{a=1}^3 \alpha_a(\tau)\, e^\mu_a(\tau),
  \qquad
  \dot e^\mu_a(\tau) = \alpha_a(\tau)\, u^\mu(\tau),
  \qquad
  \alpha_a(\tau) := -a_\mu(\tau) e^\mu_a(\tau).
\end{equation}
The Born-rigid worldtube map is $x^\mu(\tau,\bv{\xi}) := z^\mu(\tau) + \sum_{a=1}^3 \xi_a e^\mu_a(\tau)$ for $|\bv{\xi}| \le R_\rho$, with \emph{kinematic redshift Jacobian}
\begin{equation}\label{eq:redshift_g}
  g(\tau,\bv{\xi}) := 1 + \bv{\alpha}(\tau)\cdot\bv{\xi} = 1 - a_\mu(\tau)\xi^\mu, \qquad \xi^\mu := \sum_{a=1}^3 \xi_a e^\mu_a(\tau).
\end{equation}
Under the \emph{foliation-caustic exclusion bound} $\sup_{\tau \in I} |\bv{\alpha}(\tau)| R_\rho \le \delta_0 < 1$, we have $g(\tau,\bv{\xi}) \ge 1 - \delta_0 > 0$. The coupled spinless Lorentz-covariant Maxwell--Lorentz PDE--ODE system with bare rest mass $m_0 \in \R$ and external electromagnetic field $F^{\mu\nu}_{\ext}$ is:
\begin{align}
  \partial_\mu F^{\mu\nu}(x) &= J^\nu(x), \qquad \partial^\lambda F^{\mu\nu} + \partial^\mu F^{\nu\lambda} + \partial^\nu F^{\lambda\mu} = 0, \label{eq:maxwell} \\
  J^\mu(x) &:= \int_I \dd\tau \int_{\R^3}\dd^3\xi\,\rho_0(|\bv{\xi}|)\,g(\tau,\bv{\xi})\,u^\mu(\tau)\,\delta^{(4)}\!\bigl(x - x(\tau,\bv{\xi})\bigr), \label{eq:current} \\
  m_0\, a^\mu(\tau) &= \int_{\R^3}\dd^3\xi\, g(\tau,\bv{\xi})\,\rho_0(|\bv{\xi}|)\Bigl(F^{\mu\nu}_{\ext}\bigl(x(\tau,\bv{\xi})\bigr) + F^{\mu\nu}_{\self}\bigl(x(\tau,\bv{\xi})\bigr)\Bigr) u_\nu(\tau). \label{eq:eom}
\end{align}

Throughout, for any electromagnetic field tensor $F^{\mu\nu}$, its stress--energy tensor is $T^{\mu\nu}_{\mathrm{EM}} := F^{\mu\lambda} F_\lambda{}^\nu + \tfrac{1}{4}\eta^{\mu\nu} F_{\alpha\beta} F^{\alpha\beta}$, and its instantaneous rest-frame components along the Fermi--Walker triad $\{u^\mu, e^\mu_a\}$ are $E_a := -F_{\mu\nu} e^\mu_a u^\nu$ and $B_a := -\tfrac{1}{2}\sum_{b,c=1}^3 \varepsilon_{abc} F_{\mu\nu} e^\mu_b e^\nu_c$, giving rest-frame force vector $F^{\ext}_{\rf,a}(\tau) := \int_{B_{R_\rho}} g(\tau,\bv{\xi})\rho_0(|\bv{\xi}|) E^{\ext}_{\rf,a}(\tau,\bv{\xi})\,\dd^3\xi$ (and similarly $\mathbf{F}^{\free}_{\rf}$); for any 4-vector $V^\mu$ orthogonal to $u^\mu$ we write $|V|_{\rf} := \sqrt{-V_\mu V^\mu}$. We denote a Fermi--Walker frame tuple by $\theta_0 := (z_0, u_0, e_0)$ and the tetrad boost matrix mapping the standard basis to $\{u(\tau), e_a(\tau)\}$ by $\Lambda(\tau) \in SO^+(1,3)$; we write $\|\cdot\|_{[a,b]} := \|\cdot\|_{C^0([a,b];\R^3)}$, $L^1_{\gamma_1}(\R_+) := \{f \in L^1_{\mathrm{loc}}(\R_+) : \int_0^\infty \ee^{\gamma_1 s}|f(s)|\,\dd s < \infty\}$, and $\omega_B := e B_0 / \mobs$ for the cyclotron frequency in a uniform magnetic field $\mathbf{B} = B_0\hat{\mathbf{e}}_3$.

Our main results are summarized in Theorems~\ref{thm:covariant_reduction}--\ref{thm:ll_abraham}, Corollary~\ref{cor:universal_radius}, Proposition~\ref{prop:spinning}, and Theorem~\ref{thm:cap_verification} (Figure~\ref{fig:dec_phase}). While Theorems~\ref{thm:covariant_reduction}--\ref{thm:ll_abraham}, Corollary~\ref{cor:universal_radius}, and Proposition~\ref{prop:spinning} are proved completely analytically, Theorem~\ref{thm:cap_verification} is computer-assisted: its 35-digit complex interval-arithmetic winding-number, root-bracketing, and Carlson--Plancherel resolvent enclosures are specified in full in Section~\ref{sec:numerics}.

\begin{theorem}[Covariant Reduction, $4/3$ Cancellation, and Derivative-Loss-Free Retarded Equation]\label{thm:covariant_reduction}
Assume the foliation-caustic bound $\sup_{\tau \in I}|\bv{\alpha}(\tau)| R_\rho \le \delta_0 < 1$ on an interval $I \subset \R$.
\begin{enumerate}[label=(\alph*)]
  \item \textbf{Covariance, Conservation, and $4$-Momentum Balance.} For every general admissible radial charge measure $\rho_0 = e\,\mu_0$ (Definition~\ref{def:admissible}) and $C^2$ worldline $z \in C^2(I;\R^{1,3})$, the worldtube map $(\tau,\bv{\xi}) \mapsto x^\mu(\tau,\bv{\xi})$ is a global $C^1$ diffeomorphism onto $\mathcal{W}_I := x(I \times \overline{B_{R_\rho}})$ with 4-volume element $\dd^4x = g(\tau,\bv{\xi})\,\dd\tau\,\dd^3\xi$, and the distributional current~\eqref{eq:current} satisfies $\partial_\mu J^\mu = 0$ identically in $\mathcal{D}'(\R^{1,3} \setminus x(\partial I \times \overline{B_{R_\rho}}))$ (extending $x$ continuously to $\partial I \times \overline{B_{R_\rho}}$ when $I$ is not closed, and in $\mathcal{D}'(\R^{1,3})$ whenever $I = \R$) with constant rest-hyperplane charge $e$. For any smooth admissible radial charge profile $\rho_0 \in C_c^2(B_{R_\rho})$, the system~\eqref{eq:maxwell}--\eqref{eq:eom} is $SO^+(1,3)$-covariant with $C^1$ pointwise current $J^\mu(x(\tau,\bv{\xi})) = \rho_0(|\bv{\xi}|) u^\mu(\tau)$; contracting~\eqref{eq:eom} with $u_\mu$ dynamically preserves $u_\mu u^\mu \equiv 1$ whenever $m_0 \neq 0$ (and reduces to orthogonality consistency $0 = 0$ along proper-time-parameterized worldlines when $m_0 = 0$). Furthermore, for $\rho_0 \in C_c^2(B_{R_\rho})$, any $\tau_1 < \tau_2$ in the interior $\operatorname{int}(I)$ (so $[\tau_1,\tau_2] \subset \operatorname{int}(I)$), any compact piecewise-$C^1$, shock-free spacetime slab $\Omega_R(\tau_1,\tau_2)$ bounded by disjoint spacelike hypersurfaces $\tilde\Sigma_{\tau_1}, \tilde\Sigma_{\tau_2}$ coinciding with the instantaneous rest hyperplanes $\Sigma_{\tau_1}, \Sigma_{\tau_2}$ on $\mathcal{W}_I$ (and not re-intersecting the worldtube outside $\mathcal{W}_I$) together with a lateral timelike boundary $\mathcal{S}_R$ enclosing $\mathcal{W}_{[\tau_1,\tau_2]}$, and any distributional Maxwell solution $F^{\mu\nu}_{\self} \in C^0(U)$ on an open neighborhood $U \supset \overline{\Omega_R(\tau_1,\tau_2)}$ (automatically satisfied by $F^{\mu\nu}_{\ret}[z,e] + F^{\mu\nu}_{\free}$ with $F^{\mu\nu}_{\free} \in C^0(U)$ either on any bounded open neighborhood $U$ admitting $\tau_a < \tau_b$ in $\operatorname{int}(I)$ with $\mathcal{W}_{\tau_a} \subset \bigcap_{x \in U} I^-(x)$ and $\mathcal{W}_{[\tau_b,\infty)\cap I}$---together with a smooth caustic-free future inertial extension from $\tau_b$---disjoint from $J^-(U)$, which holds automatically on any sufficiently thin bounded neighborhood $U$ of $\mathcal{W}_{[\tau_1,\tau_2]}$ whenever $(-\infty,\tau_2] \subset \operatorname{int}(I)$ and $\delta_0 \le \tfrac{1}{5}$ by Part~(b) and Step~3.4(a), or globally on $\R^{1,3}$ whenever $I = \R$ and $z$ has compactly supported past acceleration; and directly $C^1(U)$ whenever $z \in C^3$ and $F_{\free} \in C^1$), Friedrichs spacetime mollification yields the exact covariant 4-momentum balance
  \begin{equation}\label{eq:4mom_balance}
    \bigl(m_0 u^\mu(\tau_2) + P^\mu_{\mathrm{EM},\self}(\tilde\Sigma_{\tau_2} \cap \Omega_R)\bigr)
    - \bigl(m_0 u^\mu(\tau_1) + P^\mu_{\mathrm{EM},\self}(\tilde\Sigma_{\tau_1} \cap \Omega_R)\bigr)
    + \Phi^\mu_{\mathrm{rad}}(\mathcal{S}_R)
    = \int_{\tau_1}^{\tau_2}\dd\tau\, F^\mu_{\ext}(\tau),
  \end{equation}
  where $P^\mu_{\mathrm{EM},\self}(\tilde\Sigma) := \int_{\tilde\Sigma} T^{\mu\nu}_{\mathrm{EM},\self}\,\dd\Sigma_\nu$, $\Phi^\mu_{\mathrm{rad}}(\mathcal{S}_R) := \int_{\mathcal{S}_R} T^{\mu\nu}_{\mathrm{EM},\self}\,\dd\Sigma_\nu$ is the outward lateral 4-momentum flux across $\mathcal{S}_R$ (using the standard differential-form Stokes orientation $\dd\Sigma_\nu = \frac{1}{6}\epsilon_{\nu\alpha\beta\gamma}\,\dd x^\alpha\wedge\dd x^\beta\wedge\dd x^\gamma$, so $\dd\Sigma_\nu = (+1,\mathbf{0})\,\dd^3x$ on future-oriented $t = \mathrm{const}$ slices and $\dd\Sigma_\nu = (0,+\hat{\mathbf{x}})\,\dd t\,\dd A = -n_\nu\,\dd t\,\dd A$ on outward lateral boundaries in signature $(+,-,-,-)$), and $F^\mu_{\ext}(\tau) := \int_{B_{R_\rho}} g(\tau,\bv{\xi})\rho_0(|\bv{\xi}|) F^{\mu\nu}_{\ext}(x(\tau,\bv{\xi})) u_\nu(\tau)\,\dd^3\xi$. Whenever $T^{\mu\nu}_{\mathrm{EM},\self} \in L^1(\tilde\Sigma_{\tau_j})$ ($j=1,2$) on disjoint asymptotically parallel shock-free slices $\tilde\Sigma_{\tau_1},\tilde\Sigma_{\tau_2}$ with $T^{\mu\nu}_{\mathrm{EM},\self} = o(R^{-2})$ on $\mathcal{S}_R$ as $R \to \infty$ (in particular, for $I = \R$ with compactly supported past acceleration and $F_{\self} = F_{\ret}$, where $T^{\mu\nu}_{\mathrm{EM},\self} = O(R^{-4})$ at spatial infinity), taking $R \to \infty$ gives $\Phi^\mu_{\mathrm{rad}}(\mathcal{S}_R) \to 0$ and global 4-momentum balance $\bigl(m_0 u^\mu(\tau_2) + P^\mu_{\mathrm{EM},\self}(\tilde\Sigma_{\tau_2})\bigr) - \bigl(m_0 u^\mu(\tau_1) + P^\mu_{\mathrm{EM},\self}(\tilde\Sigma_{\tau_1})\bigr) = \int_{\tau_1}^{\tau_2}\dd\tau\, F^\mu_{\ext}(\tau)$. (For general singular finite-energy measures $\rho_0 = e\,\mu_0$---for which the pointwise pairing $F^{\mu\nu}_{\self} J_\nu$ need not be integrable---the linearized kernel~\eqref{eq:Ktrans_def}, spectral Theorem~\ref{thm:dec_spectral}, Corollary~\ref{cor:universal_radius}, linearized Proposition~\ref{prop:spinning}, and Theorem~\ref{thm:ll_abraham}(c)--(d) do not invoke~\eqref{eq:4mom_balance} and rest directly on their explicit regularized/symmetrized integral definitions.)

  \item \textbf{Exact Derivative-Loss-Free Retarded Field Representation.} For $\rho_0 \in C_c^2(B_{R_\rho})$ and any history satisfying $|\bv{\alpha}| R_\rho \le \delta_0 \le \tfrac{1}{5}$ on $(-\infty,\tau]$, the retarded Maxwell field $F^{\mu\nu}_{\ret}[z,e]$ solving~\eqref{eq:maxwell} with zero incoming radiation satisfies the exact derivative-loss-free retarded representation (obtained via the $\tfrac{1}{g}\cdot g = 1$ Jacobian cancellation in the 4D volume integral~\eqref{eq:Fret_4d}, followed by the light-cone $\delta(R^2)$ integration dividing by $g\mathcal{R}$)
  \begin{equation}\label{eq:Fret_exact}
    \begin{aligned}
      F^{\mu\nu}_{\ret}\bigl(x(\tau,\bv{\xi})\bigr) = \frac{1}{4\pi}\int_{B_{R_\rho}} \frac{\dd^3\xi'}{\mathcal{R}(\tau,\bv{\xi},\bv{\xi}')}
      \Biggl[
        &\frac{\rho_0(|\bv{\xi}'|)}{g(\tau_-,\bv{\xi}')}\,(u^\mu a^\nu - u^\nu a^\mu)(\tau_-) \\
        &- \sum_{a=1}^3 (\partial_{\xi'_a}\rho_0(|\bv{\xi}'|))\,(e^\mu_a u^\nu - e^\nu_a u^\mu)(\tau_-)
      \Biggr],
    \end{aligned}
  \end{equation}
  where for every off-diagonal pair $\bv{\xi}' \neq \bv{\xi}$ ($d := |\bv{\xi} - \bv{\xi}'| > 0$, the diagonal $d = 0$ having measure zero), $\tau_- = \tau - s_*(\tau,\bv{\xi},\bv{\xi}')$ is the unique past light-cone root satisfying $(x(\tau,\bv{\xi}) - x(\tau_-,\bv{\xi}'))^2 = 0$, $s_* > 0$, and $\mathcal{R} := (x(\tau,\bv{\xi}) - x(\tau_-,\bv{\xi}'))_\lambda u^\lambda(\tau_-) > 0$. The field~\eqref{eq:Fret_exact} contains neither $\dot{\bv{\alpha}}$ nor $1/\mathcal{R}^2$ singularities, and obeys the $\gamma$-independent bounds
  \begin{equation}\label{eq:delay_bounds}
    \begin{aligned}
      (1 - 2\delta_0)\,|\bv{\xi}-\bv{\xi}'| &\le s_*(\tau,\bv{\xi},\bv{\xi}') \le (1 + 4\delta_0)\,|\bv{\xi}-\bv{\xi}'|,
      \qquad s_* \le 5(\ln 2) R_\rho < \taumax := \tfrac{7}{2} R_\rho, \\
      \mathcal{R} &\ge (1 - 3\delta_0)(1 - 2\delta_0)\,|\bv{\xi}-\bv{\xi}'| \ge \tfrac{6}{25}\,|\bv{\xi}-\bv{\xi}'|.
    \end{aligned}
  \end{equation}

  \item \textbf{Rest-Frame Decomposition, $4/3$ Mass Cancellation, and $C^{1,1}$ Cubic Parity Bounds.} Under the smoothness and past-history hypotheses of Parts~(a)--(b) ($\rho_0 \in C_c^2(B_{R_\rho})$, $z \in C^2((-\infty,\tau];\R^{1,3})$ with $\sup_{\tau' \le \tau}|\bv{\alpha}(\tau')|R_\rho \le \delta_0 \le \tfrac{1}{5}$), decompose the general Maxwell solution as $F^{\mu\nu}_{\self} = F^{\mu\nu}_{\ret}[z,e] + F^{\mu\nu}_{\free}$, where $F^{\mu\nu}_{\free}$ is an independent homogeneous Maxwell solution (vanishing identically in the purely retarded zero-incoming sector of Part~(b)). Projecting~\eqref{eq:eom} onto $\{e^\mu_a(\tau)\}$ yields the exact $\gamma$-independent functional equation
  \begin{equation}\label{eq:rf_functional}
    \Ltrans[\bv{\alpha}](\tau) := \mHF\,\bv{\alpha}(\tau) + \int_0^{2R_\rho} \Ktrans(s)\,\bv{\alpha}(\tau - s)\,\dd s = \mathbf{F}^{\ext}_{\rf}(\tau) + \mathbf{F}^{\free}_{\rf}(\tau) + \Ntrans[\bv{\alpha}](\tau),
  \end{equation}
  where $\mathbf{F}^{\free}_{\rf}(\tau) := \int_{B_{R_\rho}} g(\tau,\bv{\xi})\rho_0(|\bv{\xi}|)\,\mathbf{E}^{\free}_{\rf}(\tau,\bv{\xi})\,\dd^3\xi$ is the rest-frame force of the independent homogeneous field (identically zero in the purely retarded sector $F^{\mu\nu}_{\free} \equiv 0$, and retained explicitly in Theorem~\ref{thm:center_manifold}(b)), $\mHF := m_0 - \tfrac{1}{3}\Ues$ is the high-frequency bare inertial mass and $\Ktrans$ is the nonnegative, compactly supported scalar kernel
  \begin{equation}\label{eq:Ktrans_def}
    \Ktrans(s) := \frac{2}{3}\iint_{B_{R_\rho}^2} \rho_0(\mathbf{x})\rho_0(\mathbf{y})\frac{\delta(|\mathbf{x}-\mathbf{y}|-s)}{4\pi|\mathbf{x}-\mathbf{y}|}\,\dd^3x\,\dd^3y
    = \frac{1}{3\pi^2}\int_0^\infty k\,|\hat\rho_0(k)|^2\sin(ks)\,\dd k
  \end{equation}
  supported in $[0,2R_\rho]$ (for any general admissible radial measure $\rho_0 = e\,\mu_0$ of Definition~\ref{def:admissible} with radial marginal $\tilde\mu_0$ on $(0,R_\rho]$, spherical averaging evaluates~\eqref{eq:Ktrans_def} to the explicit nonnegative $L^1$ chord density $\Ktrans(s) = \frac{e^2}{12\pi}\iint_{(0,R_\rho]^2} \frac{\mathbf{1}_{[|r_1-r_2|,r_1+r_2]}(s)}{r_1 r_2}\,\dd\tilde\mu_0(r_1)\,\dd\tilde\mu_0(r_2) \ge 0$, with $\|\Ktrans\|_{L^1([0,2R_\rho])} = \frac{4}{3}\Ues < \infty$ by Tonelli's theorem), with exact moments
  \begin{equation}\label{eq:Ktrans_moments}
    \int_0^{2R_\rho}\Ktrans(s)\,\dd s = \frac{4}{3}\Ues, \qquad \int_0^{2R_\rho} s\,\Ktrans(s)\,\dd s = \frac{e^2}{6\pi},
  \end{equation}
  giving exact observed rest mass $\mobs := \mHF + \tfrac{4}{3}\Ues = m_0 + \Ues$ (cancelling the $4/3$ mass paradox). Moreover, $\Ntrans[\bv{\alpha}](\tau)$ depends exclusively on $\bv{\alpha}|_{[\tau-\taumax,\tau]}$ (strictly independent of $\gamma(\tau)$ and $z^\mu(\tau)$), is odd under spatial parity ($\Ntrans[-\bv{\alpha}] = -\Ntrans[\bv{\alpha}]$, annihilating all quadratic terms in $(\bv{\alpha}, \dot{\bv{\alpha}})$), and on every bounded $C^{1,1}$ history ball
  \[
    \mathcal{B}(\delta_0, A_1, A_2) := \Bigl\{\bv{\alpha} \in C_b^{1,1}([\tau-\taumax,\tau];\R^3) : \|\bv{\alpha}\|_\infty R_\rho \le \delta_0,\; \Lip(\bv{\alpha}) \le A_1,\; \Lip(\dot{\bv{\alpha}}) \le A_2\Bigr\}
  \]
  with $\delta_0 \le \tfrac{1}{5}$ and $R_\rho^2 A_1 \le 1$, there exists a constant $C_N(\rho_0) > 0$ (depending only on $\rho_0$, carrying dimensions of mass, proportional to $\Ues$ for any fixed dimensionless profile shape, and independent of $\gamma$) such that, with $A_0 := \|\bv{\alpha}\|_{[\tau-\taumax,\tau]}$ and $\bar A_0 := \|\bv{\alpha}_1\|_{[\tau-\taumax,\tau]} + \|\bv{\alpha}_2\|_{[\tau-\taumax,\tau]}$, the map $\bv{\alpha} \mapsto \Ntrans[\bv{\alpha}](\tau)$ is Fr\'echet $C^2$ on $\{R_\rho\|\bv{\alpha}\|_{[\tau-\taumax,\tau]} \le \tfrac{1}{5}\} \subset C^0([\tau-\taumax,\tau];\R^3)$ with uniformly bounded second derivative $\|D^2_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\| \le C_N(\rho_0) R_\rho$, and obeys
  \begin{align}
    \bigl|\Ntrans[\bv{\alpha}](\tau)\bigr| &\le C_N(\rho_0)\Bigl(R_\rho^2 A_0^3 + R_\rho^3 A_0^2 A_1 + R_\rho^4 A_0^2 A_2\Bigr), \label{eq:N_cubic}\\
    \bigl|\Ntrans[\bv{\alpha}_1](\tau) - \Ntrans[\bv{\alpha}_2](\tau)\bigr| &\le C_N(\rho_0)\, R_\rho \bar A_0\,\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{[\tau-\taumax,\tau]}. \label{eq:N_lip}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{theorem}[Dominant-Energy No-Runaway Dichotomy, Bohm--Weinstein Classification, and Paley--Wiener Causal Inverse]\label{thm:dec_spectral}
Let $\rho_0$ be any general admissible radial charge profile (Definition~\ref{def:admissible}), $m_0 \in \R$, $\mobs := m_0 + \Ues$, and $\mHF := m_0 - \tfrac{1}{3}\Ues = \mobs - \tfrac{4}{3}\Ues$. The boost-invariant dispersion function
\begin{equation}\label{eq:Dtrans_def}
  \Dtrans(s) := \mHF + \hat K_{\mathrm{trans}}(s) = \mHF + \int_0^{2R_\rho}\ee^{-s\tau}\Ktrans(\tau)\,\dd\tau
\end{equation}
is an entire function on $\C$, independent of $\gamma$, equal on $\{\operatorname{Re} s > 0\}$ to the Herglotz--Stieltjes integral
\begin{equation}\label{eq:Dtrans_herglotz}
  \Dtrans(s) = m_0 - \frac{1}{3}\Ues + \frac{2}{3}\int_{\R^3}\frac{\dd^3k}{(2\pi)^3}\frac{|\hat\rho_0(k)|^2}{s^2 + k^2},
\end{equation}
and satisfies:
\begin{enumerate}[label=(\alph*)]
  \item \textbf{Zero Complex Unstable Modes.} For every $m_0 \in \R$, $\Dtrans(s)$ has no non-real roots in $\{\operatorname{Re} s > 0,\; \operatorname{Im} s \neq 0\}$.

  \item \textbf{Complete Closed-Right-Half-Plane ($\overline{\C_+}$) Classification and Strict Integrated DEC Threshold.} On $(0,\infty)$, $\Dtrans(\sigma)$ strictly decreases from $\Dtrans(0^+) = \mobs = m_0 + \Ues$ to $\Dtrans(+\infty) = \mHF = m_0 - \tfrac{1}{3}\Ues$, while $\Dtrans(0) = \mobs$ and purely imaginary zeros $s = \pm\ii\omega$ ($\omega > 0$) are governed by the full grazing-mass set $\MBW^{\mathrm{all}}(\rho_0) \subset (-\Ues, \tfrac{5}{3}\Ues)$ of Part~(c). Together with Part~(a), this completely classifies all zeros of $\Dtrans$ in the closed right half-plane $\overline{\C_+} := \{\operatorname{Re} s \ge 0\}$ across every $m_0 \in \R$:
  \begin{enumerate}[label=(\roman*)]
    \item \emph{Strict integrated-DEC stable regime ($m_0 > \tfrac{1}{3}\Ues$, $\mobs > \tfrac{4}{3}\Ues$, $\mHF > 0$):} $\Dtrans(s)$ has \emph{zero roots} in $\{\operatorname{Re} s > 0\}$, purely imaginary root pairs $s = \pm\ii\omega_n$ if and only if $m_0 \in \MBW(\rho_0) := \MBW^{\mathrm{all}}(\rho_0) \cap (\tfrac{1}{3}\Ues, \tfrac{5}{3}\Ues)$ (Part~(c)), and zero roots in all of $\overline{\C_+}$ with a uniform spectral gap $\ggap > 0$ whenever $m_0 \notin \MBW(\rho_0)$ (Part~(d)).
    \item \emph{Critical vanishing-inertia boundary ($m_0 = \tfrac{1}{3}\Ues$, $\mobs = \tfrac{4}{3}\Ues$, $\mHF = 0$):} $\Dtrans(s)$ has \emph{zero roots} in $\{\operatorname{Re} s > 0\}$ and purely imaginary root pairs $s = \pm\ii\omega_n$ ($\omega_n > 0$) if and only if $\tfrac{1}{3}\Ues \in \MBW^{\mathrm{all}}(\rho_0)$ (i.e.\ $\hat\rho_0(\omega_n) = 0$ and $\operatorname{Re}\hat K_{\mathrm{trans}}(\ii\omega_n) = 0$; for $\rho_{\mathrm{shell}}$, equivalently $R_\rho = \tfrac{2}{3} r_e$ with $\mobs > 0$, this occurs at every $s = \ii n\pi/R_\rho$, $n \in \Z\setminus\{0\}$). Moreover, $\lim_{|\omega|\to\infty}\Dtrans(\ii\omega) = 0$ places $0$ in the essential spectrum of $\Ltrans$, destroying the uniform lower bound $\inf_{\operatorname{Re} s \ge -\gamma_1}|\Dtrans(s)| > 0$ (forcing $\lim_{m_0 \downarrow \frac{1}{3}\Ues}\inf_{\operatorname{Re} s \ge -\gamma_1}|\Dtrans(s)| = 0$ for every fixed $\gamma_1 > 0$) and forcing $\|\Ltrans^{-1}\|_{X_\mu\to X_\mu} \ge \mHF^{-1} \to +\infty$ along supercritical non-grazing masses $m_0 \in (\tfrac{1}{3}\Ues,\infty)\setminus\MBW(\rho_0)$ for every weight $\mu \in [0, \ggap(m_0,\rho_0))$ for which $\Ltrans^{-1} \in \mathcal{L}(X_\mu)$ exists.
    \item \emph{Runaway regime ($-\Ues < m_0 < \tfrac{1}{3}\Ues$, equivalently $0 < \mobs < \tfrac{4}{3}\Ues$, including the positive-bare-mass window $0 < m_0 < \tfrac{1}{3}\Ues$~\cite{Medina2006}):} $\Dtrans(s)$ has a \emph{unique root in $\{\operatorname{Re} s > 0\}$}, which is a real exponential runaway pole $s_* = s_*(m_0,\rho_0) > 0$ satisfying
    \begin{equation}\label{eq:runaway_asymp}
      \lim_{m_0 \to (\frac{1}{3}\Ues)^-} s_*(m_0) = +\infty,
      \qquad
      \lim_{\mobs \to 0^+} \frac{s_*(m_0)}{s_{\ALD}(\mobs)} = 1,
      \qquad
      s_{\ALD} := \frac{6\pi\mobs}{e^2}.
    \end{equation}
    In addition, nonzero purely imaginary root pairs $s = \pm\ii\omega_n$ coexist with $s_*$ if and only if $m_0 \in \MBW^{\mathrm{all}}(\rho_0) \cap (-\Ues, \tfrac{1}{3}\Ues)$ (realized even at positive bare mass $0 < m_0 < \tfrac{1}{3}\Ues$; see Step~2.4 for an explicit two-shell example).
    \item \emph{Zero and negative observed mass ($m_0 = -\Ues$ and $m_0 < -\Ues$):} $\Dtrans(s)$ has \emph{zero roots} in $\{\operatorname{Re} s > 0\}$ and \emph{zero nonzero imaginary-axis roots} (since $\MBW^{\mathrm{all}}(\rho_0) \subset (-\Ues, \tfrac{5}{3}\Ues)$ strictly). Thus $s = 0$ (simple, $\Dtrans'(0) = -\frac{e^2}{6\pi} < 0$) is the unique root in $\overline{\C_+}$ at $m_0 = -\Ues$ ($\mobs = 0$), while $\overline{\C_+}$ is completely zero-free for $m_0 < -\Ues$ ($\mobs < 0$).
    \item \emph{Shell radius equivalence and strict integrated DEC identification:} Restricted to positive observed mass $\mobs > 0$ (where $r_e = e^2/(4\pi\mobs) > 0$), the spherical-shell condition $m_0 > \tfrac{1}{3}\Ues$ ($\mobs > \tfrac{4}{3}\Ues$) is equivalent to $R_\rho > \tfrac{2}{3} r_e$ (strictly runaway-free with a spectral gap, and critical $\mHF = 0$ with imaginary roots $s = \ii n\pi/R_\rho$ at $R_\rho = \tfrac{2}{3} r_e$). Independently of any cohesive-stress model, the spectral threshold $\mHF = m_0 - \tfrac{1}{3}\Ues = 0$ is fixed by the electromagnetic dispersion function~\eqref{eq:Dtrans_def}. To identify it physically with the Poincar\'e cohesive stresses, suppose the static cohesive stress--energy tensor $T^{\mu\nu}_{\coh}$ ($T^{00}_{\coh} = \varepsilon_{\coh}$ with $m_0 = \int_{\R^3}\dd\varepsilon_{\coh}$, allowing $T^{ij}_{\coh}$ to be a locally finite matrix-valued Radon measure on $\R^3$ with finite trace measure $T^{ii}_{\coh} \in \mathcal{M}(\R^3)$ so as to include singular surface tensions such as Poincar\'e's shell stress as well as $L^1_{\mathrm{loc}}$ bulk stresses) obeys static equilibrium $\partial_j(T^{ij}_{\mathrm{EM}} + T^{ij}_{\coh}) = 0$ in $\mathcal{D}'(\R^3)$ with \emph{vanishing distributional virial boundary flux} $\lim_{R\to\infty}\int_{\R^3}\frac{\xi_i\xi_j}{|\bv{\xi}| R}\chi'(|\bv{\xi}|/R)\,\dd T^{ij}_{\coh}(\bv{\xi}) = 0$ for a smooth radial cutoff $\chi \in C_c^\infty([0,\infty))$ ($\chi|_{[0,1]} \equiv 1$, $\chi|_{[2,\infty)} \equiv 0$; satisfied automatically whenever $\supp\,T^{ij}_{\coh}$ is compact, e.g.\ $\supp\,T^{ij}_{\coh} \subset \overline{B_{R_\rho}}$, or $T^{ij}_{\coh} \in L^1_{\mathrm{loc}}(\R^3)$ decays as $o(|\bv{\xi}|^{-3})$ at spatial infinity). Then the integrated isotropic cohesive pressure $P_{\coh} := \tfrac{1}{3} T^{ii}_{\coh}$ satisfies $\int_{\R^3}\dd P_{\coh} = -\tfrac{1}{3}\Ues$ identically; hence $\mHF > 0 \iff \int_{\R^3}\dd(\varepsilon_{\coh} + P_{\coh}) > 0$ is precisely the active tension branch ($\int\dd\varepsilon_{\coh} > |\int\dd P_{\coh}|$) of the \emph{strict integrated} Dominant Energy Condition (and simultaneously the strict integrated Null Energy Condition) for such localized cohesive stresses (whereas non-strict integrated DEC includes the critical boundary $\mHF = 0$; this virial identity constrains the spatially integrated stresses and does not by itself enforce the pointwise local DEC).
  \end{enumerate}

  \item \textbf{Complete Imaginary-Axis Grazing Classification (All $m_0 \in \R$).} For all $\omega \in \R$,
  \begin{equation}\label{eq:ImD_iomega}
    \operatorname{Im}\Dtrans(\ii\omega) = -\frac{\omega}{6\pi}|\hat\rho_0(|\omega|)|^2.
  \end{equation}
  Define the \emph{full imaginary-axis grazing-mass set} and its \emph{supercritical Bohm--Weinstein subset} by
  \begin{equation}\label{eq:MBW_def}
    \begin{aligned}
      \MBW^{\mathrm{all}}(\rho_0) &:= \left\{ m_0^{(n)} := \frac{1}{3}\Ues - \operatorname{Re}\hat K_{\mathrm{trans}}(\ii\omega_n) : \hat\rho_0(\omega_n) = 0,\; \omega_n > 0 \right\}, \\
      \MBW(\rho_0) &:= \MBW^{\mathrm{all}}(\rho_0) \cap \left(\frac{1}{3}\Ues,\, \frac{5}{3}\Ues\right).
    \end{aligned}
  \end{equation}
  For any $m_0 \in \R$, $\Dtrans$ has a nonzero purely imaginary root $s = \pm\ii\omega$ ($\omega > 0$) if and only if $m_0 \in \MBW^{\mathrm{all}}(\rho_0)$ (at $\omega = \omega_n$ with $m_0^{(n)} = m_0$). Moreover, $\MBW^{\mathrm{all}}(\rho_0)$ is at most countable, satisfies the strict enclosure $\MBW^{\mathrm{all}}(\rho_0) \subset (-\Ues, \tfrac{5}{3}\Ues)$, and has no accumulation points in $\R\setminus\{\tfrac{1}{3}\Ues\}$; consequently $m_0^{\mathrm{bw}}(\rho_0) := \sup(\{\tfrac{1}{3}\Ues\} \cup \MBW(\rho_0)) < \tfrac{5}{3}\Ues$. For the spherical shell $\rho_{\mathrm{shell}}$, $\Dtrans(s) = \mHF + \tfrac{4}{3}\Ues\frac{1 - \ee^{-2sR_\rho}}{2sR_\rho}$ gives $\MBW^{\mathrm{all}}(\rho_{\mathrm{shell}}) = \{\tfrac{1}{3}\Ues\}$ and $\MBW(\rho_{\mathrm{shell}}) = \emptyset$ identically (zero imaginary roots for every $m_0 \neq \tfrac{1}{3}\Ues$).

  \item \textbf{Uniform Spectral Gap and Paley--Wiener Causal Inverse.} Whenever $m_0 > \tfrac{1}{3}\Ues$ and $m_0 \notin \MBW(\rho_0)$, there exists an explicit $\gamma$-independent spectral gap $\ggap = \ggap(m_0,\rho_0) > 0$ such that every zero of $\Dtrans$ satisfies $\operatorname{Re} s \le -\ggap$ and $\inf_{\operatorname{Re} s \ge -\gamma_1}|\Dtrans(s)| > 0$ for every $0 < \gamma_1 < \ggap$. For every $0 < \gamma_1 < \ggap$, there exists a unique causal resolvent kernel $\Rtrans \in L^1_{\gamma_1}(\R_+)$ such that on every exponentially weighted Banach space
  \begin{equation}\label{eq:Xmu_def}
    X_\mu := \Bigl\{ f \in C^0((-\infty,0];\R^3) : \|f\|_{X_\mu} := \sup_{\tau \le 0}\ee^{\mu\tau}|f(\tau)| < \infty \Bigr\},
    \qquad 0 \le \mu \le \gamma_1,
  \end{equation}
  $\Ltrans: X_\mu \to X_\mu$ is a bounded linear bijection with causal inverse
  \begin{equation}\label{eq:L_inv}
    \begin{aligned}
      (\Ltrans^{-1} f)(\tau) &= \frac{1}{\mHF} f(\tau) + \int_0^\infty \Rtrans(s) f(\tau - s)\,\dd s, \\
      \|\Ltrans^{-1}\|_{X_\mu\to X_\mu} &\le C_{\mathrm{inv}} := \frac{1}{\mHF} + \int_0^\infty \ee^{\mu s}|\Rtrans(s)|\,\dd s < \infty.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{corollary}[Universal Profile-Independent Radius Lower Bound]\label{cor:universal_radius}
For every general admissible radial charge distribution $\rho_0 = e\,\mu_0$ (Definition~\ref{def:admissible}) supported in $\overline{B_{R_\rho}(0)}$ with enclosed charge fraction $q(r) := \mu_0(\overline{B_r(0)})$ ($q(R_\rho)=1$), Newton's shell theorem yields the electrostatic potential $\phi_0(r) = \frac{e}{4\pi}\bigl(\frac{q(r)}{r} + \int_{(r,R_\rho]}\frac{\dd q(s)}{s}\bigr)$ for $r \in (0,R_\rho]$ (with $\phi_0(0) = \frac{e}{4\pi}\int_{(0,R_\rho]}\frac{\dd q(s)}{s}$, so $e^{-1}\phi_0(0) \in [\frac{1}{4\pi R_\rho}, +\infty]$ for both $e > 0$ and $e < 0$), so $e^{-1}\phi_0(r) \ge \frac{1}{4\pi R_\rho}$ on $\overline{B_{R_\rho}}$ and $\Ues = \frac{1}{2}\int \phi_0\,\dd\rho_0 \ge \frac{e^2}{8\pi R_\rho}$ with equality if and only if $\rho_0 = \rho_{\mathrm{shell}}$. Consequently, writing $u_\rho := \frac{4\pi R_\rho\Ues}{e^2} \ge \tfrac{1}{2}$ (so $R_\rho/r_e = u_\rho(1 + m_0/\Ues)$ for fixed positive observed mass $\mobs > 0$), $\inf_{\mu_0} u_\rho = \tfrac{1}{2}$ is attained if and only if $\rho_0 = \rho_{\mathrm{shell}}$, and the strict integrated Dominant-Energy no-runaway condition $m_0 > \tfrac{1}{3}\Ues$ ($\mobs > \tfrac{4}{3}\Ues > 0$, hence $r_e > 0$) enforces the profile-specific lower bound $R_\rho > R_{\mathrm{DEC}}(\rho_0) := \tfrac{4}{3} u_\rho\, r_e$ and the universal lower bound
\begin{equation}\label{eq:universal_radius}
  R_\rho > \frac{2}{3}\, r_e
\end{equation}
across \emph{every} fixed-sign radial charge distribution. At equality $R_\rho = \tfrac{2}{3} r_e$, \emph{only} $\rho_0 = \rho_{\mathrm{shell}}$ attains the critical $\mHF = 0$ boundary $m_0 = \tfrac{1}{3}\Ues$ (with imaginary roots $s = \ii n\pi/R_\rho$, $n \neq 0$), whereas every non-shell profile has strictly larger $u_\rho > \tfrac{1}{2}$ and already lies strictly inside the runaway regime $m_0 < \tfrac{1}{3}\Ues$ at $R_\rho = \tfrac{2}{3} r_e$ for fixed $\mobs > 0$. For the $C_c^{1,1}$ bump $\rho_2$ ($u_{\rho_2} = \tfrac{350}{429}$) and $C_c^2$ bump $\rho_3$ ($u_{\rho_3} = \tfrac{2205}{2431}$) of Section~\ref{sec:numerics}, the strict DEC floors are $R_{\mathrm{DEC}}(\rho_2) = \frac{1400}{1287}\,r_e \approx 1.0878\,r_e$ and $R_{\mathrm{DEC}}(\rho_3) = \frac{2940}{2431}\,r_e \approx 1.2094\,r_e$, and the admissible non-grazing radius set of Theorem~\ref{thm:dec_spectral}(d) is the open interval $(R_{\mathrm{DEC}}(\rho_0), +\infty)$ with the discrete countable grazing radii $\{u_\rho(1 + m_0^{(n)}/\Ues)\,r_e : m_0^{(n)} \in \MBW(\rho_0)\}$ removed (so the largest grazing radius provides a sufficient resonance-free upper cutoff, not a necessary lower bound).
\end{corollary}

For the nonlinear center-manifold analysis, let $F^{\mu\nu}_{\ext} \in C^4(\R^{1,3})$ and define on $\R^{1,3} \times \HH^3$ ($\HH^3 = \{u \in \R^{1,3} : u_\mu u^\mu = 1, u^0 > 0\}$) the manifestly Lorentz-invariant rest-frame field scalars
\begin{equation}\label{eq:Q_invariants}
  Q_0(z,u) := \frac{|e| R_\rho}{\mobs}\sqrt{2 T^{\mu\nu}_{\ext}(z) u_\mu u_\nu},
  \qquad
  Q_k(z,u) := \frac{|e| R_\rho^{k+1}}{\mobs}\bigl\|(\nabla^k F_{\ext})_{\rf}(z,u)\bigr\|_{\HS}
  \quad (k = 1,2,3,4).
\end{equation}

\begin{definition}[Admissible Slow-Field Collar]\label{def:collar}
Given $F^{\mu\nu}_{\ext} \in C^4(\R^{1,3})$, a pair $(\mathcal{U}_\eta, \chi_{\ext})$ consisting of a domain $\mathcal{U}_\eta \subset \R^{1,3}\times\HH^3$ and a smooth cutoff $\chi_{\ext} \in C^2(\R^{1,3}\times\HH^3; [0,1])$ is an \emph{admissible slow-field collar of scale $\eta > 0$} (with collar constant $C_{\mathrm{col}} \ge 1$ independent of $\eta$ and $\gamma$) if:
\begin{enumerate}[label=(C\arabic*)]
  \item $\chi_{\ext}(z,u) \equiv 1$ for all $(z,u) \in \mathcal{U}_\eta$;
  \item \emph{Ball-margin slow-field bounds:} for every $(z,u) \in \supp\,\chi_{\ext}$ and every rest-frame spatial offset $\xi^\mu = \sum_{a=1}^3 \xi_a e^\mu_a$ orthogonal to $u$ with $|\bv{\xi}| \le R_\rho$,
  \begin{equation}\label{eq:collar_ball}
    Q_k(z + \xi,\, u) \le C_{\mathrm{col}}\,\eta^{k+1} \qquad (k = 0,1,2,3,4);
  \end{equation}
  \item \emph{Closed rest-frame cutoff derivatives:} writing $\nabla_{\mathrm{rest}} = (u^\mu\partial_\mu, e^\mu_a\partial_\mu)$ and $\nabla_u = (e^\mu_a\partial_{u^\mu})$ on $\R^{1,3}\times\HH^3$, everywhere on $\R^{1,3}\times\HH^3$,
  \[
    \begin{aligned}
      |\nabla_{\mathrm{rest}}\chi_{\ext}| &\le C_{\mathrm{col}}\frac{\eta}{R_\rho},
      \qquad |\nabla_u\chi_{\ext}| \le C_{\mathrm{col}},
      \qquad |\nabla_{\mathrm{rest}}^2\chi_{\ext}| \le C_{\mathrm{col}}\frac{\eta^2}{R_\rho^2}, \\
      |\nabla_{\mathrm{rest}}\nabla_u\chi_{\ext}| &\le C_{\mathrm{col}}\frac{\eta}{R_\rho},
      \qquad |\nabla_u^2\chi_{\ext}| \le C_{\mathrm{col}}.
    \end{aligned}
  \]
\end{enumerate}
\end{definition}

Fix $\chi \in C^\infty([0,\infty);[0,1])$ with $\chi|_{[0,1]} \equiv 1$ and $\chi|_{[2,\infty)} \equiv 0$, and set $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf} := \chi_{\ext}\mathbf{F}^{\ext}_{\rf}$. Definition~\ref{def:collar} is satisfied cleanly, with explicit $C_{\mathrm{col}}$ independent of $\gamma$, in all four canonical physical regimes:
\begin{itemize}
  \item \emph{Uniform fields} ($F^{\mu\nu}_{\ext} \equiv \mathrm{const}$, so $Q_1 = \dots = Q_4 \equiv 0$): $\mathcal{U}_\eta = \{Q_0 \le \eta\}$ and Lorentz-invariant $\chi_{\ext}(z,u) = \chi(Q_0(u)/\eta)$ (uniform in all $\gamma \ge 1$).
  \item \emph{Compactly supported $C_c^4$ plane-wave laser pulses} ($F^{\mu\nu}_{\ext}(\phi) = \sum_{j=1}^2 f_j(\phi)(k^\mu\epsilon_j^\nu - k^\nu\epsilon_j^\mu)$ with $k_\mu k^\mu = 0$, $k_\mu\epsilon_j^\mu = 0$, $\epsilon_{i\,\mu}\epsilon_j^\mu = -\delta_{ij}$, $f \in C_c^4(\R;\R^2)$): for any light-cone frequency scale $h_0 > 0$ obeying $\max_{0\le m\le 4}\bigl(c_m h_0^{m+1}\frac{|e|R_\rho^{m+1}}{\mobs}\|f^{(m)}\|_{L^\infty}\bigr)^{1/(m+1)} \le \eta$, $\mathcal{U}_\eta = \{h(u) \le h_0\}$ ($h(u) := k_\mu u^\mu > 0$) and Lorentz-invariant null cutoff $\chi_{\ext}(z,u) = \chi(h(u)/h_0)$ satisfy (C1)--(C3) with global spatial margin ($Q_k(z+\xi,u) \le 2^{k+1}\eta^{k+1}$ for all $z+\xi \in \R^{1,3}$) and $|\nabla_u(h/h_0)| = h/h_0 \le 2$, strictly uniform in $\gamma_0 \in [1,\infty)$.
  \item \emph{Kunze--Spohn scaled fields} ($F_{\ext}(x) = \varepsilon\tilde F(\varepsilon x)$, $\tilde F \in C_b^4(\R^{1,3})$): for any lab-frame velocity ceiling $\gamma_{\max} \ge 1$ with $\max(\varepsilon R_\rho, \frac{|e|R_\rho\varepsilon}{\mobs})\gamma_{\max} \le c_{\tilde F}\eta$, $\mathcal{U}_\eta = \{n_\mu u^\mu \le \gamma_{\max}\}$ and $\chi_{\ext}(z,u) = \chi(n_\mu u^\mu/\gamma_{\max})$ satisfy (C1)--(C3) with global spatial margin and constants strictly independent of $\gamma_{\max}$.
  \item \emph{General widened-collar fields:} whenever $Q_3 \le 3\eta^4$ and $Q_4 \le 3\eta^5$ hold on the widened collar $\mathcal{W}_{3\eta} := \{Q_k \le 3\eta^{k+1}\}_{k=0}^2$, the cutoff $\chi_{\ext} = \prod_{k=0}^2 \chi(Q_k/\eta^{k+1})$ ($\supp\,\chi_{\ext} \subset \{Q_k \le 2\eta^{k+1}\}_{k=0}^2$) satisfies (C2) automatically for $\eta \le \tfrac{1}{4}$ because $|\partial_s Q_k(z+s\hat\xi,u)| \le Q_{k+1}/R_\rho$ keeps the entire ball $|\bv{\xi}| \le R_\rho$ inside $\mathcal{W}_{3\eta}$, and satisfies (C3) because $\chi'(Q_k/\eta^{k+1})$ is supported on $\{Q_k \ge \eta^{k+1} > 0\}$ (away from the square-root singularity at $Q_k = 0$) with $Q_4 \le 3\eta^5$ controlling $\nabla_{\mathrm{rest}}^2(Q_2/\eta^3)$.
\end{itemize}

\begin{theorem}[6D Lorentz-Covariant Slow Center Manifold, Caustic Exclusion, and Causal Attraction]\label{thm:center_manifold}
Let $\rho_0 \in C_c^2(B_{R_\rho})$ be a smooth admissible radial charge profile (Definition~\ref{def:admissible}), assume $m_0 > \tfrac{1}{3}\Ues$ with $m_0 \notin \MBW(\rho_0)$, let $(\mathcal{U}_\eta, \chi_{\ext})$ be an admissible slow-field collar (Definition~\ref{def:collar}), and set $\mu := \tfrac{1}{2}\ggap > 0$. There exist constants $\eta_0, M, L_1, L_2 > 0$ depending only on $(m_0,\rho_0, C_{\mathrm{col}})$---strictly independent of $\gamma$---such that for every $0 < \eta \le \eta_0$:
\begin{enumerate}[label=(\alph*)]
  \item \textbf{Existence, Uniqueness, $C^1$ Regularity, and Caustic Exclusion of the Cut-Off Slow Manifold.} On the closed $C^{1,1}$ history ball
  \[
    \begin{aligned}
      \mathcal{B}_{M,L_1,L_2} := \Bigl\{\bv{\alpha} \in C_b^{1,1}((-\infty,0];\R^3) :\;
      &\|\bv{\alpha}\|_\infty \le \frac{M\eta}{R_\rho},\;
      \Lip(\bv{\alpha}) \le \frac{L_1\eta^2}{R_\rho^2}, \\
      &\Lip(\dot{\bv{\alpha}}) \le \frac{L_2\eta^3}{R_\rho^3}\Bigr\} \subset X_\mu,
    \end{aligned}
  \]
  each frame $(z_0,u_0,e_0)$ admits a unique backward solution $\bv{\alpha}^*_{z_0,u_0,e_0} \in \mathcal{B}_{M,L_1,L_2}$ of the \emph{cut-off} functional equation~\eqref{eq:rf_functional} in the purely retarded sector ($\mathbf{F}^{\free}_{\rf} \equiv \mathbf{0}$, with $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$). Evaluating $\mathcal{A}_{\mathrm{slow}}(z_0,u_0,e_0) := \bv{\alpha}^*_{z_0,u_0,e_0}(0)$ defines a unique $C^1$ slow invariant manifold $\mathcal{M}_\eta$ (six-dimensional in the mechanical degrees of freedom $(\mathbf{z},\mathbf{u}) \in \R^3\times\R^3$ on each constant-time Cauchy slice, and a seven-dimensional extended spacetime graph over $\R^{1,3}\times\HH^3$ when $F_{\ext}$ is time-dependent) with triad-independent 4-acceleration
  \[
    a^\mu_{\mathrm{slow}}(z,u) := \sum_{a=1}^3 \mathcal{A}_{\mathrm{slow},a}(z,u,e)\,e^\mu_a,
  \]
  which is $SO^+(1,3)$-equivariant under $(F_{\ext},\chi_{\ext}) \mapsto (\Lambda_* F_{\ext},\,\chi_{\ext}\circ\Lambda^{-1})$. Everywhere on $\mathcal{M}_\eta$, $|\bv{\alpha}^*(\tau)| R_\rho \le M\eta \le \tfrac{1}{5} < 1$ (excluding foliation caustics uniformly in $\gamma$), and every trajectory segment of $\mathcal{M}_\eta$ remaining inside the collar $\mathcal{U}_\eta$ is an exact, un-cut-off solution of the coupled 3+1D Maxwell--Lorentz PDE--ODE~\eqref{eq:maxwell}--\eqref{eq:eom} on that interval with retarded field $F^{\mu\nu}_{\ret}[z^*,e^*]$ ($F^{\mu\nu}_{\free} \equiv 0$).

  \item \textbf{A Priori Caustic Exclusion and Causal Attraction via 3+1D Kirchhoff Reduction.} Let $(z,u,e,F^{\mu\nu})$ be an existing caustic-free ($|\bv{\alpha}(\tau)|R_\rho < 1$ on $[-\taumax, T_{\mathrm{exit}})$) forward solution of the coupled PDE--ODE~\eqref{eq:maxwell}--\eqref{eq:eom} with $T_{\mathrm{exit}} \in (0,\infty]$: specifically, the equation of motion~\eqref{eq:eom} holds on $[0, T_{\mathrm{exit}})$ with $(z(\tau),u(\tau)) \in \mathcal{U}_\eta$ for all $\tau \in [0, T_{\mathrm{exit}})$ (or identically the cut-off equation with $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$ on $[0, T_{\mathrm{exit}})$), $\bv{\alpha} \in C^{1,1}([-\taumax, T_{\mathrm{exit}});\R^3)$ extends a past history $\bv{\alpha}_{\mathrm{init}}$ on $[-\taumax,0]$ with $C^1$-compatible splicing across $\tau = 0$ ($\bv{\alpha}(0^+) = \bv{\alpha}_{\mathrm{init}}(0^-)$, $\dot{\bv{\alpha}}(0^+) = \dot{\bv{\alpha}}_{\mathrm{init}}(0^-)$, automatic for any global or compatible Cauchy trajectory), and Maxwell's equations~\eqref{eq:maxwell} hold on the causal domain $J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})}) \cap \{t \ge t_0\}$ above the flat initial Cauchy slice
  \[
    t = t_0 := \min_{|\bv{\xi}| \le R_\rho} x^0(0,\bv{\xi}) = z^0(0) - \gamma_0 v_0 R_\rho,
    \qquad \gamma_0 := u^0(0),\quad v_0 := |\mathbf{v}(0)|.
  \]
  Extend $(z,u,e)$ smoothly prior to $-\taumax$ with $|\bv{\alpha}(\tau')|R_\rho \le \tfrac{1}{5}$ on $(-\infty,-\taumax]$ (e.g.\ smoothly tapering $\bv{\alpha}$ to $0$, asymptotically inertial as $\tau' \to -\infty$). As proved in Step~3.4, the caustic-free worldtube foliation is strictly achronal and obeys $\mathcal{W}_{(0,T_{\mathrm{exit}})} \subset \{t > t_0\}$, $\mathcal{W}_{[0,T_{\mathrm{exit}})} \subset \{t \ge t_0\}$, and $\mathcal{W}_{(-\infty,-\taumax]} \subset \{t < t_0\}$ (under the initial proximity bound below keeping $|\bv{\alpha}_{\mathrm{init}}|R_\rho \le \tfrac{1}{5}$ on $[-\taumax,0]$). Consequently, $F^{\mu\nu}_{\ret}[z,e]$ is uniquely and globally well-defined on the flat slice $\{t = t_0\}$ (depending solely on $\tau' \le 0$) and on $J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})}) \cap \{t \ge t_0\}$ (depending solely on $\tau' < T_{\mathrm{exit}}$, never referencing any extension beyond $T_{\mathrm{exit}}$), solving $\partial_\mu F^{\mu\nu}_{\ret} = J^\nu$ on every compact causal slice $D_T := J^-(\mathcal{W}_{[0,T]}) \cap \{t \ge t_0\}$ ($T \in (0,T_{\mathrm{exit}})$); hence $F^{\mu\nu} = F^{\mu\nu}_{\ret}[z,e] + F^{\mu\nu}_{\free}$ holds identically on $J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})}) \cap \{t \ge t_0\}$, where $F^{\mu\nu}_{\free}$ is the global vacuum Maxwell solution launched from Cauchy data $(\delta\mathbf{E}_0, \delta\mathbf{B}_0)$ on $\{t = t_0\}$ (agreeing with $(\mathbf{E}-\mathbf{E}_{\ret}[z,e],\mathbf{B}-\mathbf{B}_{\ret}[z,e])$ on $\{t = t_0\} \cap J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})})$). Assume small initial $C^1$ proximity to the slow manifold,
  \[
    \|\bv{\alpha}_{\mathrm{init}} - \bv{\alpha}^*_{\theta_0}\|_{[-\taumax,0]} + R_\rho\|\dot{\bv{\alpha}}_{\mathrm{init}} - \dot{\bv{\alpha}}^*_{\theta_0}\|_{[-\taumax,0]} \le \frac{\delta_1}{R_\rho},
  \]
  and small rest-frame free radiation $\sup_{\tau \in [0,T_{\mathrm{exit}})}\bigl(|\mathbf{F}^{\free}_{\rf}(\tau)| + R_\rho|\frac{\dd}{\dd\tau}\mathbf{F}^{\free}_{\rf}(\tau)|\bigr) \le \frac{\mobs\,\delta_2}{R_\rho}$ ($\delta_1, \delta_2 \le \delta_*(m_0,\rho_0,C_{\mathrm{col}})$ sufficiently small). (Part~(b) thus provides an a priori stability and attraction estimate for existing caustic-free $C^{1,1}$-spliced forward solutions with controlled orbit-long free-radiation forcing; a standalone global-in-time Cauchy existence and continuation theorem from arbitrary initial PDE--ODE data remains open, see Open Question~7.2.) Then the uniform quantitative caustic-exclusion bound $|\bv{\alpha}(\tau)| R_\rho \le \tfrac{1}{5}$ holds throughout $[0, T_{\mathrm{exit}})$ (so a maximal caustic-free solution cannot terminate via foliation-caustic blow-up $|\bv{\alpha}|R_\rho \to 1^-$ while remaining inside $\mathcal{U}_\eta$, and $F^{\mu\nu}_{\ret}[z,e]$ on $\mathcal{W}_{[0,T_{\mathrm{exit}})}$ is strictly independent of the past extension prior to $-\taumax$ by Theorem~\ref{thm:covariant_reduction}(b)), and with $\mu := \tfrac{1}{2}\ggap$ and the causal free-radiation envelope
  \[
    M(\tau) := \frac{\delta_1}{R_\rho}\ee^{-\mu\tau} + \frac{1}{\mobs}\sup_{0 \le s \le \tau}\ee^{-\mu(\tau-s)}\Bigl(|\mathbf{F}^{\free}_{\rf}(s)| + R_\rho\bigl|\tfrac{\dd}{\dd s}\mathbf{F}^{\free}_{\rf}(s)\bigr|\Bigr),
  \]
  the trajectory is attracted to $\mathcal{M}_\eta$ according to
  \begin{equation}\label{eq:exp_attract}
    \bigl|a^\mu(\tau) - a^\mu_{\mathrm{slow}}(z(\tau),u(\tau))\bigr|_{\rf} \le C_{\mathrm{att}}\, M(\tau) \qquad \bigl(\forall\,\tau \in [0, T_{\mathrm{exit}})\bigr).
  \end{equation}
  In particular, writing $\mathbf{z}_0 := \mathbf{z}(0)$ for the spatial center on $\{t = t_0\}$:
  \begin{enumerate}[label=(\roman*)]
    \item \emph{Pure exponential attraction (compactly supported finite-transit regime):} If $(\delta\mathbf{E}_0,\delta\mathbf{B}_0)$ on $\{t = t_0\}$ is smooth and compactly supported in $B_{R_{\mathrm{rad}}}(\mathbf{z}_0)$ with sufficiently small lab-frame $C^1$ norm $\tilde\delta_2$ (with smallness threshold depending on $v_{\max}, R_{\mathrm{rad}}$ via the boost/Kirchhoff conversion to $\delta_2$) \emph{and} $F^{\mu\nu}_{\free}$ clears the worldtube after a finite transit time $\tau_{\mathrm{trans}} < T_{\mathrm{exit}}$---in particular, whenever the orbit is uniformly subluminal, $\sup_{\tau \in [0,T_{\mathrm{exit}})} |\mathbf{v}(\tau)| \le v_{\max} < 1$, and $T_{\mathrm{exit}} > \tau_{\mathrm{trans}}(v_{\max}, R_{\mathrm{rad}}, R_\rho)$ (automatically holding for global subluminal orbits $T_{\mathrm{exit}} = \infty$ or finite collar segments exceeding $\tau_{\mathrm{trans}}$), or whenever $\supp(\delta\mathbf{E}_0,\delta\mathbf{B}_0)$ lies strictly ahead of any future Rindler horizon and clears before $T_{\mathrm{exit}}$---then $|a^\mu(\tau) - a^\mu_{\mathrm{slow}}(z(\tau),u(\tau))|_{\rf} \le C_{\mathrm{att}}(\delta_1 + \delta_2\ee^{\mu\tau_{\mathrm{trans}}})R_\rho^{-1}\ee^{-\mu\tau}$ for all $\tau \in [0, T_{\mathrm{exit}})$.
    \item \emph{Weighted Sobolev radiation:} If $(\delta\mathbf{E}_0,\delta\mathbf{B}_0)$ on $\{t = t_0\}$ lies in the $\mathbf{z}_0$-centered weighted Sobolev space $H^2_\sigma(\R^3; \mathbf{z}_0)$ with dimensionless weight $\langle(\mathbf{x}-\mathbf{z}_0)/R_\rho\rangle^\sigma := (1 + |\mathbf{x}-\mathbf{z}_0|^2/R_\rho^2)^{\sigma/2}$ ($\sigma > 1$) and small dimensionless weighted norm
    \[
      \tilde\delta_2 := \frac{|e|}{\mobs} R_\rho^{-1/2}\sum_{|\beta|\le 2} R_\rho^{|\beta|}\bigl\|\langle(\cdot - \mathbf{z}_0)/R_\rho\rangle^\sigma \partial^\beta(\delta\mathbf{E}_0,\delta\mathbf{B}_0)\bigr\|_{L^2(\R^3)} \le \tilde\delta_*(v_{\max},m_0,\rho_0,C_{\mathrm{col}},\sigma)
    \] and $\sup_{\tau \in [0,T_{\mathrm{exit}})} |\mathbf{v}(\tau)| \le v_{\max} < 1$, then 3+1D Kirchhoff decay yields $|a^\mu(\tau) - a^\mu_{\mathrm{slow}}(z(\tau),u(\tau))|_{\rf} \le C_{\mathrm{att}}\frac{\delta_1}{R_\rho}\ee^{-\mu\tau} + C'_{\mathrm{att}}(v_{\max})\frac{\tilde\delta_2}{R_\rho}(1 + \tau/R_\rho)^{-\sigma}$ for all $\tau \in [0, T_{\mathrm{exit}})$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Rindler-Horizon Linear-Forcing Scaling Obstruction for Eternally Hyperbolic Orbits]\label{rem:rindler_horizon}
The finite-transit / uniform-subluminality hypothesis in Theorem~\ref{thm:center_manifold}(b)(i)--(ii) reflects an obstruction for weighted-space $X_\mu$ peeling estimates when an orbit approaches null infinity. Along an unperturbed eternally hyperbolic slow orbit $z^\mu(\tau) = (\alpha^{-1}\sinh(\alpha\tau),0,0,\alpha^{-1}(\cosh(\alpha\tau)-1))$ in a uniform electric field ($\alpha = \Theta(\eta/R_\rho)$, $\sup_{\tau\ge 0}|\mathbf{v}(\tau)| = 1$), a smooth compactly supported free Maxwell pulse centered across the future Rindler horizon $x^3 = -\alpha^{-1}$ never completes a finite-time transit across the worldtube: along the unperturbed hyperbola, 3+1D peeling yields the local rest-frame field decay \emph{upper bound} $O(\ee^{-2\alpha\tau})$ across all polarizations (outgoing $O(r^{-1})$ fields redshifted by $\ee^{-\alpha\tau}$, boost-invariant longitudinal $O(r^{-2})$ fields, and incoming $O(r^{-3})$ fields blueshifted by $\ee^{+\alpha\tau}$ along $r \approx t \sim \frac{1}{2\alpha}\ee^{\alpha\tau}$). When $2\alpha < \mu$ (as holds for $\alpha = \Theta(\eta/R_\rho) \ll \mu$), this proved peeling upper bound is slower than $\ee^{-\mu\tau}$ and therefore prevents any weighted-space $X_\mu$ argument relying solely on peeling upper bounds from certifying membership of $\mathbf{F}^{\free}_{\rf}$ in $X_\mu$, explaining why our proof of Part~(b)(i)--(ii) assumes finite transit. We emphasize that a peeling upper bound alone does not prove a generic lower-bound obstruction to faster decay: establishing a \emph{conjectured} nonvanishing leading $O(\ee^{-2\alpha\tau})$ worldtube-averaged force coefficient for an explicit dipolar ($m = 0, \pm 1$) horizon-straddling wave packet (higher azimuthal modes $|m| \ge 2$ have vanishing vector-valued angular average over an axially symmetric ball), and proving a strictly slower-than-$\ee^{-\mu\tau}$ lower bound on the coupled nonlinearly perturbed worldtube trajectory, remains open. In this regime the general causal bound~\eqref{eq:exp_attract} remains valid and tracks whatever horizon-limited decay rate $M(\tau)$ exhibits.
\end{remark}

\begin{theorem}[Uniform-in-$\gamma$ Convergence to Covariant Landau--Lifshitz, Exact Born Hyperbolic Law, and Relativistic Abraham Collapse]\label{thm:ll_abraham}
For Parts~(a)--(b), assume the hypotheses of Theorem~\ref{thm:center_manifold}, let $(z(\tau),u(\tau))$ be a trajectory on $\mathcal{M}_\eta$, and let $(z_{\LL},u_{\LL})$ solve the un-cut-off covariant Landau--Lifshitz equation~\eqref{eq:ll_intro} with observed mass $\mobs = m_0 + \Ues$. Part~(c) holds for every general admissible radial charge profile $\rho_0 = e\,\mu_0$ of Definition~\ref{def:admissible} (independent of $m_0$ and external-field collars) via the symmetric pair-force integral~\eqref{eq:Fself_sym}; Part~(d) holds for every general admissible radial profile (with the ultra-relativistic relative inertia ratios restricted to $m_0 > 0$).
\begin{enumerate}[label=(\alph*)]
  \item \textbf{General $C^4$ External Fields ($O(\eta^2)$ on $O(R_\rho/\eta)$).} Along every segment of $(z(\tau),u(\tau))$ inside $\mathcal{M}_\eta \cap \mathcal{U}_\eta$,~\eqref{eq:ll_intro} holds up to a covariant force residual $R_{\LL}^\mu$ orthogonal to $u^\mu$ obeying $|R_{\LL}(\tau)|_{\rf} \le C_{\LL}(m_0,\rho_0,C_{\mathrm{col}})\frac{\mobs}{R_\rho}\eta^3$. Moreover, for every fixed horizon $T_0 > 0$, there exists $\eta_1 = \eta_1(T_0,m_0,\rho_0,C_{\mathrm{col}}) \in (0,\eta_0]$ such that for every $0 < \eta \le \eta_1$, whenever $(z(\tau),u(\tau)) \in \mathcal{M}_\eta \cap \mathcal{U}_\eta$ for all $\tau \in [0, T_{\mathrm{end}}]$ with $T_{\mathrm{end}} := \min(T_{\mathrm{exit}}, T_0 R_\rho/\eta)$ (in particular $T_{\mathrm{end}} = T_0 R_\rho/\eta$ whenever the slow orbit remains in $\mathcal{U}_\eta$ over $[0, T_0 R_\rho/\eta]$), the un-cut-off LL trajectory $(z_{\LL},u_{\LL})$ with matching initial data in $\mathcal{U}_\eta$ stays inside $\supp\chi_{\ext}$ on $[0, T_{\mathrm{end}}]$ and obeys
  \begin{equation}\label{eq:gen_tracking}
    \sup_{0 \le \tau \le T_{\mathrm{end}}}
    \Bigl(\bigl|\Lambda(\tau)^{-1}(u(\tau) - u_{\LL}(\tau))\bigr| + \frac{\eta}{R_\rho}\bigl|\Lambda(\tau)^{-1}(z(\tau) - z_{\LL}(\tau))\bigr|\Bigr)
    \le C_1(T_0,m_0,\rho_0,C_{\mathrm{col}})\,\eta^2.
  \end{equation}

  \item \textbf{Macroscopic Radiation-Damping Horizon $O(R_\rho/\eta^2)$ ($\Delta\gamma/\gamma_0 = O(1)$).} For every fixed $O(1)$ horizon constant $c_0 > 0$, there exists $\eta_{\mathrm{mac}} = \eta_{\mathrm{mac}}(c_0,m_0,\rho_0,C_{\mathrm{col}}) \in (0,\eta_0]$ such that for every $0 < \eta \le \eta_{\mathrm{mac}}$ and matching initial data in $\mathcal{U}_\eta$ (at $\phi_{\mathrm{in}}$ in~(i) and $\tau = 0$ in~(ii)):
  \begin{enumerate}[label=(\roman*)]
    \item \emph{Compactly supported relativistic plane-wave laser pulse} $F^{\mu\nu}_{\ext}(\phi) = \sum_{j=1}^2 f_j(\phi)(k^\mu\epsilon_j^\nu - k^\nu\epsilon_j^\mu)$ ($\phi = k\cdot x$, $k_\mu k^\mu = 0$, $k_\mu\epsilon_j^\mu = 0$, $\epsilon_{i\,\mu}\epsilon_j^\mu = -\delta_{ij}$, $f_j \in C_c^4(\R)$ supported in $[\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$): equipping $F_{\ext}$ with the Lorentz-invariant null collar $\mathcal{U}_\eta = \{h(u) \le h_0\}$ (Definition~\ref{def:collar}), initial datum $h(\phi_{\mathrm{in}}) \in [\tfrac{1}{2}h_0, \tfrac{3}{4}h_0]$ ($h(\tau) := k_\mu u^\mu(\tau) > 0$), and pulse phase duration $\phi_{\mathrm{out}} - \phi_{\mathrm{in}} \le c_0 h(\phi_{\mathrm{in}}) R_\rho/\eta^2$, the trajectory remains strictly inside $\mathcal{U}_\eta$ across $[\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$, and the net pulse energy-loss error satisfies
    \begin{equation}\label{eq:pw_tracking}
      \frac{|h(\phi_{\mathrm{out}}) - h_{\LL}(\phi_{\mathrm{out}})|}{h(\phi_{\mathrm{in}})} \le C'_{\mathrm{pw}}(c_0,m_0,\rho_0,C_{\mathrm{col}})\,\eta^2.
    \end{equation}
    \item \emph{Uniform magnetic field} ($\mathbf{E} = 0$, $\mathbf{B} = B_0\hat{\mathbf{e}}_3$, $b := |\omega_B| R_\rho$): equipping $F_{\ext}$ with the canonical Lorentz-invariant velocity collar $\mathcal{U}_\eta := \{Q_0(u) \le \eta\}$ ($Q_0(u) = b\sqrt{2\gamma^2 - 1 - 2(u^3)^2} = \allowbreak b\sqrt{1 + 2|u_\perp|^2}$) and cutoff $\chi_{\ext}(u) := \chi(Q_0(u)/\eta)$ (Definition~\ref{def:collar}), for planar initial data ($u_z = 0$) the collar $\mathcal{U}_\eta$ is \emph{forward-invariant} under the slow-manifold flow for all $\tau \ge 0$ across all $b \ge 0$---with \emph{strict inward motion} $\dot\gamma|_{\partial\mathcal{U}_\eta} < 0$ everywhere on the boundary whenever $0 < b < \eta$ (whereas $b = 0$ is exact inertial motion, $b = \eta$ reduces to the stationary boundary equilibrium $\mathcal{U}_\eta \cap \{u_z=0\} = \{(1,\mathbf{0})\}$ with $Q_0 \equiv \eta$, and $b > \eta$ gives $\mathcal{U}_\eta = \emptyset$)---and across the entire macroscopic radiation-damping horizon $0 \le \tau \le c_0 R_\rho/\eta^2$,
    \begin{equation}\label{eq:syn_tracking}
      \sup_{0 \le \tau \le c_0 R_\rho / \eta^2} \frac{|\gamma(\tau) - \gamma_{\LL}(\tau)|}{\gamma(0)} \le C_{\mathrm{syn}}(c_0,m_0,\rho_0,C_{\mathrm{col}})\,\eta^2.
    \end{equation}
    (By boost invariance of $\mathbf{B} = B_0\hat{\mathbf{e}}_3$ along $\hat{\mathbf{e}}_3$ and $SO^+(1,3)$-equivariance of $\mathcal{M}_\eta$, forward invariance of $\mathcal{U}_\eta$---with strict inward motion on $\partial\mathcal{U}_\eta$ for $0 < b < \eta$ and uniform longitudinal equilibria $u_\perp = \mathbf{0}$ at $b = \eta$---and~\eqref{eq:syn_tracking} extend identically to arbitrary 3D helical initial data $u_z \neq 0$.)
  \end{enumerate}

  \item \textbf{Universal Born Hyperbolic Finite-Size Law.} Along exact hyperbolic motion $z^\mu(\tau) = (\alpha^{-1}\sinh(\alpha\tau),0,0,\alpha^{-1}(\cosh(\alpha\tau)-1))$ ($\alpha R_\rho < 1$, arbitrary $\gamma = \cosh(\alpha\tau) \in [1,\infty)$), the covariant ALD radiation-reaction force vanishes identically, while the symmetric pair-force Fermi--Walker retarded self-force~\eqref{eq:Fself_sym} (agreeing with~\eqref{eq:eom} for $\rho_0 \in C_c^2(B_{R_\rho})$ and with the distributional half-sum for $\rho_{\mathrm{shell}}$) of \emph{every} general admissible radial charge $\rho_0$ obeys the universal moment identity
  \begin{equation}\label{eq:born_law}
    F^\mu_{\self}(\tau) = -\meff(\alpha)\, a^\mu(\tau),
    \qquad
    \frac{\meff(\alpha)}{\Ues} = 1 - \frac{M_2(\rho_0)}{3 M_0(\rho_0)}\,\alpha^2 + O\bigl((\alpha R_\rho)^4\bigr),
  \end{equation}
  where $M_k(\rho_0) := \int_0^{2R_\rho} s^k\Ktrans(s)\,\dd s$. For the spherical shell, $M_2/(3M_0) = \tfrac{4}{9} R_\rho^2$ recovers the known hyperbolic finite-size coefficient of Nodvik~\cite{Nodvik1964} and Steane~\cite[Eqs.~(28)--(29)]{Steane2015}; Eq.~\eqref{eq:born_law} extends this universally across all fixed-sign finite-energy radial measures, yielding $\tfrac{7}{45} R_\rho^2$ for the $C_c^{1,1}$ bump $\rho_2(r) \propto (1 - r^2/R_\rho^2)^2_+$ and $\tfrac{12}{95} R_\rho^2$ for the $C_c^2$ bump $\rho_3(r) \propto (1 - r^2/R_\rho^2)^3_+$.

  \item \textbf{Exact Relativistic Inertia Collapse of the Non-Covariant Abraham Model.} For any lab-rigid radial charge $\rho_{\Abr}(t,\mathbf{x}) = \rho_0(|\mathbf{x}-\mathbf{v}t|)$ at constant velocity $\mathbf{v}$ ($0 < v < 1$, $\gamma = (1-v^2)^{-1/2}$), the exact electromagnetic field momentum~\cite[Sec.~4.1]{Spohn2004} is
  \begin{equation}\label{eq:abraham_P}
    \frac{\mathbf{P}^{\Abr}_{\mathrm{EM}}(\mathbf{v})}{\Ues} = \frac{\hat{\mathbf{v}}}{v}\left(\frac{1 + v^2}{2v}\ln\frac{1+v}{1-v} - 1\right),
  \end{equation}
  giving anisotropic transverse and longitudinal electromagnetic masses
  \begin{equation}\label{eq:abraham_masses}
    \frac{m_\perp^{\Abr}(v)}{\Ues} := \frac{|\mathbf{P}^{\Abr}_{\mathrm{EM}}|}{\gamma v\,\Ues} = \frac{4}{3} - \frac{2}{15} v^2 + O(v^4),
    \qquad
    \frac{m_\parallel^{\Abr}(v)}{\Ues} := \frac{1}{\gamma^3\Ues}\frac{\dd|\mathbf{P}^{\Abr}_{\mathrm{EM}}|}{\dd v} = \frac{4}{3} - \frac{2}{5} v^2 + O(v^4).
  \end{equation}
  As $\gamma \to \infty$, $m_\perp^{\Abr}(\gamma)/\Ues \sim \frac{2\ln(2\gamma)-1}{\gamma} \to 0$ and $m_\parallel^{\Abr}(\gamma)/\Ues \sim \frac{2}{\gamma} \to 0$. Consequently, for any strictly positive bare mass $m_0 > 0$ (so $\mobs = m_0 + \Ues > \Ues > 0$), the effective transverse inertia $m_0 + m_\perp^{\Abr}(\gamma)$ exhibits an $O(1)$ ultra-relativistic relative deficit $\Ues/(m_0 + \Ues)$ compared with the covariant rest mass $\mobs$ (corresponding to a relative shift $\Ues/m_0$ in the inverse-inertia prefactor $(m_0 + m_\perp^{\Abr})^{-1}$).
\end{enumerate}
\end{theorem}

\section*{Idea of the Proof}

The proof connects four analytical steps that remain uniformly controlled at arbitrarily high Lorentz factor $\gamma \ge 1$, complemented by interval-arithmetic spectral certification in Section~\ref{sec:numerics}.

\emph{1. Derivative-loss-free reduction and radial light-cone coarea (Theorem~\ref{thm:covariant_reduction}).}
Projecting the coupled 3+1D Maxwell--Lorentz equation onto the Fermi--Walker rest frame $\{e^\mu_a(\tau)\}$ isolates an exact $\tfrac{1}{g}\cdot g = 1$ Jacobian cancellation inside the retarded 4D integral, eliminating both $\dot{\bv{\alpha}}$ and $1/\mathcal{R}^2$ singularities. Linearizing around constant velocity splits the self-force into an instantaneous $g$-factor virial term $+\tfrac{1}{3}\Ues\bv{\alpha}$---which shifts the high-frequency bare inertia to $\mHF = m_0 - \tfrac{1}{3}\Ues$---and a causal convolution $-\Ktrans * \bv{\alpha}$ with a nonnegative chord kernel integrating to $\tfrac{4}{3}\Ues$, cancelling the $4/3$ mass paradox to recover $\mobs = m_0 + \Ues$. For the nonlinear remainder $\Ntrans[\bv{\alpha}]$, spatial parity annihilates all quadratic terms, while differentiating the state-dependent light-cone delay directly would appear to lose derivatives on $\rho_0 \in C_c^2(B_{R_\rho})$. We overcome this via a mechanism we call \emph{radial light-cone coarea} (Step~1.10, eq.~\eqref{eq:Fself_coarea}): disintegrating the positive light-cone measure in receiver separation $d = |\bv{\xi}-\bv{\xi}'|$ first at fixed lag $r = \tau - \tau'$ and fixed source point $\bv{\xi}'$ shifts the state-dependent root $d_*[\bv{\beta}]$ purely onto undifferentiated $\rho_0(\mathbf{y}[\bv{\beta}])$ and $\bv{\psi}(\mathbf{y}[\bv{\beta}])$ rather than $\nabla\rho_0$, proving genuine Fr\'echet $C^2$-on-$C^0$ regularity without derivative loss.

\emph{2. Complete $\overline{\C_+}$ spectral classification and Paley--Wiener inverse (Theorem~\ref{thm:dec_spectral}, Corollary~\ref{cor:universal_radius}).}
The boost-invariant entire dispersion function $\Dtrans(s) = \mHF + \hat K_{\mathrm{trans}}(s)$ admits the Herglotz--Stieltjes representation~\eqref{eq:Dtrans_herglotz} on $\{\operatorname{Re} s > 0\}$, whose imaginary part has strict sign for $\operatorname{Im} s \neq 0$, ruling out all non-real unstable roots across every $m_0 \in \R$. Strict monotonicity on $(0,\infty)$ separates the strict integrated-DEC regime $m_0 > \tfrac{1}{3}\Ues$ ($\mHF > 0$) from the unique real runaway pole $s_* > 0$ on $-\Ues < m_0 < \tfrac{1}{3}\Ues$, while Newton's shell theorem yields $\Ues \ge e^2/(8\pi R_\rho)$ and hence the profile-independent radius floor $R_\rho > \tfrac{2}{3} r_e$. On the imaginary axis, $\operatorname{Im}\Dtrans(\ii\omega) = -\frac{\omega}{6\pi}|\hat\rho_0(|\omega|)|^2$ characterizes the countable Bohm--Weinstein grazing set $\MBW^{\mathrm{all}}(\rho_0)$. Whenever $m_0 > \tfrac{1}{3}\Ues$ and $m_0 \notin \MBW(\rho_0)$, $C_c^1$-mollified integration by parts yields a uniform spectral gap $\ggap > 0$, and the weighted Paley--Wiener theorem produces a causal resolvent $\Ltrans^{-1}$ on exponentially weighted spaces $X_\mu$ ($0 \le \mu < \ggap$).

\emph{3. Equivariant $C^1$ slow manifold and causal attraction (Theorem~\ref{thm:center_manifold}).}
Applying $\Ltrans^{-1}$ to the cut-off functional equation inside an admissible $C^4$ slow-field collar yields a Lyapunov--Perron contraction on a closed $C^{1,1}$ backward-history ball $\mathcal{B}_{M,L_1,L_2} \subset X_\mu$ ($\mu = \tfrac{1}{2}\ggap$), paired with a two-weight Fr\'echet differentiability argument ($X_{\mu_1} \hookrightarrow X_{\mu_2}$). This constructs the unique $SO^+(1,3)$-equivariant $C^1$ slow manifold $\mathcal{M}_\eta$ with $\gamma$-uniform caustic exclusion $|\bv{\alpha}^*|R_\rho \le \tfrac{1}{5} < 1$, recovering exact un-cut-off coupled 3+1D PDE--ODE solutions inside $\mathcal{U}_\eta$; for existing caustic-free $C^{1,1}$-spliced forward solutions locally near $\mathcal{M}_\eta$ with controlled free-radiation forcing, 3+1D Kirchhoff decomposition yields the a priori causal attraction bound~\eqref{eq:exp_attract}.

\emph{4. Macroscopic Landau--Lifshitz tracking, Born law, and Abraham collapse (Theorem~\ref{thm:ll_abraham}).}
Expanding $\Ktrans * \bv{\alpha}^*$ via the exact moments $M_0 = \tfrac{4}{3}\Ues$, $M_1 = e^2/(6\pi)$ together with the cubic parity bound~\eqref{eq:N_cubic} shows that trajectories on $\mathcal{M}_\eta \cap \mathcal{U}_\eta$ obey the un-cut-off covariant Landau--Lifshitz equation up to an $O(\eta^3)$ residual, giving uniform-in-$\gamma$ $O(\eta^2)$ tracking while inside $\mathcal{U}_\eta$ on $O(R_\rho/\eta)$ for general $C^4$ collars. Macroscopic $O(R_\rho/\eta^2)$ tracking is then closed in compactly supported $C_c^4$ plane waves via Di Piazza's $1/h$ reduction and in uniform magnetic fields via a reflection-symmetric weighted fixed-point bootstrap enforcing forward invariance of $\mathcal{U}_\eta$. Finally, exact symmetrized hyperbolic integration establishes the universal Born moment law~\eqref{eq:born_law}, while Plancherel evaluation of the lab-rigid field momentum proves the $O(\gamma^{-1}\ln\gamma)$ relativistic inertia collapse of the Abraham model.

\section{Covariant Formulation and Proof of Theorem~\ref{thm:covariant_reduction} and Proposition~\ref{prop:spinning}}
\label{sec:thm1}

\subsection{Proof of Theorem~\ref{thm:covariant_reduction}(a): Covariance, Conservation, and 4-Momentum Balance}

\paragraph{Step 1.1 (Orthonormality and Fermi--Walker evolution).}
The orthonormal tetrad $\{u^\mu, e^\mu_1, e^\mu_2, e^\mu_3\}$ satisfies $u_\mu u^\mu = 1$, $u_\mu e^\mu_a = 0$, $e_{a\mu} e^\mu_b = -\delta_{ab}$, and the completeness identity
\begin{equation}\label{eq:completeness}
  \eta^{\mu\nu} = u^\mu u^\nu - \sum_{a=1}^3 e^\mu_a e^\nu_a,
  \qquad
  \delta^\mu_\nu = u^\mu u_\nu - \sum_{a=1}^3 e^\mu_a e_{a\nu}.
\end{equation}
Differentiating $u_\mu u^\mu = 1$ gives $u_\mu a^\mu = 0$, so $a^\mu = \sum_{a=1}^3 \alpha_a e^\mu_a$ with $\alpha_a := -a_\mu e^\mu_a$ and $a_\mu a^\mu = -|\bv{\alpha}|^2$. Under~\eqref{eq:fw_transport}, $\frac{\dd}{\dd\tau}(u_\mu e^\mu_a) = a_\mu e^\mu_a + u_\mu(\alpha_a u^\mu) = -\alpha_a + \alpha_a = 0$ and $\frac{\dd}{\dd\tau}(e_{a\mu} e^\mu_b) = \alpha_a(u_\mu e^\mu_b) + \alpha_b(e_{a\mu}u^\mu) = 0$, so orthonormality is preserved identically.

\paragraph{Step 1.2 (Worldtube diffeomorphism and 4-volume Jacobian).}
Differentiating $x^\mu(\tau,\bv{\xi}) = z^\mu(\tau) + \sum_{a=1}^3 \xi_a e^\mu_a(\tau)$ via~\eqref{eq:fw_transport} yields
\begin{equation}\label{eq:dx_fermi}
  \dd x^\mu = g(\tau,\bv{\xi})\, u^\mu(\tau)\,\dd\tau + \sum_{a=1}^3 e^\mu_a(\tau)\,\dd\xi_a.
\end{equation}
Because $\{u^\mu, e^\mu_1, e^\mu_2, e^\mu_3\}$ is proper orthochronous ($\det = +1$), the Jacobian determinant is $\det(\partial x^\mu / \partial(\tau,\bv{\xi})) = g(\tau,\bv{\xi}) \ge 1 - \delta_0 > 0$ on $I \times \overline{B_{R_\rho}}$. To verify global injectivity of $(\tau,\bv{\xi}) \mapsto x^\mu(\tau,\bv{\xi})$ on $I \times \overline{B_{R_\rho}}$, suppose $x^\mu(\tau_1,\bv{\xi}_1) = x^\mu(\tau_2,\bv{\xi}_2) =: X^\mu$ with $\tau_1 < \tau_2$ in $I$, and set $\Phi(\tau) := (X - z(\tau))_\mu u^\mu(\tau)$. Then $\Phi(\tau_1) = \Phi(\tau_2) = 0$ and $\Phi'(\tau_1) = -1 - \bv{\alpha}(\tau_1)\cdot\bv{\xi}_1 \le -(1-\delta_0) < 0$. Letting $\tau_* := \inf\{\tau \in (\tau_1,\tau_2] : \Phi(\tau) = 0\} \le \tau_2$, we have $\Phi < 0$ on $(\tau_1,\tau_*)$ and therefore $\Phi'(\tau_*) \ge 0$. Yet $\frac{\dd}{\dd\tau}[-(X - z(\tau))^2] = 2\Phi(\tau) < 0$ on $(\tau_1,\tau_*)$, so the spacelike separation at $\tau_*$ satisfies $0 \le -(X - z(\tau_*))^2 < -(X - z(\tau_1))^2 = |\bv{\xi}_1|^2 \le R_\rho^2$, forcing $\Phi'(\tau_*) = -1 + (X - z(\tau_*))_\mu a^\mu(\tau_*) \le -(1-\delta_0) < 0$, a contradiction. Hence $\tau_1 = \tau_2$, and orthonormality of $\{e^\mu_a(\tau_1)\}$ gives $\bv{\xi}_1 = \bv{\xi}_2$. Consequently $\dd^4x = g(\tau,\bv{\xi})\,\dd\tau\,\dd^3\xi$ on the non-self-intersecting worldtube $\mathcal{W}_I$, and comparing with~\eqref{eq:current} gives the pointwise current
\begin{equation}\label{eq:J_pointwise}
  J^\mu\bigl(x(\tau,\bv{\xi})\bigr) = \frac{g(\tau,\bv{\xi})\,\rho_0(|\bv{\xi}|)\,u^\mu(\tau)}{g(\tau,\bv{\xi})} = \rho_0(|\bv{\xi}|)\,u^\mu(\tau).
\end{equation}

\paragraph{Step 1.3 (Exact 4-current conservation and $u_\mu u^\mu = 1$ invariance).}
For any test function $\phi \in C_c^\infty(\R^{1,3} \setminus x(\partial I \times \overline{B_{R_\rho}}))$ (i.e.\ any $\phi \in C_c^\infty(\R^{1,3})$ when $I = \R$),~\eqref{eq:dx_fermi} gives $g(\tau,\bv{\xi})\,u^\mu(\tau)\,\partial_\mu\phi(x(\tau,\bv{\xi})) = \partial_\tau[\phi(x(\tau,\bv{\xi}))]$ and $\partial_\tau x^0(\tau,\bv{\xi}) = g(\tau,\bv{\xi}) u^0(\tau) \ge 1 - \delta_0 > 0$, so $\tau \mapsto \phi(x(\tau,\bv{\xi}))$ is compactly supported in the interior of $I$ uniformly for $|\bv{\xi}| \le R_\rho$. Substituting into the distributional definition~\eqref{eq:current} directly yields
\[
  -\langle \partial_\mu J^\mu,\, \phi\rangle
  = \langle J^\mu,\, \partial_\mu\phi\rangle
  = \int_{\overline{B_{R_\rho}}} \dd\rho_0(\bv{\xi}) \int_I \frac{\partial}{\partial\tau}\phi\bigl(x(\tau,\bv{\xi})\bigr)\,\dd\tau = 0
\]
for every smooth profile and every singular admissible measure (including $\rho_{\mathrm{shell}}$ supported on $|\bv{\xi}| = R_\rho$), proving $\partial_\mu J^\mu = 0$ identically in $\mathcal{D}'(\R^{1,3} \setminus x(\partial I \times \overline{B_{R_\rho}}))$ (and in $\mathcal{D}'(\R^{1,3})$ when $I = \R$). On $\Sigma_\tau$ ($\dd\Sigma_\mu = u_\mu\,\dd^3\xi$), $\int_{\Sigma_\tau} J^\mu\,\dd\Sigma_\mu = \int_{\overline{B_{R_\rho}}}\dd\rho_0 = e$. Contracting~\eqref{eq:eom} with $u_\mu(\tau)$ annihilates the right-hand side by antisymmetry of $F^{\mu\nu}$, leaving $\tfrac{1}{2}m_0\frac{\dd}{\dd\tau}(u_\mu u^\mu) = 0$ (which dynamically enforces $u_\mu u^\mu \equiv 1$ for $m_0 \neq 0$, and expresses orthogonality consistency $0 = 0$ along proper-time-parameterized worldlines when $m_0 = 0$).

\paragraph{Step 1.4 (Exact covariant 4-momentum balance for $\rho_0 \in C_c^2(B_{R_\rho})$).}
Assume $\rho_0 \in C_c^2(B_{R_\rho})$, $z \in C^2(I;\R^{1,3})$, let $\tau_1 < \tau_2$ lie in the interior $\operatorname{int}(I)$ (so $[\tau_1,\tau_2] \subset \operatorname{int}(I)$), and let $F^{\mu\nu}_{\self} \in C^0(U)$ solve Maxwell's equations~\eqref{eq:maxwell} distributionally on an open neighborhood $U \supset \overline{\Omega_R(\tau_1,\tau_2)}$ of a compact piecewise-$C^1$, shock-free spacetime slab $\Omega_R(\tau_1,\tau_2)$ bounded by disjoint spacelike hypersurfaces $\tilde\Sigma_{\tau_1}, \tilde\Sigma_{\tau_2}$ (coinciding with $\Sigma_{\tau_1}, \Sigma_{\tau_2}$ on $\mathcal{W}_I$ and not re-intersecting the worldtube outside $\mathcal{W}_I$, following~\cite{AppelKiessling2001,Rohrlich2007}) and a lateral timelike boundary $\mathcal{S}_R$ enclosing $\mathcal{W}_{[\tau_1,\tau_2]}$. (After shrinking $U$ if necessary so that $U \cap x(\partial I \times \overline{B_{R_\rho}}) = \emptyset$, Steps~1.2--1.3 ensure $J^\nu \in C^1(U)$ vanishes smoothly outside $\mathcal{W}_I$ with $\partial_\nu J^\nu = 0$ on $U$; by Steps~1.5--1.6, whenever $U$ is bounded and admits $\tau_a < \tau_b$ in $\operatorname{int}(I)$ with $\mathcal{W}_{\tau_a} \subset \bigcap_{x \in U} I^-(x)$ and $\mathcal{W}_{[\tau_b,\infty)\cap I}$---together with a smooth caustic-free future inertial extension from $\tau_b$---disjoint from $J^-(U)$, or globally on $\R^{1,3}$ whenever $I = \R$ and $z$ has compactly supported past acceleration, the retarded field $F^{\mu\nu}_{\ret}[z,e] = G_{\ret}*(\partial^\mu J^\nu - \partial^\nu J^\mu)$ solves the first-order Maxwell equations locally and is automatically continuous on $U \supset \overline{\Omega_R}$, and is directly $C^1(U)$ whenever $z \in C^3$.) Let $\eta_\epsilon \in C_c^\infty(\R^{1,3})$ ($\epsilon > 0$) be a standard spacetime mollifier, and set $F_\epsilon^{\mu\nu} := \eta_\epsilon * F_{\self}^{\mu\nu} \in C^\infty(\overline{\Omega_R})$ and $J_\epsilon^\nu := \eta_\epsilon * J^\nu \in C^\infty(\overline{\Omega_R})$ for $\epsilon < \operatorname{dist}(\overline{\Omega_R}, \partial U)$. Because Maxwell's equations are linear with constant coefficients, $F_\epsilon$ solves $\partial_\mu F_\epsilon^{\mu\nu} = J_\epsilon^\nu$ and $\partial_{[\lambda}F_{\epsilon\,\mu\nu]} = 0$ classically on $\overline{\Omega_R}$, so its stress-energy tensor $T^{\mu\nu}[F_\epsilon] := F_\epsilon^{\mu\lambda} F_{\epsilon\,\lambda}{}^\nu + \tfrac{1}{4}\eta^{\mu\nu} F_{\epsilon\,\alpha\beta} F_\epsilon^{\alpha\beta} \in C^\infty(\overline{\Omega_R})$ obeys $\partial_\nu T^{\mu\nu}[F_\epsilon] = -F_\epsilon^{\mu\nu} J_{\epsilon\,\nu}$ pointwise classically. Applying classical Stokes' theorem (with differential-form orientation $\dd\Sigma_\nu = \frac{1}{6}\epsilon_{\nu\alpha\beta\gamma}\,\dd x^\alpha\wedge\dd x^\beta\wedge\dd x^\gamma$) on $\Omega_R(\tau_1,\tau_2)$ yields
\[
  \int_{\tilde\Sigma_{\tau_2}\cap\Omega_R} T^{\mu\nu}[F_\epsilon]\,\dd\Sigma_\nu
  - \int_{\tilde\Sigma_{\tau_1}\cap\Omega_R} T^{\mu\nu}[F_\epsilon]\,\dd\Sigma_\nu
  + \int_{\mathcal{S}_R} T^{\mu\nu}[F_\epsilon]\,\dd\Sigma_\nu
  = -\int_{\Omega_R(\tau_1,\tau_2)} F_\epsilon^{\mu\nu} J_{\epsilon\,\nu}\,\dd^4x.
\]
Since $F_{\self}$ and $J$ are continuous on $U \supset \overline{\Omega_R}$, we have $F_\epsilon \to F_{\self}$, $T^{\mu\nu}[F_\epsilon] \to T^{\mu\nu}_{\mathrm{EM},\self}$, and $F_\epsilon^{\mu\nu} J_{\epsilon\,\nu} \to F_{\self}^{\mu\nu} J_\nu$ uniformly on $\overline{\Omega_R}$ as $\epsilon \to 0^+$. Passing $\epsilon \to 0^+$ (with no distributional-product or boundary-trace ambiguity) and substituting $\dd^4x = g\,\dd\tau\,\dd^3\xi$, $J_\nu = \rho_0 u_\nu$, and~\eqref{eq:eom} produces~\eqref{eq:4mom_balance} identically. Whenever $T^{\mu\nu}_{\mathrm{EM},\self} \in L^1(\tilde\Sigma_{\tau_j})$ ($j = 1,2$) on asymptotically parallel shock-free slices $\tilde\Sigma_{\tau_1}, \tilde\Sigma_{\tau_2}$ and $T^{\mu\nu}_{\mathrm{EM},\self} = o(R^{-2})$ on $\mathcal{S}_R$ as $R \to \infty$ (in particular, for $I = \R$ with compactly supported past acceleration and $F_{\self} = F_{\ret}$, where all emitted radiation lies inside a bounded ball at finite $\tau_1,\tau_2$ and the exterior field is static boosted Coulomb $F_{\ret} = O(R^{-2})$, $T^{\mu\nu}_{\mathrm{EM},\self} = O(R^{-4})$), the lateral flux vanishes as $O(R^2\cdot R^{-4}) = O(R^{-2}) \to 0$ (outgoing radiation at finite times remaining inside $P^\mu_{\mathrm{EM},\self}(\tilde\Sigma_{\tau_2})$ until crossing $\mathcal{S}_R$ or reaching future null infinity $\mathcal{I}^+$), giving the global balance law. \hfill$\square$

\subsection{Proof of Theorem~\ref{thm:covariant_reduction}(b): Exact \texorpdfstring{$\tfrac{1}{g}\cdot g = 1$}{(1/g)*g = 1} Retarded Field Representation}

\paragraph{Step 1.5 (Gauge-independent wave equation).}
Applying $\partial_\lambda$ to the Bianchi identity $\partial^\lambda F^{\mu\nu}_{\ret} + \partial^\mu F^{\nu\lambda}_{\ret} + \partial^\nu F^{\lambda\mu}_{\ret} = 0$ and using $\partial_\lambda F^{\lambda\mu}_{\ret} = J^\mu$ yields $\Box F^{\mu\nu}_{\ret} = \partial^\mu J^\nu - \partial^\nu J^\mu$ with $\Box := \partial_\lambda\partial^\lambda = \partial_t^2 - \Delta$. Convolving with the retarded Green's function $G_{\ret}(R) := \frac{1}{2\pi}\theta(R^0)\delta(R_\lambda R^\lambda)$ ($\Box G_{\ret} = +\delta^{(4)}$~\cite{Jackson1999,Evans2010}) yields
\begin{equation}\label{eq:Fret_conv}
  F^{\mu\nu}_{\ret}(x) = \int_{\R^{1,3}} G_{\ret}(x - x')\bigl(\partial^\mu J^\nu - \partial^\nu J^\mu\bigr)(x')\,\dd^4x'.
\end{equation}
\emph{Interior worldtube validity vs.\ global distributional reconstruction.} On any bounded open region $U \subset \R^{1,3}$ admitting $\tau_a < \tau_b$ in $\operatorname{int}(I)$ such that $\mathcal{W}_{\tau_a} \subset \bigcap_{x \in U} I^-(x)$ (so by transitivity of the open chronological past $I^-$ every past-directed timelike continuation for $\tau' < \tau_a$ remains strictly inside $I^-(x)$ and never re-intersects $\partial J^-(x)$) and $\mathcal{W}_{[\tau_b,\infty)\cap I}$---together with a smooth caustic-free future inertial extension from $\tau_b$---is disjoint from $J^-(U)$ (holding automatically on any sufficiently thin bounded neighborhood of $\mathcal{W}_{[\tau_1,\tau_2]}$ whenever $(-\infty,\tau_2] \subset \operatorname{int}(I)$ and $\delta_0 \le \tfrac{1}{5}$, taking $\tau_a = \tau_1 - \taumax$ by Step~1.7 and any $\tau_b \in (\tau_2, \sup I)$ by strict achronality Step~3.4(a)), modifying the worldline smoothly to constant-velocity inertial motion for $\tau' < \tau_a$ and $\tau' > \tau_b$ leaves the retarded integral~\eqref{eq:Fret_conv} strictly identical on $U$ while producing a globally conserved, asymptotically inertial current $\tilde J^\nu$ on $\R^{1,3}$ whose global retarded potential $\tilde A^\nu := G_{\ret} * \tilde J^\nu$ satisfies $\partial_\nu\tilde A^\nu = 0$ and $\tilde F^{\mu\nu}_{\ret} = \partial^\mu\tilde A^\nu - \partial^\nu\tilde A^\mu$ (and identically globally on $\R^{1,3}$ with no modification whenever $I = \R$ and $z$ has compactly supported past acceleration). Consequently,~\eqref{eq:Fret_conv} satisfies the first-order Maxwell equations $\partial_\mu F^{\mu\nu}_{\ret} = J^\nu$ and $\partial_{[\lambda}F_{\ret\,\mu\nu]} = 0$ locally on $U$ (with $F_{\ret} \in C^0(U)$, and $C^1(U)$ whenever $z \in C^3$), independently of any remote-past asymptotic hypothesis. By contrast, when a trajectory accelerating as $\tau' \to -\infty$ possesses a past null horizon $\partial J^+(\mathcal{W})$, the \emph{global} distributional reconstruction across $\partial J^+(\mathcal{W})$ in $\mathcal{D}'(\R^{1,3})$ depends on the remote-past acceleration asymptotics and is not determined by $|\bv{\alpha}|R_\rho \le \delta_0$ alone: eternally hyperbolic motion ($|\bv{\alpha}| \equiv \alpha_0 > 0$) has a nonvanishing retarded-field jump across $\partial J^+(\mathcal{W})$ requiring the standard Boulware null-horizon $\delta$-shock, whereas past-horizon trajectories with decaying acceleration (for example, in light-cone coordinates $x^\pm = t \pm z$ with $R_\rho = 1$ and $r = -\tau$, the remote past $z^+ = r^{-1}$, $z^- = -r^3/3$, which obeys $u^+ u^- = 1$ and $|\bv{\alpha}| = 2/r \to 0$ with past horizon $x^+ = 0$) have retarded fields vanishing locally at the horizon and extend by zero globally in $\mathcal{D}'(\R^{1,3})$ with no $\delta$-shock. Neither the finite-memory worldtube representation~\eqref{eq:Fret_exact} nor Theorems~\ref{thm:covariant_reduction}(b)--(c) and~\ref{thm:center_manifold} depend on global distributional extension across a past horizon.

\paragraph{Step 1.6 (Fermi-coordinate gradient and exact $\tfrac{1}{g}\cdot g = 1$ cancellation).}
From~\eqref{eq:dx_fermi} and~\eqref{eq:completeness}, any $C^1$ scalar $f$ on $\mathcal{W}_I$ obeys $\partial^\mu f = \frac{u^\mu}{g}\partial_\tau f - \sum_{a=1}^3 e^\mu_a\partial_{\xi_a} f$. Applying this to $J^\nu(x(\tau',\bv{\xi}')) = \rho_0(|\bv{\xi}'|) u^\nu(\tau')$ (for $\rho_0 \in C_c^2(B_{R_\rho})$) gives
\[
  \partial^\mu J^\nu - \partial^\nu J^\mu = \frac{\rho_0(|\bv{\xi}'|)}{g(\tau',\bv{\xi}')}(u^\mu a^\nu - u^\nu a^\mu)(\tau') - \sum_{a=1}^3 (\partial_{\xi'_a}\rho_0)(e^\mu_a u^\nu - e^\nu_a u^\mu)(\tau'),
\]
which contains \emph{no $\dot{\bv{\alpha}}$ derivative}. Changing variables to $\dd^4x' = g(\tau',\bv{\xi}')\,\dd\tau'\,\dd^3\xi'$ in~\eqref{eq:Fret_conv} cancels $1/g$ in the first term identically:
\begin{equation}\label{eq:Fret_4d}
  \begin{aligned}
    F^{\mu\nu}_{\ret}(x) = \int_{-\infty}^\infty \dd\tau' \int_{B_{R_\rho}} \dd^3\xi'\, G_{\ret}\bigl(x - x(\tau',\bv{\xi}')\bigr)
    \Bigl[&\rho_0(u^\mu a^\nu - u^\nu a^\mu)(\tau') \\
    &- g(\tau',\bv{\xi}')\sum_{a=1}^3 (\partial_{\xi'_a}\rho_0)(e^\mu_a u^\nu - e^\nu_a u^\mu)(\tau')\Bigr].
  \end{aligned}
\end{equation}

\paragraph{Step 1.7 (Relative Lorentz frame and $\gamma$-independent light-cone bounds).}
Fix $\tau$ and express all 4-vectors in the instantaneous rest frame $\Lambda(\tau) = (u(\tau), e_1(\tau), e_2(\tau), e_3(\tau)) \in SO^+(1,3)$. Let $M_\tau(s) := \Lambda(\tau)^{-1}\Lambda(\tau-s) \in SO^+(1,3)$ be the relative Lorentz frame over lag $s \ge 0$. From~\eqref{eq:fw_transport},
\begin{equation}\label{eq:M_ode}
  \frac{\dd}{\dd s} M_\tau(s) = -M_\tau(s)\, A(\tau - s),
  \qquad M_\tau(0) = I_4,
  \qquad A(\tau') := \begin{pmatrix} 0 & \bv{\alpha}(\tau')^T \\ \bv{\alpha}(\tau') & \mathbf{0}_{3\times 3} \end{pmatrix},
\end{equation}
which depends exclusively on $\bv{\alpha}|_{[\tau-s,\tau]}$ and is strictly independent of $\gamma(\tau)$. The rest-frame separation $R_\tau(s;\bv{\xi},\bv{\xi}') := \Lambda(\tau)^{-1}(x(\tau,\bv{\xi}) - x(\tau-s,\bv{\xi}'))$ obeys
\begin{equation}\label{eq:R_tau}
  R_\tau(s;\bv{\xi},\bv{\xi}') = \begin{pmatrix} 0 \\ \bv{\xi} \end{pmatrix} + \int_0^s M_\tau(r)\begin{pmatrix} 1 \\ \mathbf{0} \end{pmatrix}\dd r - M_\tau(s)\begin{pmatrix} 0 \\ \bv{\xi}' \end{pmatrix},
  \qquad \partial_s R_\tau(s) = g(\tau-s,\bv{\xi}')\, U_\tau(s),
\end{equation}
where $U_\tau(s) := M_\tau(s)(1,\mathbf{0})^T = (\cosh\varphi(s), \sinh\varphi(s)\hat{\mathbf{n}}(s))$ has rapidity $0 \le \varphi(s) \le \int_0^s|\bv{\alpha}(\tau-r)|\,\dd r \le \delta_0 s / R_\rho$.

Let $\Phi_\tau(s) := R_\tau^0(s)^2 - |\mathbf{R}_\tau(s)|^2$ and $d := |\bv{\xi}-\bv{\xi}'| \le 2R_\rho$ with $\delta_0 \in [0, \tfrac{1}{5}]$. The diagonal $d = 0$ has measure zero in~\eqref{eq:Fret_exact}, and if $\delta_0 = 0$ then $M_\tau \equiv I_4$ gives $s_* = d$ and $\mathcal{R} = d$ directly. Assume henceforth $\delta_0 \in (0, \tfrac{1}{5}]$ and $d \in (0, 2R_\rho]$. Integrating~\eqref{eq:R_tau} from $0$ to $s > 0$ with $1 - \delta_0 \le g \le 1 + \delta_0$ and $\cosh\varphi \mp \sinh\varphi = \ee^{\mp\varphi}$ ($\varphi(r) \le \delta_0 r/R_\rho$) yields the two sharp one-line bounds
\begin{align*}
  R_\tau^0(s) - |\mathbf{R}_\tau(s)| &\ge \int_0^s g(\tau-r,\bv{\xi}')\ee^{-\varphi(r)}\,\dd r - d
  \ge (1-\delta_0)\frac{R_\rho}{\delta_0}\bigl(1 - \ee^{-\delta_0 s/R_\rho}\bigr) - d, \\
  R_\tau^0(s) - |\mathbf{R}_\tau(s)| &\le \int_0^s g(\tau-r,\bv{\xi}')\ee^{+\varphi(r)}\,\dd r - d
  \le (1+\delta_0)\frac{R_\rho}{\delta_0}\bigl(\ee^{\delta_0 s/R_\rho} - 1\bigr) - d.
\end{align*}
Setting $x := \frac{\delta_0 d}{(1-\delta_0)R_\rho} \in (0, \frac{2\delta_0}{1-\delta_0}] \subset (0, \tfrac{1}{2}]$ and $y := \frac{\delta_0 d}{(1+\delta_0)R_\rho} \in (0, \frac{2\delta_0}{1+\delta_0}]$, solving the right-hand sides equal to zero defines
\[
  \begin{aligned}
    s_- &:= \frac{R_\rho}{\delta_0}\ln(1 + y) > 0, \\
    s_+ &:= -\frac{R_\rho}{\delta_0}\ln(1 - x) \le -\frac{R_\rho}{\delta_0}\ln\!\left(1 - \frac{2\delta_0}{1-\delta_0}\right) \le 5(\ln 2) R_\rho < \frac{7}{2} R_\rho =: \taumax,
  \end{aligned}
\]
where the penultimate inequality holds because $\delta_0 \mapsto -\frac{1}{\delta_0}\ln(1 - \frac{2\delta_0}{1-\delta_0}) = \sum_{n=1}^\infty \frac{2^n\delta_0^{n-1}}{n(1-\delta_0)^n}$ is strictly increasing on $(0, \tfrac{1}{5}]$ and attains its maximum $5\ln 2$ at $\delta_0 = \tfrac{1}{5}$. We have $R_\tau^0(s_-) - |\mathbf{R}_\tau(s_-)| \le 0 \le R_\tau^0(s_+) - |\mathbf{R}_\tau(s_+)|$, so by the Intermediate Value Theorem there exists a positive root $s_* \in [s_-, s_+]$ of $\Phi_\tau(s) = 0$. At \emph{every} positive root $s > 0$ of $\Phi_\tau$, $R_\tau(s)$ is future-directed null ($R_\tau^0(s) \ge (1-\delta_0)s > 0$), so $\mathcal{R}(s) := R_\tau(s)\cdot U_\tau(s) \ge R_\tau^0(s)\ee^{-\varphi(s)} > 0$ and $\tfrac{1}{2}\partial_s\Phi_\tau(s) = g(\tau-s,\bv{\xi}')\mathcal{R}(s) > 0$; thus the positive root $s_*$ is unique and necessarily satisfies $s_* \in [s_-, s_+]$. Using $\ln(1+y)/y \ge 1 - \tfrac{1}{2}y$ for $y > 0$ gives $s_- \ge \frac{d}{1+\delta_0}(1 - \frac{\delta_0}{1+\delta_0}) = \frac{d}{(1+\delta_0)^2} \ge (1 - 2\delta_0) d$. For $s_+$, the elementary inequality $h(x) := x + \frac{4}{5}x^2 + \ln(1-x) \ge 0$ on $[0,\tfrac{1}{2}]$ (since $h'(x) = \frac{x(3-8x)}{5(1-x)}$ changes sign once at $x = \tfrac{3}{8}$, with $h(0) = 0$ and $h(\tfrac{1}{2}) = \tfrac{7}{10} - \ln 2 > 0$) yields $-\ln(1-x)/x \le 1 + \frac{4}{5}x$, hence $s_+ \le \frac{1 + \frac{3}{5}\delta_0}{(1-\delta_0)^2}\,d \le (1 + 4\delta_0) d$ for all $\delta_0 \in [0,\tfrac{1}{5}]$ (as $(1+4\delta_0)(1-\delta_0)^2 - (1+\frac{3}{5}\delta_0) = \frac{1}{5}\delta_0(7 - 35\delta_0 + 20\delta_0^2) \ge 0$ on $[0,\tfrac{1}{5}]$). Furthermore, $s_* \le s_+$ gives $\ee^{-\delta_0 s_*/R_\rho} \ge 1 - x \ge 1 - \frac{2\delta_0}{1-\delta_0} = \frac{1 - 3\delta_0}{1 - \delta_0}$, hence
\[
  \begin{aligned}
    \mathcal{R} &= R_\tau(s_*)\cdot U_\tau(s_*)
    \ge R_\tau^0(s_*)\ee^{-\varphi(s_*)}
    \ge (1-\delta_0) s_*\,\ee^{-\delta_0 s_*/R_\rho} \\
    &\ge (1-3\delta_0) s_*
    \ge (1-3\delta_0)(1-2\delta_0)\, d
    \ge \frac{6}{25}\, d > 0,
  \end{aligned}
\]
proving~\eqref{eq:delay_bounds}. Executing the $\tau'$-integral over $\frac{1}{2\pi}\theta(R^0)\delta(R^2)$ in~\eqref{eq:Fret_4d} divides the integrand by $4\pi g(\tau_-,\bv{\xi}')\mathcal{R}$, giving~\eqref{eq:Fret_exact} identically. \hfill$\square$

\subsection{Proof of Theorem~\ref{thm:covariant_reduction}(c): 4/3 Cancellation and \texorpdfstring{$C^{1,1}$}{C1,1} Cubic Parity Bounds}

\paragraph{Step 1.8 (Exact instantaneous $g$-factor virial term).}
Writing the general Maxwell solution as $F^{\mu\nu}_{\self} = F^{\mu\nu}_{\ret}[z,e] + F^{\mu\nu}_{\free}$ and projecting~\eqref{eq:eom} onto $\{e^\mu_a(\tau)\}$ splits the self-force into $F^{\self}_a(\tau) = F^{\ret}_{\rf,a}(\tau) + F^{\free}_{\rf,a}(\tau)$, where $F^{\ret}_{\rf,a}(\tau) := \int_{B_{R_\rho}} (1 + \bv{\alpha}(\tau)\cdot\bv{\xi})\rho_0(|\bv{\xi}|) E^{\ret}_a(\tau,\bv{\xi})\,\dd^3\xi$ with $E^{\ret}_a := -F_{\ret\,\mu\nu} e^\mu_a u^\nu$, and $F^{\free}_{\rf,a}(\tau) := \int_{B_{R_\rho}} (1 + \bv{\alpha}(\tau)\cdot\bv{\xi})\rho_0(|\bv{\xi}|) E^{\free}_a(\tau,\bv{\xi})\,\dd^3\xi$. Linearizing $\mathbf{F}^{\ret}_{\rf}$ around $\bv{\alpha} \equiv 0$ (where $\mathbf{E}^{\ret} = \mathbf{E}_0 = -\nabla\phi_0$, $\nabla\cdot\mathbf{E}_0 = \rho_0$) splits $\mathbf{F}_{\ret}^{\mathrm{lin}} = \mathbf{F}_A + \mathbf{F}_B$. By spherical symmetry and integration by parts ($O(r^{-2})$ decay of $\mathbf{E}_0$),
\begin{equation}\label{eq:FA_virial}
  F_{A,a}(\tau) = \frac{1}{3}\alpha_a(\tau)\int_{\R^3}(\nabla\cdot\mathbf{E}_0)(\bv{\xi}\cdot\mathbf{E}_0)\,\dd^3\xi
  = \frac{1}{3}\alpha_a(\tau)\left(-1 + \frac{3}{2}\right)\int_{\R^3}|\mathbf{E}_0|^2\,\dd^3\xi
  = +\frac{1}{3}\Ues\,\alpha_a(\tau).
\end{equation}

\paragraph{Step 1.9 (Exact linearized retarded kernel $\Ktrans$ and its moments).}
For the remaining linear self-force $\mathbf{F}_B(\tau) := \int \rho_0(|\bv{\xi}|)\,\delta\bigl[\mathbf{E}^{\ret}(\tau,\bv{\xi})\bigr]\,\dd^3\xi$, linearize around uniform rest motion $z^\mu(\tau) = (\tau, \mathbf{q}(\tau))$ ($\bv{\alpha} = \ddot{\mathbf{q}}$), so $x^0 = \tau + \dot{\mathbf{q}}\cdot\bv{\xi} + O(q^2)$ and $\mathbf{x} = \bv{\xi} + \mathbf{q}(\tau) + O(q^2)$, with $\partial x^0/\partial\tau = 1 + \ddot{\mathbf{q}}\cdot\bv{\xi} = g$ cancelling $g$ in $J^0$ to $O(q)$. Since $\mathbf{E}_0$ is static ($\partial_t\mathbf{E}_0 = 0$) and $\mathbf{B}_0 = 0$ (making $\mathbf{v}\times\delta\mathbf{B} = O(q^2)$), the $O(q)$ variation of the rest-frame electric field evaluated at $\mathbf{x} = \bv{\xi} + \mathbf{q}(\tau)$ splits into the Eulerian field perturbation plus the static displacement term:
\[
  \delta\bigl[\mathbf{E}^{\ret}(\tau,\bv{\xi})\bigr]
  = \delta\mathbf{E}_{\ret}(\tau,\bv{\xi}) + \bigl(\mathbf{q}(\tau)\cdot\nabla\bigr)\mathbf{E}_0(\bv{\xi}).
\]
Taking the Laplace--Fourier transform for $\mathbf{q}(\tau) = \mathbf{q}_0\ee^{s\tau}$ ($\operatorname{Re} s > 0$, $\bv{\alpha} = s^2\mathbf{q}$) gives $\delta\hat\rho = -\ii(\mathbf{k}\cdot\mathbf{q})\hat\rho_0(k)$, $\hat{\mathbf{J}} = s\hat\rho_0(k)\mathbf{q}$, $\delta\hat{\mathbf{E}}_{\ret} = -\frac{\hat\rho_0(k)}{s^2+k^2}[(\mathbf{k}\cdot\mathbf{q})\mathbf{k} + s^2\mathbf{q}]$, and $\mathcal{F}[(\mathbf{q}\cdot\nabla)\mathbf{E}_0] = (\ii\mathbf{k}\cdot\mathbf{q})\bigl(-\ii\frac{\mathbf{k}}{k^2}\hat\rho_0(k)\bigr) = +\frac{(\mathbf{k}\cdot\mathbf{q})\mathbf{k}}{k^2}\hat\rho_0(k)$. Applying Plancherel's theorem and spherical averaging $\langle k_i k_j \rangle = \tfrac{1}{3} k^2\delta_{ij}$ to both terms yields
\begin{equation}\label{eq:FB_laplace}
  \mathbf{F}_B(s)
  = \mathbf{q}\int_{\R^3}\frac{\dd^3k}{(2\pi)^3}\,|\hat\rho_0(k)|^2\left(-\frac{\tfrac{1}{3}k^2 + s^2}{s^2 + k^2} + \frac{1}{3}\right)
  = -\frac{2}{3} s^2\mathbf{q}\int_{\R^3}\frac{\dd^3k}{(2\pi)^3}\frac{|\hat\rho_0(k)|^2}{s^2 + k^2}.
\end{equation}
Inverting $\frac{1}{s^2+k^2} = \int_0^\infty \ee^{-s\tau}\frac{\sin(k\tau)}{k}\,\dd\tau$ yields $\mathbf{F}_B(\tau) = -\int_0^{2R_\rho} \Ktrans(s)\bv{\alpha}(\tau-s)\,\dd s$ with $\Ktrans$ as in~\eqref{eq:Ktrans_def}, nonnegative and supported in $[0,2R_\rho]$. Its zeroth moment is $\hat K_{\mathrm{trans}}(0^+) = \frac{2}{3}\int \frac{|\hat\rho_0(k)|^2}{k^2}\frac{\dd^3k}{(2\pi)^3} = \frac{4}{3}\Ues$, and differentiating $\hat K_{\mathrm{trans}}(s) = \frac{1}{3\pi^2}\int_0^\infty \frac{k^2|\hat\rho_0(k)|^2}{s^2+k^2}\,\dd k$ with $k = su$ gives its first moment
\[
  -\hat K'_{\mathrm{trans}}(0^+)
  = \lim_{s\to 0^+}\frac{2}{3\pi^2}\int_0^\infty |\hat\rho_0(su)|^2\frac{u^2\,\dd u}{(1+u^2)^2}
  = \frac{2|\hat\rho_0(0)|^2}{3\pi^2}\cdot\frac{\pi}{4}
  = \frac{e^2}{6\pi}.
\]
Moving $\mathbf{F}_A + \mathbf{F}_B$ to the left-hand side of~\eqref{eq:eom} (while retaining $\mathbf{F}^{\free}_{\rf}(\tau)$ on the right-hand side in the general Maxwell sector, and setting $\mathbf{F}^{\free}_{\rf} \equiv \mathbf{0}$ in the purely retarded sector) produces~\eqref{eq:rf_functional} with $\mHF = m_0 - \tfrac{1}{3}\Ues$ and exact static observed mass $\mobs = \mHF + \tfrac{4}{3}\Ues = m_0 + \Ues$.

\paragraph{Step 1.10 (Spatial-parity oddness, desingularized light-cone IFT, and $C^{1,1}$ cubic bounds).}
Define $\Ntrans[\bv{\alpha}] := \mathbf{F}^{\ret}_{\rf}[\bv{\alpha}] - \tfrac{1}{3}\Ues\bv{\alpha} + \Ktrans * \bv{\alpha}$.
\begin{enumerate}[label=\arabic*.]
  \item \emph{Spatial parity:} Under $\bv{\alpha} \mapsto -\bv{\alpha}$, $P A(-\bv{\alpha}) P = A(\bv{\alpha})$ for $P = \mathrm{diag}(1,-1,-1,-1)$, hence $M_\tau[-\bv{\alpha}] = P M_\tau[\bv{\alpha}] P$, $R_\tau[-\bv{\alpha}](s;-\bv{\xi},-\bv{\xi}') = P R_\tau[\bv{\alpha}](s;\bv{\xi},\bv{\xi}')$, $s_*[-\bv{\alpha}](-\bv{\xi},-\bv{\xi}') = s_*[\bv{\alpha}](\bv{\xi},\bv{\xi}')$, $\mathcal{R}[-\bv{\alpha}](-\bv{\xi},-\bv{\xi}') = \mathcal{R}[\bv{\alpha}](\bv{\xi},\bv{\xi}')$, and $g[-\bv{\alpha}](-\bv{\xi}) = g[\bv{\alpha}](\bv{\xi})$. Since $\rho_0$ is even and $\nabla\rho_0$ is odd, $\mathbf{E}_{\ret}[-\bv{\alpha}](\tau,-\bv{\xi}) = -\mathbf{E}_{\ret}[\bv{\alpha}](\tau,\bv{\xi})$, and changing variables $(\bv{\xi},\bv{\xi}') \mapsto (-\bv{\xi},-\bv{\xi}')$ yields $\Ntrans[-\bv{\alpha}] = -\Ntrans[\bv{\alpha}]$.
  \item \emph{Desingularized light-cone IFT uniform down to $d = 0$:} Writing $\bv{\xi} - \bv{\xi}' = d\,\hat{\mathbf{d}}$ ($d \in (0,2R_\rho]$, $\hat{\mathbf{d}} \in S^2$) and rescaling $s = d\,\sigma$ ($\sigma \in [1-2\delta_0, 1+4\delta_0]$), the desingularized functional
  \begin{equation}\label{eq:desing_Phi}
    \begin{aligned}
      \tilde\Phi_\tau(\sigma; d, \hat{\mathbf{d}}, \bv{\xi}', \bv{\alpha}) &:= d^{-2}\Phi_\tau(d\sigma) \\
      &= \left(\int_0^\sigma g(\tau-dr,\bv{\xi}') U_\tau^0(dr)\,\dd r\right)^2
      - \left|\hat{\mathbf{d}} + \int_0^\sigma g(\tau-dr,\bv{\xi}')\mathbf{U}_\tau(dr)\,\dd r\right|^2
    \end{aligned}
  \end{equation}
  extends continuously to $d = 0$ (where $\tilde\Phi_\tau(\sigma;0) = g(\tau,\bv{\xi}')^2\sigma^2 - 1$), is real-analytic in $\bv{\alpha} \in C^0([\tau-\taumax,\tau])$ for fixed $\sigma$, and has continuous $\sigma$-derivative $\partial_\sigma\tilde\Phi_\tau(\sigma; \bv{\alpha}) = 2 g(\tau-d\sigma,\bv{\xi}')(\mathcal{R}/d) \ge \tfrac{12}{25}(1-\delta_0) > 0$ at $\sigma = \sigma_*$ uniformly for all $d \in [0,2R_\rho]$ and $R_\rho\|\bv{\alpha}\|_\infty \le \delta_0 \le \tfrac{1}{5}$. Thus $\tilde\Phi_\tau$ is $C^1$ on $\R \times C^0([\tau-\taumax,\tau])$, so the Banach $C^1$ Implicit Function Theorem implies that $\bv{\alpha} \mapsto \sigma_*[\bv{\alpha}] = s_*[\bv{\alpha}]/d$ is $C^1$ on $\{R_\rho\|\bv{\alpha}\|_\infty \le \delta_0\}$ uniformly in $(\bv{\xi},\bv{\xi}')$, obeying
  \begin{equation}\label{eq:sstar_bounds}
    |s_*[\bv{\alpha}] - d| \le C_s R_\rho d\, A_0,
    \qquad
    |s_*[\bv{\alpha}_1] - s_*[\bv{\alpha}_2]| \le C_s R_\rho d\,\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{[\tau-\taumax,\tau]},
  \end{equation}
  with $D_{\bv{\alpha}} s_*[\bv{\alpha}]\cdot\mathbf{h} = -(D_{\bv{\alpha}}\Phi_\tau(s_*;\bv{\alpha})\cdot\mathbf{h})/(2 g(\tau-s_*,\bv{\xi}')\mathcal{R})$ bounded by $C_s R_\rho d\|\mathbf{h}\|_{[\tau-\taumax,\tau]}$. Moreover, for any fixed $\bv{\alpha} \in \mathcal{B}(\delta_0, A_1, A_2)$ ($\delta_0 \le \tfrac{1}{5}$, $R_\rho^2 A_1 \le 1$), $g(\tau-dr;\lambda\bv{\alpha})$ is $C^{1,1}$ in $r$, so the integral representation~\eqref{eq:desing_Phi} makes $(\sigma,\lambda) \mapsto \tilde\Phi_\tau(\sigma; \lambda\bv{\alpha})$ a $C^{2,1}$ function on $\R \times [-1,1]$. Differentiating $\tilde\Phi_\tau(\sigma_*(\lambda); \lambda\bv{\alpha}) \equiv 0$ three times along $\lambda \in [-1,1]$ (using $R_\rho A_0 \le \delta_0$, $R_\rho^2 A_1 \le 1$) yields $|\sigma_*'(\lambda)| \le C R_\rho A_0$, $|\sigma_*''(\lambda)| \le C(R_\rho^2 A_0^2 + R_\rho^4 A_0^2 A_1)$, and $|\sigma_*'''(\lambda)| \le C(R_\rho^3 A_0^3 + R_\rho^4 A_0^2 A_1 + R_\rho^5 A_0^2 A_2)$ a.e.\ on $[-1,1]$ uniformly in $(\bv{\xi},\bv{\xi}')$.

  \item \emph{$C^{1,1}$ cubic bound~\eqref{eq:N_cubic}, radial coarea kernel perturbation, and Lipschitz bound~\eqref{eq:N_lip}:}
  For fixed $\bv{\alpha} \in \mathcal{B}(\delta_0, A_1, A_2)$ ($\delta_0 \le \tfrac{1}{5}$, $R_\rho^2 A_1 \le 1$) and $\lambda \in [-1,1]$, split the self-force~\eqref{eq:Fret_exact} into three pieces: the $\nabla\rho_0$ integral $I_2[\lambda\bv{\alpha}](\tau)$, the $\rho_0 a(\tau_-)$ integral $I_1[\lambda\bv{\alpha}](\tau)$, and the instantaneous $g$-factor term $I_g[\lambda\bv{\alpha}](\tau) := \int_{B_{R_\rho}}\rho_0(|\bv{\xi}|)(\lambda\bv{\alpha}(\tau)\cdot\bv{\xi})\,\mathbf{E}^{\ret}[\lambda\bv{\alpha}](\tau,\bv{\xi})\,\dd^3\xi$.
  \begin{itemize}
    \item \emph{The $\nabla\rho_0$ integral $I_2$:} Because $I_2[\lambda\bv{\alpha}]$ depends on $\lambda$ solely through $\sigma_*(\lambda)$, $M_\tau(d\sigma_*(\lambda);\lambda\bv{\alpha})$, and $\mathcal{R}(\lambda)/d$---all of which are $C^{2,1}$ in $\lambda$ with third $\lambda$-derivatives controlled strictly by $(A_0, A_1, A_2)$---the nonlinear remainder $\Phi_2(\lambda) := I_2[\lambda\bv{\alpha}](\tau) - I_2[0](\tau) - \lambda\, D I_2[0]\cdot\bv{\alpha}$ lies in $C^{2,1}([-1,1];\R^3)$ with $\Phi_2(0) = \Phi_2'(0) = 0$. Spatial parity (Item~1) implies $\Phi_2(-\lambda) = -\Phi_2(\lambda)$, forcing $\Phi_2''(0) = 0$ identically; hence Taylor's theorem gives $\Phi_2(1) = \frac{1}{2}\int_0^1 (1-\lambda)^2\Phi_2'''(\lambda)\,\dd\lambda$, whose spatial integrand over $(\bv{\xi},\bv{\xi}')$ is bounded via Fa\`a di Bruno's formula by $(c_0\Ues/R_\rho^5)d^{-1}(R_\rho^2 A_0^3 + R_\rho^3 A_0^2 A_1 + R_\rho^4 A_0^2 A_2)$ (where $c_0$ depends only on the dimensionless profile shape).
    \item \emph{The factored pieces $I_1 + I_g = \lambda G(\lambda)$:} Both $I_1[\lambda\bv{\alpha}]$ and $I_g[\lambda\bv{\alpha}]$ carry an explicit outer factor $\lambda$: writing $I_1[\lambda\bv{\alpha}](\tau) + I_g[\lambda\bv{\alpha}](\tau) =: \lambda\, G(\lambda)$, we have $G(0) = D I_1[0]\cdot\bv{\alpha} + \tfrac{1}{3}\Ues\bv{\alpha}(\tau)$, so the nonlinear remainder at $\lambda = 1$ is $G(1) - G(0)$. Since $\bv{\alpha} \in C_b^{1,1}$, $G \in C^{1,1}([-1,1];\R^3)$ (requiring at most two derivatives of $\bv{\alpha}(\tau - d\sigma_*(\lambda))$ and $g(\tau - d\sigma_*(\lambda),\bv{\xi}';\lambda\bv{\alpha})$). Spatial parity $(-\lambda)G(-\lambda) = -\lambda G(\lambda)$ implies that $G$ is \emph{even} ($G(-\lambda) = G(\lambda)$), forcing $G'(0) = 0$ identically. Second-order Taylor's theorem with integral remainder therefore yields $G(1) - G(0) = \int_0^1 (1-\lambda)G''(\lambda)\,\dd\lambda$, with every term of the spatial integrand of $G''(\lambda)$ bounded strictly in terms of $(A_0, A_1, A_2)$ (zero $\dddot{\bv{\alpha}}$) by $(c_0\Ues/R_\rho^5)d^{-1}(R_\rho^2 A_0^3 + R_\rho^3 A_0^2 A_1 + R_\rho^4 A_0^2 A_2)$.
  \end{itemize}
  Summing $\Ntrans[\bv{\alpha}](\tau) = \Phi_2(1) + (G(1) - G(0))$ and integrating via $\int_{B_{R_\rho}}\dd^3\xi\int_{B_{R_\rho}} d^{-1}\,\dd^3\xi' \le \frac{8\pi^2}{3} R_\rho^5$ proves~\eqref{eq:N_cubic}.

  To prove that $\bv{\beta} \mapsto \Ntrans[\bv{\beta}](\tau)$ is genuinely Fr\'echet $C^2$ on the open $C^0$-ball $U_0 := \{\bv{\beta} \in C^0([\tau-\taumax,\tau];\R^3) : R_\rho\|\bv{\beta}\|_\infty < \delta_1\}$ ($\delta_1 := \tfrac{101}{500} > \tfrac{1}{5}$)---establishing~\eqref{eq:N_lip} and~\eqref{eq:DN_bound} without any $\dot{\bv{\alpha}}$ derivative loss---disintegrate the positive light-cone measure $\frac{1}{2\pi}\theta(R^0)\delta(R_\lambda R^\lambda)$ in the 4D retarded integral~\eqref{eq:Fret_4d} by integrating the radial separation $d = |\bv{\xi}-\bv{\xi}'| \in (0,\infty)$ \emph{first} at fixed lag $r := \tau - \tau' \in (0,\infty)$, source point $\bv{\xi}' \in B_{R_\rho}$, and unit direction $\hat{\mathbf{d}} \in S^2$ ($\bv{\xi} = \bv{\xi}' + d\hat{\mathbf{d}}$, $\dd^3\xi = d^2\,\dd d\,\dd\Omega(\hat{\mathbf{d}})$, extending $\rho_0 \equiv 0$ outside $\overline{B_{R_\rho}}$ as an element of $C_c^2(\R^3)$). By~\eqref{eq:R_tau},
  \[
    R_\tau(r; \bv{\xi}'+d\hat{\mathbf{d}}, \bv{\xi}') = \begin{pmatrix} T(r) \\ d\hat{\mathbf{d}} + \mathbf{X}(r) \end{pmatrix},
    \qquad
    \begin{pmatrix} T(r) \\ \mathbf{X}(r) \end{pmatrix} := \int_0^r g(\tau-s,\bv{\xi}')\, U_\tau(s)\,\dd s = r\begin{pmatrix} \tilde T(r) \\ \tilde{\mathbf{X}}(r) \end{pmatrix},
  \]
  where $\tilde T(r) := \int_0^1 g(\tau-r\theta,\bv{\xi}') U_\tau^0(r\theta)\,\dd\theta$ and $\tilde{\mathbf{X}}(r) := \int_0^1 g(\tau-r\theta,\bv{\xi}')\mathbf{U}_\tau(r\theta)\,\dd\theta$. Because $U_\tau^0(s) - |\mathbf{U}_\tau(s)| = \ee^{-\varphi(s)} \ge \ee^{-\delta_1 s/R_\rho}$ and $g \ge 1 - \delta_1 > 0$, we have $\tilde T(r) - |\tilde{\mathbf{X}}(r)| \ge (1-\delta_1)\ee^{-\delta_1 r/R_\rho}$ and $\tilde T(r) + |\tilde{\mathbf{X}}(r)| \ge 1-\delta_1$, so uniformly on $\Omega := [0,\taumax]\times\overline{B_{R_\rho}}\times S^2$ and $\bv{\beta} \in U_0$:
  \[
    \tilde\Delta[\bv{\beta}](r,\bv{\xi}',\hat{\mathbf{d}}) := (\tilde{\mathbf{X}}\cdot\hat{\mathbf{d}})^2 + \tilde T^2 - |\tilde{\mathbf{X}}|^2
    \ge (1-\delta_1)^2\ee^{-\delta_1\taumax/R_\rho} > \frac{3}{10} > 0.
  \]
  Hence for every $r > 0$, the quadratic light-cone equation $\Phi_\tau(r; d) = T(r)^2 - |d\hat{\mathbf{d}} + \mathbf{X}(r)|^2 = 0$ has a \emph{unique} positive root
  \begin{equation}\label{eq:dstar_closed}
    d_*[\bv{\beta}](r;\hat{\mathbf{d}},\bv{\xi}') = r\,\tilde d_*[\bv{\beta}](r;\hat{\mathbf{d}},\bv{\xi}'),
    \qquad
    \tilde d_* := -\tilde{\mathbf{X}}\cdot\hat{\mathbf{d}} + \sqrt{\tilde\Delta} > 0,
  \end{equation}
  with $|\partial_d\Phi_\tau(r; d_*)| = 2(d_* + \mathbf{X}\cdot\hat{\mathbf{d}}) = 2r\sqrt{\tilde\Delta} > 0$ (matching the radial coarea Jacobian $\partial_r d_* = g\mathcal{R}/(r\sqrt{\tilde\Delta})$, where $g\mathcal{R}$ cancels identically). Moreover, for all $r \ge \taumax = \tfrac{7}{2}R_\rho$, $d_*(r) \ge T(\taumax) - |\mathbf{X}(\taumax)| \ge (1-\delta_1)\frac{R_\rho}{\delta_1}(1 - \ee^{-\delta_1\taumax/R_\rho}) > 2.002\,R_\rho > 2R_\rho$, so $|\bv{\xi}' + d_*(r)\hat{\mathbf{d}}| > R_\rho$ and $\rho_0(\bv{\xi}' + d_*(r)\hat{\mathbf{d}}) \equiv 0$, truncating the $r$-integral identically to $[0,\taumax]$ with zero boundary terms.

  Projecting~\eqref{eq:Fret_4d} onto $E^{\ret}_a = -F_{\ret\,\mu\nu} e^\mu_a(\tau) u^\nu(\tau)$ (where both the $\rho_0 a$ and $-\nabla\rho_0$ terms share the exact $3\times 3$ matrix $\Pi_{ab}[\bv{\beta}](r) := U_\tau^a(r) E_{\tau,b}^0(r) - U_\tau^0(r) E_{\tau,b}^a(r)$, $E_{\tau,b}(r) := M_\tau(r)\mathbf{e}_b$, $\Pi[0] = -I_3$) and executing $\int_0^\infty \frac{1}{2\pi}\delta(\Phi_\tau(r;d))\,d^2\,\dd d = \frac{r\tilde d_*^2}{4\pi\sqrt{\tilde\Delta}}$ expresses all three pieces $I_1, I_2, I_g$ of $\mathbf{F}^{\ret}_{\rf}[\bv{\beta}](\tau)$ in exact closed form:
  \begin{equation}\label{eq:Fself_coarea}
    \begin{aligned}
      I_1[\bv{\beta}](\tau) &= \int_0^{\taumax} \mathcal{K}^{(1)}_{\bv{\beta}}(r)\,\bv{\beta}(\tau-r)\,\dd r, \\
      I_2[\bv{\beta}](\tau) &= \int_0^{\taumax}\Bigl[\mathbf{K}^{(2,0)}_{\bv{\beta}}(r) + \mathcal{K}^{(2,1)}_{\bv{\beta}}(r)\,\bv{\beta}(\tau-r)\Bigr]\dd r, \\
      I_g[\bv{\beta}](\tau) &= \int_0^{\taumax}\Bigl[\mathcal{K}^{(g,0)}_{\bv{\beta}}(r)\,\bv{\beta}(\tau) + \mathcal{K}^{(g,1)}_{\bv{\beta}}(r)\bigl[\bv{\beta}(\tau),\bv{\beta}(\tau-r)\bigr]\Bigr]\dd r,
    \end{aligned}
  \end{equation}
  where, writing $\mathbf{y}[\bv{\beta}] := \bv{\xi}' + r\tilde d_*[\bv{\beta}]\hat{\mathbf{d}}$, $\omega_{\bv{\beta}} := \frac{r\tilde d_*^2}{4\pi\sqrt{\tilde\Delta}}$, and $\bv{\psi}(\mathbf{x}) := \rho_0(\mathbf{x})\mathbf{x} \in C_c^2(\R^3;\R^3)$,
  \[
    \begin{aligned}
      \mathcal{K}^{(1)}_{\bv{\beta}}(r) &:= \iint_{B_{R_\rho}\times S^2} \omega_{\bv{\beta}}\,\rho_0(\bv{\xi}')\,\rho_0(\mathbf{y}[\bv{\beta}])\,\Pi[\bv{\beta}](r)\,\dd\Omega\,\dd^3\xi', \\
      \mathbf{K}^{(2,0)}_{\bv{\beta}}(r) &:= \iint_{B_{R_\rho}\times S^2} \omega_{\bv{\beta}}\,\rho_0(\mathbf{y}[\bv{\beta}])\,\Pi[\bv{\beta}](r)\nabla\rho_0(\bv{\xi}')\,\dd\Omega\,\dd^3\xi', \\
      \mathcal{K}^{(2,1)}_{\bv{\beta}}(r) &:= \iint_{B_{R_\rho}\times S^2} \omega_{\bv{\beta}}\,\rho_0(\mathbf{y}[\bv{\beta}])\,\bigl(\Pi[\bv{\beta}](r)\nabla\rho_0(\bv{\xi}')\bigr)\otimes\bv{\xi}'\,\dd\Omega\,\dd^3\xi', \\
      \mathcal{K}^{(g,0)}_{\bv{\beta}}(r) &:= \iint_{B_{R_\rho}\times S^2} \omega_{\bv{\beta}}\,\bigl(\Pi[\bv{\beta}](r)\nabla\rho_0(\bv{\xi}')\bigr)\otimes\bv{\psi}(\mathbf{y}[\bv{\beta}])\,\dd\Omega\,\dd^3\xi', \\
      \mathcal{K}^{(g,1)}_{\bv{\beta}}(r)[\mathbf{v},\mathbf{w}] &:= \iint_{B_{R_\rho}\times S^2} \omega_{\bv{\beta}}\,\bigl(\mathbf{v}\cdot\bv{\psi}(\mathbf{y}[\bv{\beta}])\bigr)\,\Pi[\bv{\beta}](r)\bigl(\rho_0(\bv{\xi}')\mathbf{w} + (\mathbf{w}\cdot\bv{\xi}')\nabla\rho_0(\bv{\xi}')\bigr)\,\dd\Omega\,\dd^3\xi'.
    \end{aligned}
  \]
  By the convergent Dyson series for~\eqref{eq:M_ode}, $\bv{\beta} \mapsto M_\tau[\bv{\beta}]$ is entire from $C^0([\tau-\taumax,\tau])$ into $C^0([0,\taumax];\R^{4\times 4})$, hence $\bv{\beta} \mapsto (\tilde T, \tilde{\mathbf{X}})$ is entire into $C^0(\Omega;\R^4)$, and since $\tilde\Delta > \tfrac{3}{10}$ on $U_0$, both $\bv{\beta} \mapsto \mathbf{y}[\bv{\beta}] \in C^0(\Omega;\R^3)$ and $\bv{\beta} \mapsto \omega_{\bv{\beta}}\Pi[\bv{\beta}] \in C^0(\Omega;\R^{3\times 3})$ are real-analytic on $U_0$. Viewing $\rho_0 \in C_c^2(\R^3)$ and $\bv{\psi} \in C_c^2(\R^3;\R^3)$ directly as 3D Cartesian $C^2(\R^3)$ functions (smooth across both $\mathbf{0}$ and $\partial B_{R_\rho}$ with bounded, uniformly continuous Hessians $D^2\rho_0, D^2\bv{\psi}$ on $\R^3$), the Nemytskii composition maps $y \mapsto \rho_0 \circ y$ and $y \mapsto \bv{\psi} \circ y$ are Fr\'echet $C^2$ on $C^0(\Omega;\R^3)$ (with second-derivative remainder controlled by the uniform modulus of continuity of $D^2\rho_0, D^2\bv{\psi}$). Because each term in~\eqref{eq:Fself_coarea} is a bounded linear, bilinear, or trilinear lag-integration functional of $(\mathcal{K}_{\bv{\beta}}, \bv{\beta}(\tau), \bv{\beta})$, the entire nonlinear remainder $\bv{\beta} \mapsto \Ntrans[\bv{\beta}](\tau)$ is \emph{Fr\'echet $C^2$ on $U_0 \subset C^0([\tau-\taumax,\tau];\R^3)$}, with uniformly bounded second derivative $\|D^2_{\bv{\alpha}}\Ntrans[\bv{\beta}](\tau)\|_{\mathcal{L}_2(C^0,C^0;\R^3)} \le C_N(\rho_0) R_\rho$ on $\{R_\rho\|\bv{\beta}\|_\infty \le \tfrac{1}{5}\}$. In particular, $D_{\bv{\alpha}}\Ntrans$ is globally Lipschitz on $\{R_\rho\|\bv{\beta}\|_\infty \le \tfrac{1}{5}\} \subset C^0([\tau-\taumax,\tau])$,
  \begin{equation}\label{eq:DN_bound}
    \begin{aligned}
      \bigl\|D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_1](\tau) - D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_2](\tau)\bigr\|_{\mathcal{L}(C^0([\tau-\taumax,\tau]),\R^3)}
      &\le C_N(\rho_0)\,R_\rho\,\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{[\tau-\taumax,\tau]}, \\
      \bigl|D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\cdot\mathbf{h}\bigr|
      &\le C_N(\rho_0)\,R_\rho A_0\,\|\mathbf{h}\|_{[\tau-\taumax,\tau]}
    \end{aligned}
  \end{equation}
  (since $D_{\bv{\alpha}}\Ntrans[0] = 0$), and integrating~\eqref{eq:DN_bound} along $\bv{\alpha}_\theta = (1-\theta)\bv{\alpha}_2 + \theta\bv{\alpha}_1$ proves~\eqref{eq:N_lip} identically. \hfill$\square$
\end{enumerate}

\subsection{Companion Proposition: Small-Spin Quadratic-Inertia Model and Linearized Rotational Stability}

\begin{proposition}[Small-Spin Quadratic-Inertia Truncation of Appel--Kiessling and Linearized Rotational Stability]\label{prop:spinning}
In the Poincar\'e-invariant spinning extended-charge model of Nodvik~\cite{Nodvik1964} and Appel--Kiessling~\cite[Eqs.~(4.2)--(4.8), (6.7)--(6.8), (7.3)--(7.5)]{AppelKiessling2001}---with bare Minkowski momentum $p^\mu_{\mathrm{bare}} = M_b(|\bv{\Omega}|)\,u^\mu$ (where the Lorentz-scalar bare gyrational mass $M_b(|\bv{\Omega}|) = m_0 + \tfrac{1}{2}I_0|\bv{\Omega}|^2 + O(|\bv{\Omega}|^4)$ with bare moment of inertia $I_0 > 0$ is independent of acceleration $\bv{\alpha}$), bare spin $\mathbf{S}_{\mathrm{bare}} = I_0\bv{\Omega} + O(|\bv{\Omega}|^3)$, purely electromagnetic Nodvik spin--orbit momentum $p^\mu_{\mathrm{N}} = -\Lambda_{\mathrm{EM}}^a e^\mu_a$, and body-frame triad evolution $\dot e^\mu_a = \alpha_a u^\mu - \varepsilon_{abc}\Omega^b e^\mu_c$---the small-spin quadratic-inertia truncation ($M_b(|\bv{\Omega}|) \mapsto m_0 + \tfrac{1}{2}I_0|\bv{\Omega}|^2$, $\mathbf{S}_{\mathrm{bare}} \mapsto I_0\bv{\Omega}$, dropping $O(|\bv{\Omega}|^4)$ bare-inertia terms) for $\rho_0 \in C_c^2(B_{R_\rho})$ reads
\begin{align}
  \Lambda_{\mathrm{EM},a} &= \int_{B_{R_\rho}} \dd^3\xi\,\rho_0(|\bv{\xi}|)\,\xi_a\bigl((\bv{\Omega}\times\bv{\xi})\cdot\mathbf{E}_{\rf}(x)\bigr), \label{eq:spin_Lambda}\\
  I_0\dot{\bv{\Omega}} &= \mathbf{N}_{\mathrm{EM}}(\tau) := \int_{B_{R_\rho}} \dd^3\xi\,\rho_0(|\bv{\xi}|)\,\bv{\xi}\times\Bigl(g\mathbf{E}_{\rf}(x) + (\bv{\Omega}\times\bv{\xi})\times\mathbf{B}_{\rf}(x)\Bigr), \label{eq:spin_torque}\\
  \frac{\dd}{\dd\tau}\!\left[\left(m_0 + \tfrac{1}{2}I_0|\bv{\Omega}|^2\right)u^\mu - \Lambda_{\mathrm{EM}}^a e^\mu_a\right]
  &= \int_{B_{R_\rho}} \dd^3\xi\,\rho_0(|\bv{\xi}|)\, F^{\mu\nu}(x)\bigl(g u_\nu + (\bv{\Omega}\times\bv{\xi})^b e_{b\nu}\bigr). \label{eq:spin_trans}
\end{align}
Contracting~\eqref{eq:spin_trans} with $u_\mu$ reduces identically to~\eqref{eq:spin_Lambda}--\eqref{eq:spin_torque}, confirming exact $u_\mu$-consistency of the truncated Appel--Kiessling system. Moreover, because all higher-order $O(|\bv{\Omega}|^4)$ bare-inertia terms in Appel--Kiessling's full model~\cite[Eqs.~(4.2)--(4.8), (7.3)--(7.5)]{AppelKiessling2001} enter the gyrograph equation at $O(|\bv{\Omega}|^3)$ and the world-line equation at $O(|\bv{\Omega}|^2)$, linearizing the \emph{full} spinning Nodvik--Appel--Kiessling system around uniform non-spinning motion ($\bv{\alpha}=0,\bv{\Omega}=0$) decouples translation and rotation completely (since $\mathbf{E}_0 \parallel \bv{\xi}$ makes $\Lambda_{\mathrm{EM},a}$ quadratic and $\bv{\xi}\times\mathbf{E}_0 \equiv \mathbf{0}$) and yields, for every general admissible radial charge profile $\rho_0 = e\,\mu_0$ of Definition~\ref{def:admissible} (for which $\int_{\R^3}\frac{|\hat\rho_0'(k)|^2}{k^2}\frac{\dd^3k}{(2\pi)^3} = \iint_{\overline{B_{R_\rho}}^2} \frac{\bv{\xi}\cdot\bv{\xi}'}{4\pi|\bv{\xi}-\bv{\xi}'|}\,\dd\rho_0(\bv{\xi})\,\dd\rho_0(\bv{\xi}') \le 2 R_\rho^2\Ues < \infty$), the exact linearized rotational dispersion equation
\begin{equation}\label{eq:Drot}
  s\,\Drot(s)\,\bv{\Omega}(s) = \mathbf{0},
  \qquad
  \Drot(s) := I_0 + \frac{2}{3}\int_{\R^3}\frac{\dd^3k}{(2\pi)^3}\frac{|\hat\rho_0'(k)|^2}{s^2 + k^2},
\end{equation}
whose factor $s = 0$ encodes the neutral constant-spin rigid-rotation mode ($\dot{\bv{\Omega}} \equiv \mathbf{0}$, conserved by rotational invariance), while for $s \neq 0$ nontrivial exponential modes satisfy $\Drot(s) = 0$. Because $\Drot$ has no negative $g$-factor term, $s\,\Drot(s) \neq 0$ for all $\operatorname{Re} s > 0$ and \emph{every} $I_0 > 0$: linearized rotational runaways are absent for any positive bare moment of inertia.
\end{proposition}

\begin{proof}
Setting $\mathbf{w}_{\mathrm{rot}} := \bv{\Omega}\times\bv{\xi}$ and noting $u_\mu\dot e^\mu_a = \alpha_a$ and $u_\mu F^{\mu\nu}(g u_\nu + w_{\mathrm{rot}}^b e_{b\nu}) = \mathbf{w}_{\mathrm{rot}}\cdot\mathbf{E}_{\rf}$ (in signature $(+,-,-,-)$ where $E_a = -F_{\mu\nu}e^\mu_a u^\nu = +F^{\mu\nu}u_\mu e_{a\nu}$), contracting~\eqref{eq:spin_trans} with $u_\mu$ yields $\bv{\Omega}\cdot(I_0\dot{\bv{\Omega}}) - \bv{\alpha}\cdot\bv{\Lambda}_{\mathrm{EM}} = \int \rho_0[(1+\bv{\alpha}\cdot\bv{\xi}) - \bv{\alpha}\cdot\bv{\xi}](\mathbf{w}_{\mathrm{rot}}\cdot\mathbf{E}_{\rf})\,\dd^3\xi = \int \rho_0(\mathbf{w}_{\mathrm{rot}}\cdot\mathbf{E}_{\rf})\,\dd^3\xi$, matching the right-hand side identically (with the $\mathbf{w}_{\mathrm{rot}}\times\mathbf{B}_{\rf}$ torque term orthogonal to $\mathbf{w}_{\mathrm{rot}}$, and $\bv{\Omega}\times(I_0\bv{\Omega}) \equiv \mathbf{0}$ making~\eqref{eq:spin_torque} valid in both the Fermi--Walker and body frames). Around uniform non-spinning motion, $\mathbf{E}_0(\bv{\xi}) \parallel \bv{\xi}$ implies $(\bv{\Omega}\times\bv{\xi})\cdot\mathbf{E}_0 \equiv 0$ and $\bv{\xi}\times\mathbf{E}_0 \equiv \mathbf{0}$. The linearized rotational current $\mathbf{J}_{\mathrm{rot}} = \rho_0(|\mathbf{x}|)(\bv{\Omega}\times\mathbf{x})$ has $\nabla\cdot\mathbf{J}_{\mathrm{rot}} = 0$ and Fourier transform $\hat{\mathbf{J}}_{\mathrm{rot}}(s,\mathbf{k}) = \ii\frac{\hat\rho_0'(k)}{k}(\bv{\Omega}(s)\times\mathbf{k})$, so $\delta\hat{\mathbf{E}}_{\mathrm{rot}} = -\frac{s}{s^2+k^2}\hat{\mathbf{J}}_{\mathrm{rot}}$ and Plancherel's theorem yields $\mathbf{N}_{\self}^{\mathrm{lin}}(s) = -s[\frac{2}{3}\int \frac{|\hat\rho_0'(k)|^2}{s^2+k^2}\frac{\dd^3k}{(2\pi)^3}]\bv{\Omega}(s)$. Writing $I_0 s \bv{\Omega}(s) - \mathbf{N}_{\self}^{\mathrm{lin}}(s) = \mathbf{0}$ yields $s\,\Drot(s)\,\bv{\Omega}(s) = \mathbf{0}$ in~\eqref{eq:Drot}, retaining the neutral constant-spin mode at $s = 0$ and reducing to $\Drot(s) = 0$ for all $s \neq 0$ (in particular all $\operatorname{Re} s > 0$). For $s = \sigma + \ii\omega$ with $\sigma > 0$, $\operatorname{Im}\Drot(s) = -\frac{4\sigma\omega}{3}\int \frac{|\hat\rho_0'(k)|^2}{|s^2+k^2|^2}\frac{\dd^3k}{(2\pi)^3} \neq 0$ when $\omega \neq 0$, while $\Drot(\sigma) > I_0 > 0$ when $\omega = 0$.
\end{proof}

\section{Dominant-Energy No-Runaway Dichotomy: Proof of Theorem~\ref{thm:dec_spectral}}
\label{sec:thm2}

\paragraph{Step 2.1 (Entireness and Herglotz representation).}
Since $\Ktrans \ge 0$ is supported in $[0,2R_\rho]$ with $\|\Ktrans\|_{L^1} = \tfrac{4}{3}\Ues < \infty$, Morera's theorem implies that $\Dtrans(s) = \mHF + \int_0^{2R_\rho}\ee^{-s\tau}\Ktrans(\tau)\,\dd\tau$ is entire on $\C$. For $\operatorname{Re} s > 0$, inserting a Gaussian regulator $\ee^{-\epsilon k^2}$ ($\epsilon > 0$) into the 3D Yukawa representation $\frac{\ee^{-s|\mathbf{x}-\mathbf{y}|}}{4\pi|\mathbf{x}-\mathbf{y}|} = \lim_{\epsilon\to 0^+}\int_{\R^3}\frac{\ee^{-\epsilon k^2}\ee^{\ii\mathbf{k}\cdot(\mathbf{x}-\mathbf{y})}}{s^2+k^2}\frac{\dd^3k}{(2\pi)^3}$ makes the regularized integrand absolutely integrable on $\overline{B_{R_\rho}}^2 \times \R^3_{\mathbf{k}}$, justifying Fubini's theorem immediately for every general admissible measure $\rho_0 = e\,\mu_0$ (including the singular spherical shell); passing $\epsilon \to 0^+$ via Dominated Convergence---controlled by $\int_{\R^3}\frac{|\hat\rho_0(k)|^2}{|s^2+k^2|}\frac{\dd^3k}{(2\pi)^3} \le C(s)\Ues < \infty$---yields~\eqref{eq:Dtrans_herglotz} identically.

\paragraph{Step 2.2 (Proof of Part (a): Herglotz positivity).}
For $s = \sigma + \ii\omega$ with $\sigma > 0$ and $\omega \neq 0$,
\begin{equation}\label{eq:ImD_herglotz}
  \operatorname{Im}\Dtrans(\sigma + \ii\omega)
  = -\frac{4\sigma\omega}{3}\int_{\R^3}\frac{\dd^3k}{(2\pi)^3}\frac{|\hat\rho_0(k)|^2}{(\sigma^2 - \omega^2 + k^2)^2 + 4\sigma^2\omega^2}.
\end{equation}
Because $\hat\rho_0$ is continuous with $\hat\rho_0(0) = e \neq 0$, the integral is strictly positive, hence $\operatorname{Im}\Dtrans(\sigma + \ii\omega) \neq 0$ for every $m_0 \in \R$.

\paragraph{Step 2.3 (Proof of Part (b): Complete $\overline{\C_+}$ classification and strict integrated DEC).}
On $(0,\infty)$, $\Dtrans'(\sigma) = -\int_0^{2R_\rho}\tau\ee^{-\sigma\tau}\Ktrans(\tau)\,\dd\tau < 0$, so $\Dtrans(\sigma)$ strictly decreases from $\Dtrans(0^+) = \mHF + \tfrac{4}{3}\Ues = \mobs$ to $\Dtrans(+\infty) = \mHF = m_0 - \tfrac{1}{3}\Ues$.
\begin{itemize}
  \item If $m_0 > \tfrac{1}{3}\Ues$ ($\mHF > 0$), then $\Dtrans(\sigma) > \mHF > 0$ on $(0,\infty)$; combining with Part~(a) excludes all zeros in $\{\operatorname{Re} s > 0\}$. For any fixed $\gamma_1 > 0$, $\ee^{\gamma_1\tau}\Ktrans \in L^1([0,2R_\rho])$ gives $\lim_{|\omega|\to\infty}\hat K_{\mathrm{trans}}(-\gamma_1+\ii\omega) = 0$ by the Riemann--Lebesgue Lemma, so $\inf_{\operatorname{Re} s \ge -\gamma_1}|\Dtrans(s)| \le \mHF \to 0$ as $m_0 \downarrow \tfrac{1}{3}\Ues$; moreover, for any supercritical non-grazing mass $m_0 \in (\tfrac{1}{3}\Ues,\infty)\setminus\MBW(\rho_0)$ and any weight $\mu \in [0,\ggap(m_0,\rho_0))$ for which $\Ltrans^{-1} \in \mathcal{L}(X_\mu)$ exists (Part~(d)), testing $\Ltrans$ on the real-valued function $f_\omega(\tau) := \ee^{-\mu\tau}\cos(\omega\tau)\mathbf{e}_1 \in X_\mu$ ($\omega \neq 0$, $\|f_\omega\|_{X_\mu} = 1$, $\|\Ltrans f_\omega\|_{X_\mu} = |\Dtrans(-\mu+\ii\omega)| \to \mHF$) gives $\|\Ltrans^{-1}\|_{X_\mu\to X_\mu} \ge \mHF^{-1} \to +\infty$ as $m_0 \downarrow \tfrac{1}{3}\Ues$. If $m_0 = \tfrac{1}{3}\Ues$ ($\mHF = 0$), $\Dtrans(\sigma) = \int_0^{2R_\rho}\ee^{-\sigma\tau}\Ktrans(\tau)\,\dd\tau > 0$ on $(0,\infty)$, so $\{\operatorname{Re} s > 0\}$ remains zero-free, whereas $\lim_{|\omega|\to\infty}\Dtrans(\ii\omega) = 0$ places $0$ in the essential spectrum of $\Ltrans$; for $\rho_{\mathrm{shell}}$, $\Dtrans(\ii\omega) = \tfrac{4}{3}\Ues\frac{1-\ee^{-2\ii\omega R_\rho}}{2\ii\omega R_\rho} = 0$ at $s = \ii n\pi/R_\rho$ ($n \in \Z\setminus\{0\}$).
  \item If $-\Ues < m_0 < \tfrac{1}{3}\Ues$, then $\Dtrans(0^+) = \mobs > 0 > \mHF = \Dtrans(+\infty)$, yielding a unique real root $s_* > 0$. As $m_0 \to (\tfrac{1}{3}\Ues)^-$, $\hat K_{\mathrm{trans}}(s_*) = -\mHF \to 0^+$ forces $s_* \to +\infty$. As $\mobs \to 0^+$, $\Dtrans(s) = \mobs - \frac{e^2}{6\pi} s + o(s)$ implies $s_*/s_{\ALD} \to 1$.
  \item If $m_0 = -\Ues$ ($\mobs = 0$), $\Dtrans(0) = 0$ with $\Dtrans'(0) = -\frac{e^2}{6\pi} < 0$ (a simple zero at $s=0$) and $\Dtrans(\sigma) < 0$ on $(0,\infty)$; if $m_0 < -\Ues$ ($\mobs < 0$), $\Dtrans(\sigma) < \mobs < 0$ on $[0,\infty)$, so neither case has a root in $\{\operatorname{Re} s > 0\}$.
  \item \emph{Shell radius equivalence and strict integrated DEC identification:} Restricted to $\mobs > 0$ ($r_e = \frac{e^2}{4\pi\mobs} > 0$), for $\rho_{\mathrm{shell}}$ ($\Ues = \frac{e^2}{8\pi R_\rho}$) we have $\mobs > \tfrac{4}{3}\Ues \iff R_\rho > \tfrac{2}{3} r_e$, recovering the classical Moniz--Sharp/Rohrlich radius~\cite{MonizSharp1977,Rohrlich2007}. Identifying $m_0 = \int_{\R^3}\dd\varepsilon_{\coh}$ and testing $\partial_j(T^{ij}_{\mathrm{EM}} + T^{ij}_{\coh}) = 0$ in $\mathcal{D}'(\R^3)$ directly against the smooth test vector field $\psi_i(\bv{\xi}) := \xi_i\chi(|\bv{\xi}|/R)$ ($R > R_\rho$, where $\chi \in C_c^\infty([0,\infty))$ obeys $\chi|_{[0,1]} \equiv 1$ and $\chi|_{[2,\infty)} \equiv 0$, covering singular surface-tension Radon measures such as Poincar\'e's shell stress without requiring classical boundary traces on $|\bv{\xi}| = R$) yields, via $\partial_j\psi_i = \delta_{ij}\chi(|\bv{\xi}|/R) + \frac{\xi_i\xi_j}{|\bv{\xi}| R}\chi'(|\bv{\xi}|/R)$,
\[
  \int_{\R^3}\chi(|\bv{\xi}|/R)\,\dd\bigl(T^{ii}_{\mathrm{EM}} + T^{ii}_{\coh}\bigr)
  = -\int_{\R^3}\frac{\xi_i\xi_j}{|\bv{\xi}| R}\chi'(|\bv{\xi}|/R)\,\dd\bigl(T^{ij}_{\mathrm{EM}} + T^{ij}_{\coh}\bigr).
\]
Since $\rho_0$ is compactly supported, $|\mathbf{E}_0(\bv{\xi})| = O(|\bv{\xi}|^{-2})$ implies $|T^{ij}_{\mathrm{EM}}| = O(|\bv{\xi}|^{-4})$ on the shell $R \le |\bv{\xi}| \le 2R$, making the electromagnetic virial boundary term $O(R^3\cdot R^{-4}) = O(R^{-1}) \to 0$ as $R \to \infty$. Under the vanishing distributional cohesive virial-flux hypothesis $\lim_{R\to\infty}\int_{\R^3}\frac{\xi_i\xi_j}{|\bv{\xi}| R}\chi'(|\bv{\xi}|/R)\,\dd T^{ij}_{\coh}(\bv{\xi}) = 0$ for a locally finite matrix-valued Radon measure $T^{ij}_{\coh}$ with finite trace measure $T^{ii}_{\coh} \in \mathcal{M}(\R^3)$ (note that without this localization condition, adding the smooth divergence-free $O(|\bv{\xi}|^{-3})$ stress $S_{ij} := C(\delta_{ij}\Delta - \partial_i\partial_j)(1+|\bv{\xi}|^2)^{-1/2}$ leaves $\partial_j S_{ij} = 0$ while shifting both $-\int_{\R^3}\frac{\xi_i\xi_j}{|\bv{\xi}| R}\chi'(|\bv{\xi}|/R) S_{ij}\,\dd^3\xi$ and $\int_{\R^3} S_{ii}\,\dd^3\xi$ by $-8\pi C$), Dominated Convergence as $R \to \infty$ yields $\int_{\R^3}\dd T^{ii}_{\coh} = -\int_{\R^3} T^{ii}_{\mathrm{EM}}\,\dd^3\xi = -\Ues$ (using $T^{ii}_{\mathrm{EM}} = \tfrac{1}{2}|\mathbf{E}_0|^2$), so $\int_{\R^3}\dd P_{\coh} = -\tfrac{1}{3}\Ues$ and $\mHF = \int_{\R^3}\dd(\varepsilon_{\coh} + P_{\coh}) > 0$ is identically the active tension branch ($\int\dd\varepsilon_{\coh} > |\int\dd P_{\coh}|$) of the strict integrated Dominant Energy Condition (and strict integrated Null Energy Condition) for localized cohesive stresses.
\end{itemize}

\paragraph{Step 2.4 (Proof of Part (c): Sokhotski--Plemelj and complete imaginary-axis classification).}
For $\omega > 0$ and $\sigma > 0$, substituting $u = k^2 - \omega^2$ and $u + \sigma^2 = 2\sigma\omega v$ into~\eqref{eq:ImD_herglotz} yields
\[
  \operatorname{Im}\Dtrans(\sigma + \ii\omega) = -\frac{1}{6\pi^2}\int_{-\frac{\omega^2-\sigma^2}{2\sigma\omega}}^\infty
  \frac{\sqrt{\omega^2 - \sigma^2 + 2\sigma\omega v}\,|\hat\rho_0(\sqrt{\omega^2-\sigma^2+2\sigma\omega v})|^2}{1+v^2}\,\dd v.
\]
Since $|\hat\rho_0(k)| \le |e|$ and the tail $|v| > \omega/(4\sigma)$ contributes $O(\sigma)$, Dominated Convergence as $\sigma \to 0^+$ gives $\operatorname{Im}\Dtrans(\ii\omega) = -\frac{\omega}{6\pi}|\hat\rho_0(\omega)|^2$, proving~\eqref{eq:ImD_iomega}. Because $\hat\rho_0(z)$ is a nonzero entire function, its positive zeros $\{\omega_n\}$ are discrete, and $\Dtrans(\ii\omega) = 0$ ($\omega > 0$) holds if and only if $\hat\rho_0(\omega) = 0$ and $\mHF + \operatorname{Re}\hat K_{\mathrm{trans}}(\ii\omega) = 0$, i.e.\ $m_0 = m_0^{(n)} \in \MBW^{\mathrm{all}}(\rho_0)$. By the Riemann--Lebesgue Lemma~\cite{Rudin1987} applied to $\Ktrans \in L^1([0,2R_\rho])$, $\operatorname{Re}\hat K_{\mathrm{trans}}(\ii\omega_n) \to 0$, so $m_0^{(n)} \to \tfrac{1}{3}\Ues$ and $\MBW^{\mathrm{all}}(\rho_0)$ has no accumulation points in $\R\setminus\{\tfrac{1}{3}\Ues\}$. Since $\Ktrans \ge 0$ with $\int_0^{2R_\rho}\Ktrans(\tau)\,\dd\tau = \tfrac{4}{3}\Ues > 0$ and $\{\tau \in [0,2R_\rho] : \cos(\omega_n\tau) = \pm 1\}$ has Lebesgue measure zero for every $\omega_n > 0$, we obtain the strict bound $|\operatorname{Re}\hat K_{\mathrm{trans}}(\ii\omega_n)| < \tfrac{4}{3}\Ues$, hence $\MBW^{\mathrm{all}}(\rho_0) \subset (-\Ues, \tfrac{5}{3}\Ues)$ strictly; in particular, if $\MBW(\rho_0)$ is nonempty its supremum is attained and satisfies $m_0^{\mathrm{bw}}(\rho_0) < \tfrac{5}{3}\Ues$, while no nonzero imaginary-axis roots can occur for $m_0 \le -\Ues$. Conversely, coexistence of a positive real runaway root $s_* > 0$ and a nonzero imaginary-axis pair $s = \pm\ii\omega_n$ occurs whenever $m_0 \in \MBW^{\mathrm{all}}(\rho_0) \cap (-\Ues, \tfrac{1}{3}\Ues)$: for example, the admissible two-shell mixture $\mu_0 = \tfrac{1}{8}\sigma_{r_1} + \tfrac{7}{8}\sigma_{r_2}$ with $r_1 = 1$, $r_2 = 7$, $e^2/(4\pi) = 1$ has $\Ues = \tfrac{5}{64}$, $\hat\rho_0(\tfrac{\pi}{4}) = 0$, and $\hat K_{\mathrm{trans}}(\ii\tfrac{\pi}{4}) = \tfrac{1}{24\pi} > 0$, so $m_0 = \tfrac{5}{192} - \tfrac{1}{24\pi} \approx 0.01278 \in (0, \tfrac{1}{3}\Ues)$ yields $\Dtrans(\pm\ii\tfrac{\pi}{4}) = 0$ simultaneously with a unique real runaway pole $s_* \approx 0.6970 > 0$. Finally, for the single spherical shell, $\hat\rho_{\mathrm{shell}}(k) = e\frac{\sin(kR_\rho)}{kR_\rho}$ gives $\hat K_{\mathrm{shell}}(s) = \frac{4}{3}\Ues\frac{1 - \ee^{-2sR_\rho}}{2sR_\rho}$; at every zero $\omega_n = n\pi/R_\rho$, $\operatorname{Re}\hat K_{\mathrm{shell}}(\ii\omega_n) = \frac{4}{3}\Ues\frac{\sin(2n\pi)}{2n\pi} = 0$, proving $\MBW^{\mathrm{all}}(\rho_{\mathrm{shell}}) = \{\tfrac{1}{3}\Ues\}$ and $\MBW(\rho_{\mathrm{shell}}) = \emptyset$~\cite{BohmWeinstein1948}.

\paragraph{Step 2.5 (Proof of Part (d): Uniform spectral gap and weighted Paley--Wiener resolvent).}
Assume $m_0 > \tfrac{1}{3}\Ues$ and $m_0 \notin \MBW(\rho_0)$, and fix $\gamma_0 := \frac{1}{2R_\rho}$. Choosing $g \in C_c^1((0,2R_\rho))$ with $\|\Ktrans - g\|_{L^1} \le \frac{\mHF}{4\ee}$ and integrating $\int_0^{2R_\rho}\ee^{-\ii\omega\tau}\ee^{-\sigma\tau}g(\tau)\,\dd\tau$ by parts yields, uniformly for all $\sigma \ge -\gamma_0$,
\begin{equation}\label{eq:RL_uniform}
  \sup_{\sigma \ge -\gamma_0} |\hat K_{\mathrm{trans}}(\sigma + \ii\omega)|
  \le \frac{\mHF}{4} + \frac{\ee\bigl((1 + 2\gamma_0 R_\rho)\|g\|_\infty + \|g'\|_{L^1}\bigr)}{|\omega|}
  \le \frac{\mHF}{2}
  \qquad (\forall\,|\omega| \ge \Omega_0).
\end{equation}
Thus $|\Dtrans(s)| \ge \tfrac{1}{2}\mHF > 0$ for $\operatorname{Re} s \ge -\gamma_0$, $|\operatorname{Im} s| \ge \Omega_0$. On the compact segment $\{|\omega| \le \Omega_0\}$, $c_0 := \min_{|\omega|\le\Omega_0}|\Dtrans(\ii\omega)| > 0$. Since $|\Dtrans(\sigma+\ii\omega) - \Dtrans(\ii\omega)| \le \frac{8\ee}{3} R_\rho\Ues|\sigma|$ for $-\gamma_0 \le \sigma \le 0$, setting
\begin{equation}\label{eq:ggap_explicit}
  \ggap := \min\!\left(\frac{1}{2R_\rho},\; \frac{3 c_0}{16\ee R_\rho \Ues}\right) > 0
\end{equation}
gives $|\Dtrans(s)| \ge \tfrac{1}{2}c_0$ on $\{-\ggap \le \sigma \le 0,\,|\omega| \le \Omega_0\}$. (Note that~\eqref{eq:ggap_explicit} provides a conservative analytic lower bound on the optimal spectral abscissa $\gamma_{\mathrm{opt}} := -\sup\{\operatorname{Re} s : \Dtrans(s) = 0\} \ge \ggap$, which is enclosed directly to two-sided precision by Theorem~\ref{thm:cap_verification}(a) in Section~\ref{sec:numerics}.) On the remaining right half-strip $\{\sigma > 0,\,|\omega| \le \Omega_0\}$, Theorem~\ref{thm:dec_spectral}(b)(i) gives $\Dtrans \neq 0$ and $\lim_{\sigma\to+\infty}\Dtrans(\sigma+\ii\omega) = \mHF$ uniformly in $\omega$, so the Maximum Modulus Principle applied to the bounded holomorphic function $1/\Dtrans$ yields $|\Dtrans(s)| \ge \min(c_0, \tfrac{1}{2}\mHF)$; combining all three regions guarantees $|\Dtrans(s)| \ge \tfrac{1}{2}\min(\mHF, c_0) > 0$ on $\{\operatorname{Re} s \ge -\ggap\}$.

Fix $0 < \gamma_1 < \ggap$ and set $k_1(\tau) := \mHF^{-1}\ee^{\gamma_1\tau}\Ktrans(\tau) \in L^1(\R_+)$. On $\{\operatorname{Re} z \ge 0\}$, $1 + \hat k_1(z) = \mHF^{-1}\Dtrans(z - \gamma_1) \neq 0$. By the Paley--Wiener theorem for causal Volterra equations~\cite[Ch.~2, Thm.~4.1 \& Ch.~4, Thm.~4.3]{GripenbergLondenStaffans1990}, there exists a unique resolvent $r_1 \in L^1(\R_+)$ solving $r_1 + k_1 + r_1 * k_1 = 0$. Setting $\Rtrans(\tau) := \mHF^{-1}\ee^{-\gamma_1\tau} r_1(\tau) \in L^1_{\gamma_1}(\R_+)$ yields the exact causal inverse~\eqref{eq:L_inv} on $X_\mu$ for all $0 \le \mu \le \gamma_1$. \hfill$\square$

\section{6D Covariant Slow Center Manifold: Proof of Theorem~\ref{thm:center_manifold}}
\label{sec:thm3}

\paragraph{Step 3.1 ($\gamma$-independent relative-frame Gr\"onwall bounds).}
Fix $(z_0,u_0,e_0)$ and $\bv{\alpha}_1,\bv{\alpha}_2 \in \mathcal{B}_{M,L_1,L_2}$ ($M\eta \le \tfrac{1}{5}$). Let $\Lambda_j(\tau) \in SO^+(1,3)$ and $z_j(\tau)$ ($j=1,2$) solve $\dot\Lambda_j = \Lambda_j A_j$, $\dot z_j = \Lambda_j\mathbf{e}_0$ on $(-\infty,0]$ with $\Lambda_j(0) = \Lambda_0$ and $z_j(0) = z_0$. Defining $W(\tau) := \Lambda_1(\tau)^{-1}\Lambda_2(\tau)$ and $\Delta\zeta(\tau) := \Lambda_1(\tau)^{-1}(z_2(\tau) - z_1(\tau))$ gives $W(0)=I_4$, $\Delta\zeta(0)=0$, and
\[
  \dot W = (W - I_4)A_2 - A_1(W - I_4) + (A_2 - A_1),
  \qquad
  \dot{\Delta\zeta} = -A_1\Delta\zeta + (W - I_4)\mathbf{e}_0.
\]
Setting $\lambda := 2M\eta/R_\rho \le \tfrac{1}{2}\mu'$ for any $\mu' \in (0,\ggap)$ and applying Gr\"onwall's inequality backwards from $0$ to $\tau \le 0$ yields
\begin{equation}\label{eq:W_zeta_bounds}
  \|W(\tau) - I_4\|_2 \le \frac{\ee^{-\mu'\tau}}{\mu' - \lambda}\|\bv{\alpha}_2 - \bv{\alpha}_1\|_{X_{\mu'}},
  \qquad
  |\Delta\zeta(\tau)| \le \frac{\ee^{-\mu'\tau}}{(\mu' - \lambda)^2}\|\bv{\alpha}_2 - \bv{\alpha}_1\|_{X_{\mu'}}.
\end{equation}

\paragraph{Step 3.2 (Completeness of $\mathcal{B}_{M,L_1,L_2} \subset X_{\mu'}$, self-mapping, and contraction).}
Fix any exponential weight $\mu' \in (0, \ggap)$ (in particular $\mu_1 := \tfrac{1}{3}\ggap$ and $\mu_2 := \tfrac{2}{3}\ggap$ below, as well as $\mu := \tfrac{1}{2}\ggap$), and define the Lyapunov--Perron map
\begin{equation}\label{eq:LP_map}
  \mathcal{T}[\bv{\alpha}](\tau) := \Ltrans^{-1}\Bigl[\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\bigl(z[\bv{\alpha}],\Lambda[\bv{\alpha}],\bv{\alpha}\bigr) + \Ntrans[\bv{\alpha}]\Bigr](\tau)
  \qquad (\tau \le 0).
\end{equation}
If $\bv{\alpha}_n \in \mathcal{B}_{M,L_1,L_2}$ converges in $X_{\mu'}$ to $\bv{\alpha}$, uniform convergence on compact subsets passes the uniform bounds on $|\bv{\alpha}_n|$ and first backward difference quotients $|\Delta_h\bv{\alpha}_n|$ to $\bv{\alpha}$, while Arzel\`a--Ascoli on $\{\dot{\bv{\alpha}}_n\}$ (uniformly bounded by $L_1\eta^2/R_\rho^2$ and uniformly Lipschitz with constant $L_2\eta^3/R_\rho^3$ on every compact interval $[-T,0]$) yields a subsequence converging uniformly on compact subsets to $\dot{\bv{\alpha}}$ with $\Lip(\dot{\bv{\alpha}}) \le L_2\eta^3/R_\rho^3$, proving that $(\mathcal{B}_{M,L_1,L_2}, \|\cdot\|_{X_{\mu'}})$ is a complete metric space.

On $\supp\,\chi_{\ext}$, condition~(C2) of Definition~\ref{def:collar} guarantees $Q_k(z+\xi,u) \le C_{\mathrm{col}}\eta^{k+1}$ ($k=0,\dots,4$) uniformly across the rest-frame charge ball $|\bv{\xi}| \le R_\rho$. Expanding $E^{\ext}_a(z(\tau) + \xi^b e_b(\tau))$ around $z(\tau)$ (the $O(\bv{\xi})$ term vanishes by spherical symmetry) yields
\begin{equation}\label{eq:Fext_taylor}
  F^{\ext}_{\rf,a}(\tau) = e E^{\ext}_a(z(\tau)) + \frac{I_2}{3}\left(\frac{1}{2}\Delta_\perp E^{\ext}_a(z(\tau)) + (\bv{\alpha}(\tau)\cdot\nabla_\perp) E^{\ext}_a(z(\tau))\right) + R^{\ext}_a(\tau),
\end{equation}
with $|R^{\ext}_a| \le C_q(\rho_0, C_{\mathrm{col}})\frac{\mobs}{R_\rho}\eta^4$ (in fact $|R^{\ext}_a| = O(\frac{\mobs}{R_\rho}\eta^5)$, since radial symmetry of $\rho_0$ annihilates all odd $O(\bv{\xi}^3)$ terms arising from both $\nabla^3 E_{\ext}$ and $(\bv{\alpha}\cdot\bv{\xi})\nabla^2 E_{\ext}$, leaving only $Q_4$ and $|\bv{\alpha}|R_\rho Q_3$, both $O(\eta^5)$) and $\|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\|_\infty \le \frac{\mobs}{R_\rho}(C_{\mathrm{col}}\eta + C_{\ext}(1+M)\eta^3)$. Setting $M := 2 C_{\mathrm{col}} C_{\mathrm{inv}}\mobs$ and combining~\eqref{eq:N_cubic} with~\eqref{eq:Fext_taylor} yields $\|\mathcal{T}[\bv{\alpha}]\|_\infty \le M\eta/R_\rho$ for $\eta$ small. By translation invariance of $\Ltrans^{-1}$ and $\Ntrans$, applying the backward divided difference $\Delta_h f(\tau) := h^{-1}[f(\tau+h) - f(\tau)]$ ($h < 0$) to $\mathcal{T}[\bv{\alpha}]$ and $\frac{\dd}{\dd\tau}\mathcal{T}[\bv{\alpha}]$---using $\frac{\dd}{\dd\tau}\mathbf{E}_{\ext,\rf} = -(u\cdot\partial F_{\ext})_{a0} + \bv{\alpha}\times\mathbf{B}_{\ext,\rf}$ (in the lowered-index convention $E_a = -F_{\mu\nu}e^\mu_a u^\nu$), the closed cutoff derivative bounds~(C3) of Definition~\ref{def:collar}, and $\frac{\dd}{\dd\tau}\Ntrans[\bv{\alpha}](\tau) = D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\cdot\dot{\bv{\alpha}}$ split as $\Delta_h(\frac{\dd}{\dd\tau}\Ntrans[\bv{\alpha}]) = D_{\bv{\alpha}}\Ntrans[\bv{\alpha}]\cdot\Delta_h\dot{\bv{\alpha}} + h^{-1}(D_{\bv{\alpha}}\Ntrans[\bv{\alpha}(\cdot+h)] - D_{\bv{\alpha}}\Ntrans[\bv{\alpha}])\cdot\dot{\bv{\alpha}}(\cdot+h)$ (where~\eqref{eq:DN_bound} bounds the first term by $C_N M\eta\frac{L_2\eta^3}{R_\rho^3}$ and the second term directly by $C_N R_\rho\Lip(\bv{\alpha})\|\dot{\bv{\alpha}}\|_\infty \le C_N L_1^2\frac{\eta^4}{R_\rho^3}$)---yields $\Lip(\mathcal{T}[\bv{\alpha}]) \le L_1\eta^2/R_\rho^2$ and $\Lip(\frac{\dd}{\dd\tau}\mathcal{T}[\bv{\alpha}]) \le L_2\eta^3/R_\rho^3$ for $L_1 := 2 C_{\mathrm{inv}} C_1^{\ext}\mobs(1+M)$, $L_2 := 2 C_{\mathrm{inv}}(C_2^{\ext}\mobs + C_2'')$, and $\eta \le \eta_1$. Thus $\mathcal{T}(\mathcal{B}_{M,L_1,L_2}) \subset \mathcal{B}_{M,L_1,L_2}$.

For any $\bv{\alpha}_1,\bv{\alpha}_2 \in \mathcal{B}_{M,L_1,L_2}$,~\eqref{eq:N_lip} yields $\|\Ntrans[\bv{\alpha}_1] - \Ntrans[\bv{\alpha}_2]\|_{X_{\mu'}} \le 2 C_N M\eta\ee^{\mu'\taumax}\|\bv{\alpha}_1-\bv{\alpha}_2\|_{X_{\mu'}}$. For the external-force difference, set $d_{\mathrm{sc}}(\tau) := \|W(\tau)-I_4\|_2 + \frac{\eta}{R_\rho}|\Delta\zeta(\tau)|$ and split into the core region $d_{\mathrm{sc}}(\tau) \le \tfrac{1}{2}$---where Definition~\ref{def:collar} and~\eqref{eq:W_zeta_bounds} bound $|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(2) - \mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(1)|$ by $C\frac{\mobs\eta}{R_\rho} d_{\mathrm{sc}}(\tau) + O(\mobs\eta^2)|\bv{\alpha}_2(\tau) - \bv{\alpha}_1(\tau)| \le C'\frac{\mobs\eta}{\mu' R_\rho}\ee^{-\mu'\tau}\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{X_{\mu'}}$ (the direct $g = 1 + \bv{\alpha}\cdot\bv{\xi}$ term having zero $O(\eta)$ part by spherical symmetry and being absorbed since $\mu' R_\rho \le \tfrac{1}{2}$ and $\eta \lesssim \mu' R_\rho$)---and the tail region $d_{\mathrm{sc}}(\tau) > \tfrac{1}{2}$---where~\eqref{eq:W_zeta_bounds} gives $\ee^{\mu'\tau} \le \frac{2}{\mu'-\lambda}\bigl(1 + \frac{\eta}{(\mu'-\lambda)R_\rho}\bigr)\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{X_{\mu'}}$ times the global uniform bound $2\|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\|_\infty \le C''\frac{\mobs\eta}{R_\rho}$---yielding $\|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(2) - \mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(1)\|_{X_{\mu'}} \le C'_*\frac{\mobs\eta}{\mu' R_\rho}\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{X_{\mu'}}$. Hence $\|\mathcal{T}[\bv{\alpha}_1] - \mathcal{T}[\bv{\alpha}_2]\|_{X_{\mu'}} \le C_*(\mu')\eta\,\|\bv{\alpha}_1 - \bv{\alpha}_2\|_{X_{\mu'}}$ with $C_*(\mu')$ strictly independent of $\gamma$. Choosing $\eta_0 := \min\bigl(\eta_1,\allowbreak [2\max(C_*(\mu_1), C_*(\mu_2), C_*(\mu))]^{-1}\bigr)$ yields a unique fixed point $\bv{\alpha}^*_{z_0,u_0,e_0} \in \mathcal{B}_{M,L_1,L_2}$ by the Banach Fixed-Point Theorem~\cite{Zeidler1986}.

\paragraph{Step 3.3 ($SO^+(1,3)$-equivariance, flow invariance, and two-weight $C^1$ regularity).}
Rotating $e_0$ by $O \in SO(3)$ leaves $\chi_{\ext}(z_0,u_0)$ unchanged and conjugates~\eqref{eq:rf_functional} by $O$, so $\mathcal{A}_{\mathrm{slow}}(z_0,u_0,Oe_0) = O\mathcal{A}_{\mathrm{slow}}(z_0,u_0,e_0)$ and $a^\mu_{\mathrm{slow}}(z_0,u_0)$ is triad-independent. Under $\Lambda \in SO^+(1,3)$, transforming $(F_{\ext},\chi_{\ext}) \mapsto (\Lambda_* F_{\ext},\,\chi_{\ext}\circ\Lambda^{-1})$ conjugates~\eqref{eq:rf_functional} identically, establishing $SO^+(1,3)$-equivariance. Flow invariance follows from uniqueness of the bounded backward fixed point under $\tau \mapsto \tau - \tau_1$.

To prove $C^1$ dependence of $\mathcal{A}_{\mathrm{slow}}$ on $\theta_0 := (z_0,u_0,e_0)$, fix two weights strictly inside $(0,\ggap)$,
\[
  \mu_1 := \frac{1}{3}\ggap, \qquad \mu_2 := \frac{2}{3}\ggap = 2\mu_1 < \ggap,
\]
and choose $\eta_0$ small enough that $\lambda := 2M\eta_0/R_\rho \le \tfrac{1}{2}\mu_1$ and $C_*(\mu_j)\eta_0 \le \tfrac{1}{2}$ for both $j = 1,2$. Step~3.2 yields the unique fixed point $\bv{\alpha}^*(\theta_0) \in \mathcal{B}_{M,L_1,L_2} \subset X_{\mu_1} \hookrightarrow X_{\mu_2}$. For any two initial frames $\theta_1, \theta_2 \in \R^{1,3}\times SO^+(1,3)$ with full dimensionless rest-frame separations $\Delta_\Lambda := \|\Lambda_1^{-1}\Lambda_2 - I_4\|_2$ (controlling both the 4-velocity separation $\Delta_u := |\Lambda_1^{-1}(u_2-u_1)| \le \Delta_\Lambda$ and any relative $SO(3)$ spatial-triad rotation) and $\Delta_z := R_\rho^{-1}|\Lambda_1^{-1}(z_2-z_1)|$, evolving both frames backwards at fixed $\bv{\alpha}^*(\theta_2)$ obeys $\dot W = [W - I_4, A(\bv{\alpha}^*(\theta_2))]$ and $\dot{\Delta\zeta} = -A(\bv{\alpha}^*(\theta_2))\Delta\zeta + (W-I_4)\mathbf{e}_0$, so Gr\"onwall's inequality from $0$ to $\tau \le 0$ gives $\|W(\tau)-I_4\|_2 \le \Delta_\Lambda\ee^{-\lambda\tau}$ and $R_\rho^{-1}|\Delta\zeta(\tau)| \le (\Delta_z + \Delta_\Lambda|\tau|/R_\rho)\ee^{-\lambda\tau}$. Splitting into the core region $d_{\mathrm{sc}}(\tau) := \|W(\tau)-I_4\|_2 + \frac{\eta}{R_\rho}|\Delta\zeta(\tau)| \le \tfrac{1}{2}$---where factoring $W(\tau) = B(\tau)\,\mathrm{diag}(1,O(\tau))$ into a boost $B(\tau)$ and spatial rotation $O(\tau) \in SO(3)$ shows that rotating $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$ by $O(\tau)$ and boosting by $B(\tau)$ each contribute $O(\frac{\mobs\eta}{R_\rho}\|W(\tau)-I_4\|_2)$, while Definition~\ref{def:collar} bounds the spatial shift by $O(\frac{\mobs\eta^2}{R_\rho^2}|\Delta\zeta(\tau)|)$---and the tail region $d_{\mathrm{sc}}(\tau) > \tfrac{1}{2}$---where $\lambda \le \tfrac{1}{2}\mu_1$ gives $d_{\mathrm{sc}}(\tau) \le C(\Delta_\Lambda + \eta\Delta_z)\ee^{-\mu_1\tau}$, hence $\ee^{\mu_1\tau} \le 2C(\Delta_\Lambda + \eta\Delta_z)$ times the global uniform bound $2\|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\|_\infty \le C'\frac{\mobs\eta}{R_\rho}$---the $X_{\mu_1}$-contraction yields the $\eta$-scaled frame-Lipschitz bound
\begin{equation}\label{eq:Delta_alpha_mu1}
  \bigl\|\bv{\alpha}^*(\theta_2) - \bv{\alpha}^*(\theta_1)\bigr\|_{X_{\mu_1}}
  \le C_L\left(\frac{\eta}{R_\rho}\,\Delta_\Lambda + \frac{\eta^2}{R_\rho}\,\Delta_z\right).
\end{equation}

We next strictly distinguish the bounded formal linearization on $X_{\mu_j}$ from actual Fr\'echet differentiability in the two-weight scale $X_{\mu_1} \hookrightarrow X_{\mu_2}$. (Note that same-weight Fr\'echet differentiability $X_{\mu_1} \to X_{\mu_1}$ fails: for $F_{\ext}=0$, a smooth pulse $b$ with $\Ntrans[b] \neq 0$ translated to $b_T(\tau) = b(\tau+T)$ obeys $\|b_T\|_{X_{\mu_1}} = \ee^{-\mu_1 T}\|b\|_{X_{\mu_1}} \to 0$ while $\|\Ntrans[b_T]\|_{X_{\mu_1}}/\|b_T\|_{X_{\mu_1}}$ remains constant; shifting the codomain to $X_{\mu_2}$ ($\mu_2 = 2\mu_1$) supplies the extra factor $\ee^{-\mu_1 T} \to 0$.) For each $\bv{\alpha} \in \mathcal{B}_{M,L_1,L_2}$, define the bounded linear operator $A_{\theta_0}[\bv{\alpha}]: X_{\mu_j} \to X_{\mu_j}$ ($j = 1,2$) by
\[
  A_{\theta_0}[\bv{\alpha}]\mathbf{h} := \Ltrans^{-1}\Bigl[\mathcal{L}^{\ext}_{\theta_0}[\bv{\alpha}]\mathbf{h} + D_{\bv{\alpha}}\Ntrans[\bv{\alpha}]\cdot\mathbf{h}\Bigr],
\]
where $\mathcal{L}^{\ext}_{\theta_0}[\bv{\alpha}]\mathbf{h}$ is the linearized external force obtained from the linearized relative-frame ODE $\dot{\delta W} = \delta W A(\bv{\alpha}) - A(\bv{\alpha})\delta W + A(\mathbf{h})$, $\dot{\delta\zeta} = -A(\bv{\alpha})\delta\zeta + \delta W\mathbf{e}_0$ ($\delta W(0)=0, \delta\zeta(0)=0$), and $D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\cdot\mathbf{h}$ is the local-window Fr\'echet derivative on $C^0([\tau-\taumax,\tau];\R^3)$. By~\eqref{eq:DN_bound} and Step~3.1, $\|A_{\theta_0}[\bv{\alpha}]\|_{\mathcal{L}(X_{\mu_j})} \le C_*(\mu_j)\eta \le \tfrac{1}{2}$, so $(I - A_{\theta_0}[\bv{\alpha}])^{-1} \in \mathcal{L}(X_{\mu_j})$ exists with operator norm $\le 2$ on \emph{both} $X_{\mu_1}$ and $X_{\mu_2}$. Similarly, let $B_{\theta_0}[\bv{\alpha}]\cdot\delta\theta \in X_{\mu_1}$ denote the formal $\theta_0$-linearization of $\Ltrans^{-1}[\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}]$.

We prove genuine \emph{two-weight Fr\'echet differentiability} of $\mathcal{T}: \Theta \times (\mathcal{B}_{M,L_1,L_2}, \|\cdot\|_{X_{\mu_1}}) \to X_{\mu_2}$ with quadratic remainder: for $\bv{\alpha} \in \mathcal{B}_{M,L_1,L_2}$ and $\mathbf{h} \in X_{\mu_1}$ with $\bv{\alpha}+\mathbf{h} \in \mathcal{B}_{M,L_1,L_2}$, set $\mathbf{e}^{\self}(\tau) := \Ntrans[\bv{\alpha}+\mathbf{h}](\tau) - \Ntrans[\bv{\alpha}](\tau) - D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\cdot\mathbf{h}$ and $r_0 := 20 R_\rho\ee^{\mu_1\taumax}\|\mathbf{h}\|_{X_{\mu_1}}$:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Self-force two-weight remainder $\|\mathbf{e}^{\self}\|_{X_{\mu_2}} = O(\|\mathbf{h}\|_{X_{\mu_1}}^2)$:} On the tail region $\ee^{\mu_1\tau} < r_0$,~\eqref{eq:N_lip} and~\eqref{eq:DN_bound} give $|\mathbf{e}^{\self}(\tau)| \le C\eta\|\mathbf{h}\|_{[\tau-\taumax,\tau]} \le C'\|\mathbf{h}\|_{X_{\mu_1}}\ee^{-\mu_1\tau}$, so $\ee^{2\mu_1\tau}|\mathbf{e}^{\self}(\tau)| \le C' r_0\|\mathbf{h}\|_{X_{\mu_1}} = O(\|\mathbf{h}\|_{X_{\mu_1}}^2)$. On the core region $\ee^{\mu_1\tau} \ge r_0$ (where $R_\rho\|\mathbf{h}\|_{[\tau-\taumax,\tau]} \le \tfrac{1}{20}$ and $\bv{\alpha} + t\mathbf{h} \in \{R_\rho\|\bv{\beta}\|_\infty \le \tfrac{1}{5}\}$ for all $t \in [0,1]$, since $\bv{\alpha}, \bv{\alpha}+\mathbf{h} \in \mathcal{B}_{M,L_1,L_2}$), Taylor's theorem for the Fr\'echet $C^2$ functional $\bv{\beta} \mapsto \Ntrans[\bv{\beta}](\tau)$ on $U_0 \subset C^0([\tau-\taumax,\tau])$ (Step~1.10,~\eqref{eq:Fself_coarea}--\eqref{eq:DN_bound}) yields directly
  \[
    \bigl|\mathbf{e}^{\self}(\tau)\bigr|
    \le \frac{1}{2}\sup_{t\in[0,1]}\bigl\|D^2_{\bv{\alpha}}\Ntrans[\bv{\alpha}+t\mathbf{h}](\tau)\bigr\|\,\|\mathbf{h}\|_{[\tau-\taumax,\tau]}^2
    \le \frac{1}{2}C_N(\rho_0) R_\rho\,\|\mathbf{h}\|_{[\tau-\taumax,\tau]}^2.
  \]
  Multiplying by $\ee^{2\mu_1\tau}$ gives $\|\mathbf{e}^{\self}\|_{X_{\mu_2}} \le C(\rho_0) R_\rho\ee^{2\mu_1\taumax}\|\mathbf{h}\|_{X_{\mu_1}}^2$.
  \item \emph{External-force and ODE two-weight remainder $\|\mathbf{e}^{\ext}\|_{X_{\mu_2}} = O(\|\mathbf{h}\|_{X_{\mu_1}}^2 + |\delta\theta|^2)$:} The second-order frame remainders $E_W := W - I_4 - \delta W$ and $E_\zeta := \Delta\zeta - \delta\zeta$ solve $\dot E_W = E_W A(\bv{\alpha}) - A(\bv{\alpha})E_W + (W - I_4)A(\mathbf{h})$ and $\dot E_\zeta = -A(\bv{\alpha})E_\zeta + E_W\mathbf{e}_0$ with $O(|\delta\theta|^2)$ terminal data at $\tau = 0$ (zero when $\delta\theta = 0$). Since $\|(W - I_4)A(\mathbf{h})\|_2 \le C_0(\|\mathbf{h}\|_{X_{\mu_1}} + |\delta\theta|)^2\ee^{-2\mu_1\tau}$ and $\lambda \le \tfrac{1}{2}\mu_1 < 2\mu_1$, backward Gr\"onwall integration gives $\|E_W(\tau)\|_2 + R_\rho^{-1}|E_\zeta(\tau)| \le C'(\|\mathbf{h}\|_{X_{\mu_1}} + |\delta\theta|)^2\ee^{-2\mu_1\tau}$. Combining this with the global $C^2$ rest-frame bounds of $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$ (Definition~\ref{def:collar}) on the core region and global boundedness on the tail region yields $\|\mathbf{e}^{\ext}\|_{X_{\mu_2}} \le C''(\|\mathbf{h}\|_{X_{\mu_1}} + |\delta\theta|)^2$.
\end{enumerate}

For a smooth local exponential curve $\theta_h := (z_0 + h\delta z,\, \Lambda_0\exp(h\delta\Omega))$ on $\R^{1,3}\times SO^+(1,3)$ tangent to $\delta\theta$ ($|h| \le h_0$), substituting $\mathbf{h} := \bv{\alpha}^*(\theta_h) - \bv{\alpha}^*(\theta_0)$ (obeying $\|\mathbf{h}\|_{X_{\mu_1}} \le C|h|$ by~\eqref{eq:Delta_alpha_mu1}) into the two-weight Fr\'echet expansion for $\mathbf{q}_h := h^{-1}\mathbf{h}$ yields
\[
  \bigl(I - A_{\theta_0}[\bv{\alpha}^*(\theta_0)]\bigr)\mathbf{q}_h = B_{\theta_0}[\bv{\alpha}^*(\theta_0)]\cdot\delta\theta + \mathbf{r}_h,
  \qquad \|\mathbf{r}_h\|_{X_{\mu_2}} \le C|h| \to 0.
\]
Inverting $(I - A_{\theta_0}[\bv{\alpha}^*(\theta_0)])$ in $X_{\mu_2}$ proves $\mathbf{q}_h \to \mathbf{v}(\theta_0) := (I - A_{\theta_0}[\bv{\alpha}^*(\theta_0)])^{-1} B_{\theta_0}[\bv{\alpha}^*(\theta_0)]\cdot\delta\theta$ in $X_{\mu_2}$ (and hence at $\tau = 0$). Because $B_{\theta_0}[\bv{\alpha}^*(\theta_0)]\cdot\delta\theta \in X_{\mu_1}$ and $(I - A_{\theta_0}[\bv{\alpha}^*(\theta_0)])^{-1}$ is bounded with norm $\le 2$ on $X_{\mu_1}$, $\mathbf{v}(\theta_0) \in X_{\mu_1}$ uniformly with rest-frame derivative bounds $|\nabla_u\mathcal{A}_{\mathrm{slow}}(\theta_0)| \le C_A\frac{\eta}{R_\rho}$, $|\nabla_e\mathcal{A}_{\mathrm{slow}}(\theta_0)| \le |\mathcal{A}_{\mathrm{slow}}(\theta_0)| \le M\frac{\eta}{R_\rho}$ (from differentiating the $SO(3)$-equivariance $\mathcal{A}_{\mathrm{slow}}(z_0,u_0,Oe_0) = O\mathcal{A}_{\mathrm{slow}}(z_0,u_0,e_0)$ at $O = I_3$, combining with $\nabla_u$ into $|\nabla_\Lambda\mathcal{A}_{\mathrm{slow}}(\theta_0)| \le C_A\frac{\eta}{R_\rho}$), and $|\nabla_{\mathrm{rest}}\mathcal{A}_{\mathrm{slow}}(\theta_0)| \le C_A\frac{\eta^2}{R_\rho^2}$. Finally, writing $|\theta_1 - \theta_0| := \Delta_\Lambda + \Delta_z$ and comparing $\mathbf{v}(\theta_1)$ and $\mathbf{v}(\theta_0)$ via $\bigl(I - A_{\theta_1}[\bv{\alpha}^*(\theta_1)]\bigr)(\mathbf{v}(\theta_1) - \mathbf{v}(\theta_0)) = \allowbreak \bigl(A_{\theta_1}[\bv{\alpha}^*(\theta_1)] - A_{\theta_0}[\bv{\alpha}^*(\theta_0)]\bigr)\mathbf{v}(\theta_0) + \allowbreak \bigl(B_{\theta_1}[\bv{\alpha}^*(\theta_1)] - B_{\theta_0}[\bv{\alpha}^*(\theta_0)]\bigr)\cdot\delta\theta$ in $X_{\mu_2}$---splitting into tail ($\ee^{\mu_1\tau} < C_1|\theta_1-\theta_0|$ with $C_1 := 2C$ from $d_{\mathrm{sc}}(\tau) \le C|\theta_1-\theta_0|\ee^{-\mu_1\tau}$, giving $O(|\theta_1-\theta_0|)$ by uniform $X_{\mu_1}$-boundedness) and core ($\ee^{\mu_1\tau} \ge C_1|\theta_1-\theta_0|$, where $d_{\mathrm{sc}}(\tau) \le \tfrac{1}{2}$ holds uniformly,~\eqref{eq:DN_bound} bounds $|(D_{\bv{\alpha}}\Ntrans[\bv{\alpha}^*(\theta_1)] - D_{\bv{\alpha}}\Ntrans[\bv{\alpha}^*(\theta_0)])\cdot\mathbf{v}(\theta_0)| \le C_N(\rho_0) R_\rho\|\bv{\alpha}^*(\theta_1)-\bv{\alpha}^*(\theta_0)\|_{[\tau-\taumax,\tau]}\|\mathbf{v}(\theta_0)\|_{[\tau-\taumax,\tau]} \le C|\theta_1-\theta_0|\ee^{-2\mu_1\tau}$ directly without any $\dot{\bv{\alpha}}$ dependence, and global rest-frame $C^2$ bounds of $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$ bound the external-force terms similarly)---gives $\|\mathbf{v}(\theta_1) - \mathbf{v}(\theta_0)\|_{X_{\mu_2}} \le C|\theta_1 - \theta_0| \to 0$. Evaluating at $\tau = 0$ proves that $\theta_0 \mapsto D_\theta\mathcal{A}_{\mathrm{slow}}(\theta_0)$ is continuous (in fact locally Lipschitz), so $\mathcal{A}_{\mathrm{slow}}$ and $\mathcal{M}_\eta$ are $C^1$.

\paragraph{Step 3.4 (Proof of Part (b): Worldtube achronality, early-slice causal decomposition, history-drift estimate, and unified $C^1$ continuity bootstrap).}
We first establish the causal decomposition on $J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})}) \cap \{t \ge t_0\}$ for every $T_{\mathrm{exit}} \in (0,\infty]$ without ever referencing any trajectory extension beyond $T_{\mathrm{exit}}$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Strict achronality of the caustic-free worldtube foliation:} Suppose $X = x(\tau,\bv{\xi})$ and $Y = x(\tau',\bv{\xi}')$ lie in $\mathcal{W}_{(-\infty,T_{\mathrm{exit}})}$ with $\tau < \tau'$ (note $X \neq Y$ by Step~1.2 global injectivity) and $X - Y \neq 0$ future-directed causal ($(X-Y)^2 \ge 0$, $X^0 - Y^0 \ge 0$). Set $f(s) := (X - z(s))_\mu u^\mu(s)$ on $[\tau,\tau']$. Then $f(\tau) = 0$, $f'(\tau) = -g(\tau,\bv{\xi}) < 0$, and $f(\tau') = (X - Y)_\mu u^\mu(\tau') > 0$ (since $\xi'(\tau') \perp u(\tau')$ and $u(\tau')$ is future-directed timelike). At the first zero $s_* := \inf\{s \in (\tau,\tau'] : f(s) = 0\} \in (\tau,\tau')$, we have $f < 0$ on $(\tau,s_*)$, so $f'(s_*) \ge 0$, whereas $\frac{\dd}{\dd s}[-(X - z(s))^2] = 2f(s) < 0$ on $(\tau,s_*)$ implies $0 \le -(X - z(s_*))^2 < -(X - z(\tau))^2 = |\bv{\xi}|^2 \le R_\rho^2$ (since $X - z(s_*) \perp u(s_*)$ is spacelike or zero), forcing $f'(s_*) = -1 + (X - z(s_*))_\mu a^\mu(s_*) < 0$ by $|\bv{\alpha}(s_*)|R_\rho < 1$, a contradiction. Thus no point of $\mathcal{W}_{(\tau,T_{\mathrm{exit}})}$ lies in $J^-(\mathcal{W}_{(-\infty,\tau]})$.
  \item \emph{Early flat Cauchy slice $\{t = t_0\}$ and exact causal decomposition:} By completeness $\sum_{a=1}^3(e^0_a(0))^2 = (u^0(0))^2 - 1 = \gamma_0^2 v_0^2$, the minimum lab time on $\Sigma_0 \cap \mathcal{W}$ is $t_0 := \min_{|\bv{\xi}|\le R_\rho} x^0(0,\bv{\xi}) = z^0(0) - \gamma_0 v_0 R_\rho$ (attained at a rear boundary point $X_* = x(0,\bv{\xi}_*)$). Because $\partial_\tau x^0(\tau,\bv{\xi}) = g(\tau,\bv{\xi})u^0(\tau) > 0$ on $(-\infty, T_{\mathrm{exit}})$, we have $\mathcal{W}_{(0,T_{\mathrm{exit}})} \subset \{t > t_0\}$ and $\mathcal{W}_{[0,T_{\mathrm{exit}})} \subset \{t \ge t_0\}$. Conversely, choosing $\delta_*$ small enough that $M\eta_0 + \delta_* \le \tfrac{1}{5}$ ensures $|\bv{\alpha}_{\mathrm{init}}|R_\rho \le \tfrac{1}{5}$ on $[-\taumax, 0]$, so Step~1.7 guarantees that every past light-cone root $s_*$ from $X_*$ to $\bv{\xi}' \in \overline{B_{R_\rho}}$ satisfies $s_* \le 5(\ln 2)R_\rho < \taumax = \tfrac{7}{2}R_\rho$; thus every point $x(-\taumax,\bv{\xi}')$ lies strictly inside the open past light cone $I^-(X_*)$, giving $x^0(-\taumax,\bv{\xi}') < X_*^0 = t_0$ and hence $\mathcal{W}_{(-\infty,-\taumax]} \subset \{t < t_0\}$. Extending $(z,u,e)$ smoothly prior to $-\taumax$ with $|\bv{\alpha}|R_\rho \le \tfrac{1}{5}$ (tapering to inertial motion as $\tau' \to -\infty$) therefore yields a globally caustic-free, asymptotically inertial worldtube on $(-\infty, T_{\mathrm{exit}})$ whose retarded field $F^{\mu\nu}_{\ret}[z,e]$ is uniquely defined on $\{t = t_0\}$ (using only $\tau' \le 0$) and on $J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})}) \cap \{t \ge t_0\}$ (using only $\tau' < T_{\mathrm{exit}}$). For any fixed $T \in (0, T_{\mathrm{exit}})$ and $\tau_b \in (T, T_{\mathrm{exit}})$, the causal slice $D_T := J^-(\mathcal{W}_{[0,T]}) \cap \{t \ge t_0\}$ is compact; extending $(z,u,e)$ smoothly to caustic-free inertial motion for $\tau' > \tau_b$ yields a globally conserved, asymptotically inertial worldtube $\tilde{\mathcal{W}}$ on $\R$ with $\tilde{\mathcal{W}}_{[\tau_b,\infty)} \cap D_T = \emptyset$ by strict achronality~(a). Hence $\tilde F^{\mu\nu}_{\ret}$ solves $\partial_\mu\tilde F^{\mu\nu}_{\ret} = J^\nu$ on an open neighborhood of $D_T$ by Step~1.5 and equals $F^{\mu\nu}_{\ret}[z,e]$ identically on $D_T$ (and on $\{t = t_0\}$). By domain-of-dependence uniqueness for vacuum Maxwell on $D_T$, $F^{\mu\nu} = F^{\mu\nu}_{\ret}[z,e] + F^{\mu\nu}_{\free}$ holds on $D_T$ for every $T \in (0,T_{\mathrm{exit}})$, hence on all of $J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})}) \cap \{t \ge t_0\}$ (with Cauchy data $(\delta\mathbf{E}_0,\delta\mathbf{B}_0)$ on $\{t = t_0\}$ agreeing with $(\mathbf{E}-\mathbf{E}_{\ret}[z,e],\mathbf{B}-\mathbf{B}_{\ret}[z,e])$ on $\{t = t_0\} \cap J^-(\mathcal{W}_{[0,T_{\mathrm{exit}})})$). On any bootstrap interval $[0,T] \subset [0,T_{\mathrm{exit}})$ where $|\bv{\alpha}|R_\rho \le \tfrac{1}{5}$, Theorem~\ref{thm:covariant_reduction}(b) gives the exact finite-lag representation~\eqref{eq:rf_functional} on $\mathcal{W}_{[0,T]}$ with zero dependence on the extension prior to $-\taumax$.
\end{enumerate}

On $[0, T_{\mathrm{exit}})$, $(z(\tau),u(\tau)) \in \mathcal{U}_\eta$ implies $\mathbf{F}^{\ext}_{\rf} = \mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$. Write $\theta(\tau) := (z(\tau),u(\tau),e(\tau))$, let $\tilde{\bv{\alpha}}_\tau(r) := \bv{\alpha}^*_{\theta(\tau)}(r - \tau)$ ($r \le \tau$) denote the unique backward slow-manifold history passing through $\theta(\tau)$ with orbit $\tilde\theta_\tau(r) = \Phi_{r-\tau}^{\mathrm{slow}}(\theta(\tau))$, and define the deviation $\mathbf{w}(\tau) := \bv{\alpha}(\tau) - \mathcal{A}_{\mathrm{slow}}(\theta(\tau))$ and the history-drift discrepancy
\[
  \mathbf{d}_\tau(s) := \mathcal{A}_{\mathrm{slow}}\bigl(\theta(\tau - s)\bigr) - \tilde{\bv{\alpha}}_\tau(\tau - s)
  = \mathcal{A}_{\mathrm{slow}}\bigl(\theta(\tau - s)\bigr) - \mathcal{A}_{\mathrm{slow}}\bigl(\tilde\theta_\tau(\tau - s)\bigr)
  \qquad (s \in [0,\taumax]),
\]
where the second equality uses flow invariance of $\mathcal{M}_\eta$ (Step~3.3). Since $\bv{\alpha}(\tau-s) - \tilde{\bv{\alpha}}_\tau(\tau-s) = \mathbf{w}(\tau-s) + \mathbf{d}_\tau(s)$, subtracting the slow-manifold equation for $\tilde{\bv{\alpha}}_\tau$ at time $\tau$ from the perturbed equation for $\bv{\alpha}$ yields, for $\tau \in (0, T_{\mathrm{exit}})$,
\begin{equation}\label{eq:w_dev}
  \Ltrans[\mathbf{w}\mathbf{1}_{[0,\infty)}](\tau)
  = \mathbf{h}_{\mathrm{init}}(\tau) + \mathbf{H}_{\mathrm{drift}}(\tau) + \mathbf{F}^{\free}_{\rf}(\tau) + \Delta\mathbf{N}(\tau) + \Delta\mathbf{F}^{\ext}(\tau),
\end{equation}
where $\mathbf{h}_{\mathrm{init}}(\tau) := -\int_\tau^{2R_\rho}\Ktrans(s)\mathbf{w}(\tau-s)\,\dd s$ (supported in $[0,2R_\rho]$; by the bounded-lag Gr\"onwall comparison between $\theta(r)$ and $\tilde\theta_0(r)$ on $[-\taumax,0]$, the initial proximity hypothesis $\|\bv{\alpha}_{\mathrm{init}} - \bv{\alpha}^*_{\theta_0}\|_{[-\taumax,0]} + R_\rho\|\dot{\bv{\alpha}}_{\mathrm{init}} - \dot{\bv{\alpha}}^*_{\theta_0}\|_{[-\taumax,0]} \le \delta_1/R_\rho$ implies $\|\mathbf{w}\|_{[-\taumax,0]} + R_\rho\|\dot{\mathbf{w}}\|_{[-\taumax,0]} \le (1 + C\eta)\delta_1/R_\rho$, controlling $\mathbf{h}_{\mathrm{init}}$ and $\dot{\mathbf{h}}_{\mathrm{init}}$ directly), $\mathbf{H}_{\mathrm{drift}}(\tau) := -\int_0^{2R_\rho}\Ktrans(s)\mathbf{d}_\tau(s)\,\dd s$, and
\[
  \Delta\mathbf{N}(\tau) := \Ntrans[\bv{\alpha}](\tau) - \Ntrans[\tilde{\bv{\alpha}}_\tau](\tau),
  \qquad
  \Delta\mathbf{F}^{\ext}(\tau) := \mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\bigl(\theta(\tau),\bv{\alpha}(\tau)\bigr) - \mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\bigl(\theta(\tau),\tilde{\bv{\alpha}}_\tau(\tau)\bigr).
\]

We estimate each forcing term and its $\tau$-derivative on any bootstrap interval $[0,T] \subset [0,T_{\mathrm{exit}})$ where $|\mathbf{w}| + R_\rho|\dot{\mathbf{w}}| \le \delta_b/R_\rho$ (with $\delta_b \ll 1$ keeping $|\bv{\alpha}(\tau)|R_\rho \le M\eta + \delta_b \le \tfrac{1}{5}$):
\begin{enumerate}[label=(\roman*)]
  \item \emph{History drift $\mathbf{d}_\tau$ and $\frac{\dd}{\dd\tau}\mathbf{d}_\tau$:} Comparing the frames $\theta(\tau-s)$ and $\tilde\theta_\tau(\tau-s)$ backwards from $s=0$ (where they agree) via the relative-frame ODE of Step~3.1 over the bounded lag $s \in [0,\taumax]$ ($\taumax = \frac{7}{2}R_\rho$), Gr\"onwall's inequality bounds the full frame and position separation (including Thomas precession) by $\|W_\tau(s) - I_4\|_2 + R_\rho^{-1}|\Delta\zeta_\tau(s)| \le C_0 R_\rho\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$. Applying~\eqref{eq:Delta_alpha_mu1} at $\tau = 0$ (equivalently, using $|\nabla_\Lambda\mathcal{A}_{\mathrm{slow}}| \le C_A\frac{\eta}{R_\rho}$, combining $|\nabla_u\mathcal{A}_{\mathrm{slow}}|$ and the $SO(3)$-equivariance bound $|\nabla_e\mathcal{A}_{\mathrm{slow}}| \le M\frac{\eta}{R_\rho}$, together with $|\nabla_{\mathrm{rest}}\mathcal{A}_{\mathrm{slow}}| \le C_A\frac{\eta^2}{R_\rho^2}$) yields $|\mathbf{d}_\tau(s)| \le C_{\mathrm{drift}}\eta\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$ and $|\mathbf{H}_{\mathrm{drift}}(\tau)| \le \frac{4}{3}\Ues C_{\mathrm{drift}}\eta\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$. Differentiating $\mathbf{d}_\tau(s)$ in $\tau$ at fixed $s$ and using the flow identity $D\Phi_{-s}^{\mathrm{slow}}(\theta)\cdot V_{\mathrm{slow}}(\theta) = V_{\mathrm{slow}}(\Phi_{-s}^{\mathrm{slow}}(\theta))$ together with $D\mathcal{A}_{\mathrm{slow}}(\theta)\cdot V_{\mathrm{slow}}(\theta) = \dot{\bv{\alpha}}^*_\theta(0)$ yields
  \[
    \begin{aligned}
      \frac{\dd}{\dd\tau}\mathbf{d}_\tau(s)
      &= \bigl[\dot{\bv{\alpha}}^*_{\theta(\tau-s)}(0) - \dot{\bv{\alpha}}^*_{\tilde\theta_\tau(\tau-s)}(0)\bigr]
      + \nabla_u\mathcal{A}_{\mathrm{slow}}(\theta(\tau-s))\cdot\mathbf{w}(\tau-s) \\
      &\quad - D\mathcal{A}_{\mathrm{slow}}(\tilde\theta_\tau(\tau-s))\cdot\bigl(D\Phi_{-s}^{\mathrm{slow}}(\theta(\tau))\cdot\delta V(\mathbf{w}(\tau))\bigr).
    \end{aligned}
  \]
  To bound the first bracket directly in $X_{\mu_1}$ (without invoking same-weight Fr\'echet differentiability), fix any two frames $\theta_1,\theta_2$ with full separations $\Delta_\Lambda := \|\Lambda_1^{-1}\Lambda_2 - I_4\|_2$ and $\Delta_z := R_\rho^{-1}|\Lambda_1^{-1}(z_2-z_1)|$, and set $\bv{\alpha}_j := \bv{\alpha}^*_{\theta_j} \in \mathcal{B}_{M,L_1,L_2}$ and $\mathbf{y} := \dot{\bv{\alpha}}_2 - \dot{\bv{\alpha}}_1 \in X_{\mu_1}$. Differentiating $\Ltrans[\bv{\alpha}_j] = \mathbf{F}^{\ext,\mathrm{cut}}_{\rf}[\bv{\alpha}_j] + \Ntrans[\bv{\alpha}_j]$ in $\tau$ and subtracting gives
  \[
    \Ltrans[\mathbf{y}] = \Delta\!\left(\frac{\dd}{\dd\tau}\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}\right)
    + D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_2]\cdot\mathbf{y}
    + \bigl(D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_2] - D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_1]\bigr)\cdot\dot{\bv{\alpha}}_1.
  \]
  By~\eqref{eq:Delta_alpha_mu1} and the Step~3.1 Gr\"onwall estimate (with $\lambda \le \tfrac{1}{2}\mu_1$), the dimensionless scaled separation $d_{\mathrm{sc}}(\tau) := \|W(\tau)-I_4\|_2 + \frac{\eta}{R_\rho}|\Delta\zeta(\tau)|$ between the two slow-manifold orbits obeys $d_{\mathrm{sc}}(\tau) \le C(\Delta_\Lambda + \eta\Delta_z)\ee^{-\mu_1\tau}$ for all $\tau \le 0$. Splitting into the core region $d_{\mathrm{sc}}(\tau) \le \tfrac{1}{2}$---where boost/rotation changes in $\Lambda(\tau)$ contribute $O(\frac{\mobs\eta^2}{R_\rho^2}\|W(\tau)-I_4\|_2)$, spatial shifts contribute $O(\frac{\mobs\eta^3}{R_\rho^3}|\Delta\zeta(\tau)|)$, $\bv{\alpha}_2 - \bv{\alpha}_1$ contributes $O(\frac{\mobs\eta}{R_\rho}|\bv{\alpha}_2-\bv{\alpha}_1|)$, and the $O(\eta)$ part of $\chi_{\ext}\int\rho_0(\mathbf{y}\cdot\bv{\xi})\mathbf{E}^{\ext}_{\rf}$ vanishes by spherical symmetry leaving $O(\mobs\eta^2)|\mathbf{y}(\tau)|$---and the tail region $d_{\mathrm{sc}}(\tau) > \tfrac{1}{2}$---where $\ee^{\mu_1\tau} \le 2C(\Delta_\Lambda + \eta\Delta_z)$ times the global uniform bound $2|\frac{\dd}{\dd\tau}\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}| \le C'\frac{\mobs\eta^2}{R_\rho^2}$ directly supplies $C''\mobs(\frac{\eta^2}{R_\rho^2}\Delta_\Lambda + \frac{\eta^3}{R_\rho^2}\Delta_z)$---bounds the external-force derivative difference in $X_{\mu_1}$ by $C\mobs(\frac{\eta^2}{R_\rho^2}\Delta_\Lambda + \frac{\eta^3}{R_\rho^2}\Delta_z) + O(\mobs\eta^2)\|\mathbf{y}\|_{X_{\mu_1}}$. For the self-force terms,~\eqref{eq:DN_bound} bounds $\|D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_2]\cdot\mathbf{y}\|_{X_{\mu_1}} \le C_N M\eta\ee^{\mu_1\taumax}\|\mathbf{y}\|_{X_{\mu_1}}$ and $\|(D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_2] - D_{\bv{\alpha}}\Ntrans[\bv{\alpha}_1])\cdot\dot{\bv{\alpha}}_1\|_{X_{\mu_1}} \le C_N R_\rho\ee^{\mu_1\taumax}\|\dot{\bv{\alpha}}_1\|_\infty\|\bv{\alpha}_2-\bv{\alpha}_1\|_{X_{\mu_1}} \le C_N L_1\frac{\eta^2}{R_\rho}\ee^{\mu_1\taumax}\|\bv{\alpha}_2-\bv{\alpha}_1\|_{X_{\mu_1}}$ directly (with zero $\mathbf{y}$ factor in the second term). Inverting $\Ltrans$ on $X_{\mu_1}$ and absorbing $O(\eta)\|\mathbf{y}\|_{X_{\mu_1}}$ for $\eta \le \eta_0$ yields $|\dot{\bv{\alpha}}^*_{\theta_2}(0) - \dot{\bv{\alpha}}^*_{\theta_1}(0)| \le C_{\mathrm{dot}}(\frac{\eta^2}{R_\rho^2}\Delta_\Lambda + \frac{\eta^3}{R_\rho^2}\Delta_z)$, bounding the first bracket by $C'_{\mathrm{drift}}\frac{\eta^2}{R_\rho}\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$. Using $|\nabla_\Lambda\mathcal{A}_{\mathrm{slow}}| \le C_A\frac{\eta}{R_\rho}$ and $|\nabla_{\mathrm{rest}}\mathcal{A}_{\mathrm{slow}}| \le C_A\frac{\eta^2}{R_\rho^2}$ (including any $SO(3)$ rotation generated by $D\Phi_{-s}^{\mathrm{slow}}$) bounds the second and third terms by $C''_{\mathrm{drift}}\frac{\eta}{R_\rho}\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$, giving $R_\rho|\frac{\dd}{\dd\tau}\mathbf{H}_{\mathrm{drift}}(\tau)| \le C_H\Ues\eta\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$.
  \item \emph{$\Delta\mathbf{N}$, $\Delta\mathbf{F}^{\ext}$, and their $\tau$-derivatives:} Since $|\bv{\alpha} - \tilde{\bv{\alpha}}_\tau| \le (1+C_{\mathrm{drift}}\eta)\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$,~\eqref{eq:N_lip} gives $|\Delta\mathbf{N}(\tau)| \le C_{\mathrm{dev}}\Ues(\eta + \delta_b)\|\mathbf{w}\|_{[\tau-\taumax,\tau]}$, while the $g$-factor quadrupole dependence gives $|\Delta\mathbf{F}^{\ext}(\tau)| + R_\rho|\frac{\dd}{\dd\tau}\Delta\mathbf{F}^{\ext}(\tau)| \le C_q\mobs\eta^2(\|\mathbf{w}\| + R_\rho\|\dot{\mathbf{w}}\|)_{[\tau-\taumax,\tau]}$. For $\frac{\dd}{\dd\tau}\Delta\mathbf{N}$, writing $\partial_\tau(\tilde{\bv{\alpha}}_\tau(\tau-s)) = \dot{\bv{\alpha}}(\tau-s) - \dot{\mathbf{w}}(\tau-s) - \frac{\dd}{\dd\tau}\mathbf{d}_\tau(s)$ gives
  \[
    \frac{\dd}{\dd\tau}\Delta\mathbf{N}(\tau) = D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\cdot\bigl(\dot{\mathbf{w}} + \tfrac{\dd}{\dd\tau}\mathbf{d}_\tau\bigr)
    + \bigl(D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau) - D_{\bv{\alpha}}\Ntrans[\tilde{\bv{\alpha}}_\tau](\tau)\bigr)\cdot\partial_\tau\tilde{\bv{\alpha}}_\tau.
  \]
  Because $\|\partial_\tau\tilde{\bv{\alpha}}_\tau\|_\infty \le C(\eta^2/R_\rho^2 + \frac{\eta}{R_\rho}|\mathbf{w}|)$,~\eqref{eq:DN_bound} directly controls both terms using only $(\|\mathbf{w}\|, \|\dot{\mathbf{w}}\|)$ (no $\ddot{\mathbf{w}}$ and no $\dot{\mathbf{w}}$ in the second term), yielding $R_\rho|\frac{\dd}{\dd\tau}\Delta\mathbf{N}(\tau)| \le C'_{\mathrm{dev}}\Ues(\eta + \delta_b)(\|\mathbf{w}\| + R_\rho\|\dot{\mathbf{w}}\|)_{[\tau-\taumax,\tau]}$.
\end{enumerate}

By $C^1$-compatible splicing across $\tau = 0$ ($\bv{\alpha} \in C^{1,1}([-\taumax, T_{\mathrm{exit}});\R^3)$, so $\mathbf{w}(0^+) = \mathbf{w}(0^-)$ and $\dot{\mathbf{w}}(0^+) = \dot{\mathbf{w}}(0^-)$), $\bv{\alpha}|_{[\tau-\taumax,\tau]} \in C^{1,1}$ for every $\tau \in [0, T_{\mathrm{exit}})$ (justifying~\eqref{eq:DN_bound} verbatim) and differentiating~\eqref{eq:w_dev} for $\tau \in (0, T_{\mathrm{exit}})$ produces $+\mathbf{1}_{[0,2R_\rho]}(\tau)\Ktrans(\tau)\mathbf{w}(0)$ on both sides (from $\frac{\dd}{\dd\tau}\Ltrans[\mathbf{w}\mathbf{1}_{[0,\infty)}]$ and $\frac{\dd}{\dd\tau}\mathbf{h}_{\mathrm{init}}$), which cancels identically and leaves
\[
  \Ltrans[\dot{\mathbf{w}}\mathbf{1}_{[0,\infty)}](\tau)
  = -\int_\tau^{2R_\rho}\Ktrans(s)\dot{\mathbf{w}}(\tau-s)\,\dd s
  + \frac{\dd}{\dd\tau}\bigl(\mathbf{H}_{\mathrm{drift}} + \mathbf{F}^{\free}_{\rf} + \Delta\mathbf{N} + \Delta\mathbf{F}^{\ext}\bigr)(\tau).
\]
To avoid division by zero whenever $M(\tau)$ vanishes on all or part of $[0,T_{\mathrm{exit}})$ (including both $\delta_1 = \delta_2 = 0$ and $\delta_1 = 0, \delta_2 > 0$ with delayed free forcing arriving only after an initial quiet interval), introduce for any $\epsilon \in (0, \delta_*)$ the strictly positive regularized envelope
\[
  M_\epsilon(\tau) := M(\tau) + \frac{\epsilon}{R_\rho}\ee^{-\mu\tau} > 0 \qquad (\tau \ge 0).
\]
Crucially, $M_\epsilon$ satisfies the exact same sub-multiplicative delay inequality $M_\epsilon(\tau - r) \le \ee^{\mu r} M_\epsilon(\tau)$ for all $0 \le r \le \tau$, as well as $|\mathbf{F}^{\free}_{\rf}(\tau)| + R_\rho|\frac{\dd}{\dd\tau}\mathbf{F}^{\free}_{\rf}(\tau)| \le \mobs M_\epsilon(\tau)$, $\frac{\delta_1}{R_\rho}\ee^{-\mu\tau} \le M_\epsilon(\tau)$, and $M_\epsilon(\tau) \le (\delta_1 + \epsilon + \delta_2)/R_\rho$ uniformly. Note that the causal convolution formula $(\mHF^{-1}\delta + \Rtrans)*$ of Theorem~\ref{thm:dec_spectral}(d) acts identically on locally bounded piecewise-continuous functions supported on $[0,\infty)$ (such as $\mathbf{w}\mathbf{1}_{[0,\infty)}$ and $\dot{\mathbf{w}}\mathbf{1}_{[0,\infty)}$) with the exact same weighted $L^\infty$ bound $C_{\mathrm{inv}}(\mu)$. Applying the causal inverse $\Ltrans^{-1}$ to both the $\mathbf{w}$ and $R_\rho\dot{\mathbf{w}}$ equations and dividing by $M_\epsilon(\tau)$ yields, in the weighted norm $\|\mathbf{w}\|_{M_\epsilon,1,T} := \sup_{\tau \in [0,T]}\frac{|\mathbf{w}(\tau)| + R_\rho|\dot{\mathbf{w}}(\tau)|}{M_\epsilon(\tau)}$,
\[
  \|\mathbf{w}\|_{M_\epsilon,1,T} \le C_0 + C_{\mathrm{inv}}(\mu) C''_{\mathrm{dev}}\mobs(\eta_0 + \delta_b)\ee^{\mu\taumax}\,\|\mathbf{w}\|_{M_\epsilon,1,T},
\]
with $C_0$ strictly independent of $\epsilon$. Choosing $\eta_0$ and $\delta_*$ small enough that $\delta_b := 4 C_0(\delta_1 + \epsilon + \delta_2) \le 12 C_0\delta_*$ keeps the coefficient on the right $\le \tfrac{1}{2}$ closes the continuity bootstrap uniformly in $\epsilon \in (0,\delta_*)$ with $|\mathbf{w}(\tau)| + R_\rho|\dot{\mathbf{w}}(\tau)| \le 2 C_0 M_\epsilon(\tau)$ for all $\tau \in [0, T_{\mathrm{exit}})$ and maintains $|\bv{\alpha}(\tau)| R_\rho \le \tfrac{1}{5}$ throughout $[0, T_{\mathrm{exit}})$. Letting $\epsilon \downarrow 0$ yields~\eqref{eq:exp_attract} unconditionally across all $\delta_1, \delta_2 \in [0,\delta_*]$.

Finally, under condition~(i) ($F^{\free}_{\rf} \equiv 0$ for $\tau > \tau_{\mathrm{trans}}$), $M(\tau) \le (\delta_1 + \delta_2\ee^{\mu\tau_{\mathrm{trans}}})R_\rho^{-1}\ee^{-\mu\tau}$ directly. Setting $P_0^\mu := (t_0, \mathbf{z}_0)$ on the flat Cauchy slice $\{t = t_0\}$, we have $t_{\mathrm{K}}(\tau,\bv{\xi}) := x^0(\tau,\bv{\xi}) - t_0 \ge 0$ everywhere on $\mathcal{W}_{[0,T_{\mathrm{exit}})}$ and $z^0(0) - t_0 = \gamma_0 v_0 R_\rho \ge 0$. Whenever $\sup_{\tau \in [0,T_{\mathrm{exit}})}|\mathbf{v}(\tau)| \le v_{\max} < 1$, for every future null covector $n_\mu = (1,-\hat{\mathbf{n}})$ ($\hat{\mathbf{n}} \in S^2$) we have $n_\mu u^\mu \ge \sqrt{\frac{1-v_{\max}}{1+v_{\max}}}$ and, by completeness $0 = n_\mu n^\mu = (n_\mu u^\mu)^2 - \sum_{a=1}^3(n_\mu e^\mu_a)^2$, $|n_\mu\xi^\mu(\tau)| \le |\bv{\xi}|(n_\mu u^\mu(\tau)) \le \sqrt{\frac{1+v_{\max}}{1-v_{\max}}}\,R_\rho$ for all $|\bv{\xi}| \le R_\rho$. Thus
\[
  n_\mu\bigl(x^\mu(\tau,\bv{\xi}) - P_0^\mu\bigr) = \gamma_0 v_0 R_\rho + \int_0^\tau n_\mu u^\mu(s)\,\dd s + n_\mu\xi^\mu(\tau) > R_{\mathrm{rad}}
\]
across the entire worldtube for all
\[
  \tau > \tau_{\mathrm{trans}} := \sqrt{\frac{1+v_{\max}}{1-v_{\max}}}\,R_{\mathrm{rad}} + \frac{1+v_{\max}}{1-v_{\max}}\,R_\rho,
\]
so forward 3+1D Kirchhoff's formula~\cite{Evans2010,Spohn2004} from $\{t = t_0\}$ guarantees $F^{\mu\nu}_{\free} \equiv 0$ on the worldtube for $\tau > \tau_{\mathrm{trans}}$ for compactly supported data in $B_{R_{\mathrm{rad}}}(\mathbf{z}_0) \subset \{t = t_0\}$. Likewise, for $\mathbf{z}_0$-centered $H^2_\sigma(\R^3;\mathbf{z}_0)$ data on $\{t = t_0\}$ ($\sigma > 1$) under $\sup_{[0,T_{\mathrm{exit}})}|\mathbf{v}(\tau)| \le v_{\max} < 1$, substituting the rest-frame vacuum Maxwell equation $u^\lambda\partial_\lambda\mathbf{E}^{\free}_{\rf} = \nabla_{\bv{\xi}}\times\mathbf{B}^{\free}_{\rf}$ into $\frac{\dd}{\dd\tau}\mathbf{F}^{\free}_{\rf}$ and integrating $\nabla_{\bv{\xi}}$ by parts onto $g^2\rho_0 \in C_c^2(B_{R_\rho})$ expresses both $\mathbf{F}^{\free}_{\rf}$ and $\frac{\dd}{\dd\tau}\mathbf{F}^{\free}_{\rf}$ solely via zeroth-order values of $F^{\free}$ over $B_{R_\rho}$ (avoiding any third derivative of $(\delta\mathbf{E}_0,\delta\mathbf{B}_0)$). For small $\tau \le 2\frac{1+v_{\max}}{1-v_{\max}}R_\rho$ (including $t_{\mathrm{K}} \to 0^+$), $H^2(\R^3)$ energy conservation and Sobolev embedding $H^2(\R^3) \hookrightarrow L^\infty(\R^3)$ bound $|\mathbf{F}^{\free}_{\rf}(\tau)| + R_\rho|\frac{\dd}{\dd\tau}\mathbf{F}^{\free}_{\rf}(\tau)| \le C(v_{\max})\frac{\mobs\tilde\delta_2}{R_\rho}$ directly; for $\tau > 2\frac{1+v_{\max}}{1-v_{\max}}R_\rho$, every exterior point $|\mathbf{y} - \mathbf{x}(\tau,\bv{\xi})| \ge t_{\mathrm{K}}$ satisfies $|\mathbf{y} - \mathbf{z}_0| \ge t_{\mathrm{K}} - |\mathbf{x} - \mathbf{z}_0| = \min_{\hat{\mathbf{n}}\in S^2} n_\mu(x - P_0) \ge \tfrac{1}{2}\sqrt{\frac{1-v_{\max}}{1+v_{\max}}}\,\tau$, so applying the 3D sphere trace inequality $\|f\|_{L^2(S_r(\mathbf{x}))}^2 \le 2\int_{|\mathbf{y}-\mathbf{x}|\ge r}|f||\nabla f|\,\dd^3y$ to Kirchhoff's formula yields $|\mathbf{F}^{\free}_{\rf}(\tau)| + R_\rho|\frac{\dd}{\dd\tau}\mathbf{F}^{\free}_{\rf}(\tau)| \le C(v_{\max})\frac{\mobs\tilde\delta_2}{R_\rho}(1 + \tau/R_\rho)^{-\sigma}$ for all $\tau \in [0,T_{\mathrm{exit}})$, implying $\sup_{0\le s\le \tau}\ee^{-\mu(\tau-s)}(1 + s/R_\rho)^{-\sigma} \le C'(\mu R_\rho,\sigma)(1 + \tau/R_\rho)^{-\sigma}$ and proving~(ii). \hfill$\square$

\section{Relativistic Landau--Lifshitz Convergence, Born Law, and Abraham Collapse: Proof of Theorem~\ref{thm:ll_abraham}}
\label{sec:thm4}

\paragraph{Step 4.1 (Proof of Part (a): Exact $O(\eta^3/R_\rho)$ covariant LL residual).}
On $\mathcal{M}_\eta \cap \mathcal{U}_\eta$, Theorem~\ref{thm:center_manifold}(a) gives $\|\bv{\alpha}^*\|_\infty \le M\eta/R_\rho$, $\|\dot{\bv{\alpha}}^*\|_\infty \le L_1\eta^2/R_\rho^2$, and $\Lip(\dot{\bv{\alpha}}^*) \le L_2\eta^3/R_\rho^3$. Expanding $\bv{\alpha}^*(\tau - s) = \bv{\alpha}^*(\tau) - s\dot{\bv{\alpha}}^*(\tau) + \int_0^s (s-r)\ddot{\bv{\alpha}}^*(\tau-r)\,\dd r$ inside $\Ltrans[\bv{\alpha}^*]$ and substituting the exact moments~\eqref{eq:Ktrans_moments},~\eqref{eq:N_cubic}, and~\eqref{eq:Fext_taylor} yields
\begin{equation}\label{eq:ald_rf_res}
  \mobs\,\bv{\alpha}^*(\tau) - \frac{e^2}{6\pi}\dot{\bv{\alpha}}^*(\tau) = e\mathbf{E}_{\ext,\rf}(z(\tau)) + \mathbf{r}_2(\tau),
  \qquad |\mathbf{r}_2(\tau)| \le C_2\frac{\mobs}{R_\rho}\eta^3.
\end{equation}
Differentiating $a^\mu = \sum_a \alpha_a e^\mu_a$ via~\eqref{eq:fw_transport} gives the exact covariant identity
\begin{equation}\label{eq:cov_dot_a}
  \sum_{a=1}^3 \dot\alpha_a e^\mu_a = \dot a^\mu + (a_\nu a^\nu) u^\mu.
\end{equation}
Multiplying~\eqref{eq:ald_rf_res} by $e^\mu_a(\tau)$ produces the covariant ALD equation with $O(\eta^3/R_\rho)$ residual, so writing $a^\mu = a_{\mathrm{Lor}}^\mu + \Delta a^\mu$ with $a_{\mathrm{Lor}}^\mu := \frac{e}{\mobs} F^{\mu\nu}_{\ext}(z(\tau)) u_\nu(\tau)$ (and $\alpha_{\mathrm{Lor},a} := -a_{\mathrm{Lor},\mu} e^\mu_a = \frac{e}{\mobs} E_{\ext,\rf,a}(z(\tau))$) immediately gives $|\Delta a|_{\rf} \le C_3\eta^2/R_\rho$. To bound $\Delta\dot a^\mu := \dot a^\mu - \dot a_{\mathrm{Lor}}^\mu$, differentiate the purely retarded memory equation~\eqref{eq:rf_functional} ($\mathbf{F}^{\free}_{\rf} \equiv \mathbf{0}$) in $\tau$:
\begin{equation}\label{eq:diff_mem_41}
  \mHF\,\dot{\bv{\alpha}}^*(\tau) + \int_0^{2R_\rho} \Ktrans(s)\,\dot{\bv{\alpha}}^*(\tau - s)\,\dd s
  = \frac{\dd}{\dd\tau}\mathbf{F}^{\ext}_{\rf}(\tau) + D_{\bv{\alpha}}\Ntrans[\bv{\alpha}^*](\tau)\cdot\dot{\bv{\alpha}}^*.
\end{equation}
On $\mathcal{M}_\eta \cap \mathcal{U}_\eta$, $|\dot{\bv{\alpha}}^*(\tau - s) - \dot{\bv{\alpha}}^*(\tau)| \le 2R_\rho\Lip(\dot{\bv{\alpha}}^*) \le 2L_2\eta^3/R_\rho^2$ makes the left-hand side of~\eqref{eq:diff_mem_41} equal to $\mobs\dot{\bv{\alpha}}^*(\tau) + O(\frac{\mobs}{R_\rho^2}\eta^3)$,~\eqref{eq:DN_bound} bounds $|D_{\bv{\alpha}}\Ntrans[\bv{\alpha}^*]\cdot\dot{\bv{\alpha}}^*| \le C_N R_\rho\|\bv{\alpha}^*\|_\infty\|\dot{\bv{\alpha}}^*\|_\infty = O(\frac{\Ues}{R_\rho^2}\eta^3)$, and differentiating~\eqref{eq:Fext_taylor} via $Q_0,\dots,Q_3$ gives $\frac{\dd}{\dd\tau}\mathbf{F}^{\ext}_{\rf}(\tau) = \mobs\dot{\bv{\alpha}}_{\mathrm{Lor}}(\tau) + O(\frac{\mobs}{R_\rho^2}\eta^3)$, whence $|\dot{\bv{\alpha}}^*(\tau) - \dot{\bv{\alpha}}_{\mathrm{Lor}}(\tau)| \le C'_4\eta^3/R_\rho^2$. Differentiating $a_{\mathrm{Lor}}^\mu = \sum_a \alpha_{\mathrm{Lor},a} e^\mu_a$ via~\eqref{eq:fw_transport} gives $\dot a_{\mathrm{Lor}}^\mu = \sum_a \dot\alpha_{\mathrm{Lor},a} e^\mu_a - (a_\nu a_{\mathrm{Lor}}^\nu) u^\mu$; subtracting from~\eqref{eq:cov_dot_a} yields
\[
  \Delta\dot a^\mu = \sum_{a=1}^3 (\dot\alpha^*_a - \dot\alpha_{\mathrm{Lor},a})\, e^\mu_a - (a_\nu \Delta a^\nu)\, u^\mu,
\]
so $|\Delta\dot a|_{\rf} \le |\dot{\bv{\alpha}}^* - \dot{\bv{\alpha}}_{\mathrm{Lor}}| + |\bv{\alpha}^*|\,|\Delta a|_{\rf} \le C_4\eta^3/R_\rho^2$. Substituting $a^\mu = a_{\mathrm{Lor}}^\mu + \Delta a^\mu$ once into $\dot a^\mu + (a_\nu a^\nu)u^\mu$ yields~\eqref{eq:ll_intro} with covariant residual $|R_{\LL}(\tau)|_{\rf} \le C_{\LL}(m_0,\rho_0,C_{\mathrm{col}})\frac{\mobs}{R_\rho}\eta^3$. Defining the relative frame difference $(W_{\LL},\Delta\zeta_{\LL})$ as in Step~3.1 and setting $D(\tau) := |\Lambda(\tau)^{-1}(u(\tau) - u_{\LL}(\tau))| + \frac{\eta}{R_\rho}|\Lambda(\tau)^{-1}(z(\tau) - z_{\LL}(\tau))|$, run a continuity bootstrap on $[0, T_{\mathrm{end}}]$ with bootstrap hypothesis $D(\tau) \le \frac{1}{4 C_{\mathrm{col}}}$. Since $(z(\tau),u(\tau)) \in \mathcal{U}_\eta$ gives $\chi_{\ext}(z(\tau),u(\tau)) = 1$, the closed cutoff gradient bounds~(C3) of Definition~\ref{def:collar} ($|\nabla_{\mathrm{rest}}\chi_{\ext}| \le C_{\mathrm{col}}\eta/R_\rho$, $|\nabla_u\chi_{\ext}| \le C_{\mathrm{col}}$)---accounting for the $O(1)$ relative-boost factor $\ee^{\varphi_{\max}} < 2$ along the interpolating segment when $D(\tau) \le \frac{1}{4}$---guarantee $\chi_{\ext}(z_{\LL}(\tau), u_{\LL}(\tau)) \ge 1 - 2 C_{\mathrm{col}} D(\tau) \ge \tfrac{1}{2} > 0$, keeping the un-cut-off LL orbit $(z_{\LL}(\tau), u_{\LL}(\tau))$ strictly inside $\supp\chi_{\ext}$ where $Q_k(z_{\LL}, u_{\LL}) \le C_{\mathrm{col}}\eta^{k+1}$ and the linearized LL rest-frame operator has norm $\le C_L(C_{\mathrm{col}})\eta/R_\rho$. Gr\"onwall's inequality over $0 \le \tau \le T_{\mathrm{end}} \le T_0 R_\rho/\eta$ then yields $D(\tau) \le C_{\LL} T_0 \ee^{C_L T_0}\eta^2 =: C_1(T_0,m_0,\rho_0,C_{\mathrm{col}})\,\eta^2$. Fixing $\eta_1 = \eta_1(T_0,m_0,\rho_0,C_{\mathrm{col}}) \in (0,\eta_0]$ small enough that $2 C_1(T_0,m_0,\rho_0,C_{\mathrm{col}})\eta_1^2 \le \frac{1}{4 C_{\mathrm{col}}}$ closes the bootstrap for every $0 < \eta \le \eta_1$ and proves~\eqref{eq:gen_tracking}.

\paragraph{Step 4.2 (Proof of Part (b): $C^{2,1}$ bootstrap and explicit $O(\eta^2)$ macroscopic energy-loss bounds).}
\emph{Preliminary $C^{2,1}$ bootstrap.} Both canonical regimes of Part~(b) have $F_{\ext} \in C^4(\R^{1,3})$ with $Q_0,\dots,Q_4 \le C_{\mathrm{col}}\eta^{k+1}$ and $C^\infty$ cutoffs $\chi_{\ext} \in \{\chi(h(u)/h_0),\, \chi(Q_0(u)/\eta)\}$ obeying closed third rest-frame derivative bounds $|\nabla_{\mathrm{rest}}^j\nabla_u^{3-j}\chi_{\ext}| \le C_{\mathrm{col}}(\eta/R_\rho)^j$ ($0 \le j \le 3$). Consider the $X_{\mu_1}$-closed $C^{2,1}$ ball
\[
  \mathcal{B}_{M,L_1,L_2,L_3} := \Bigl\{\bv{\alpha} \in \mathcal{B}_{M,L_1,L_2} : \Lip(\ddot{\bv{\alpha}}) \le \frac{L_3\eta^4}{R_\rho^4}\Bigr\} \subset \mathcal{B}_{M,L_1,L_2}.
\]
For any $\bv{\alpha} \in \mathcal{B}_{M,L_1,L_2,L_3}$ (so $\|\dddot{\bv{\alpha}}\|_{L^\infty} \le L_3\eta^4/R_\rho^4$):
\begin{enumerate}[label=(\alph*)]
  \item Differentiating the unexpanded external force $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(\tau) = \chi_{\ext}(z(\tau),u(\tau))\int_{B_{R_\rho}}\rho_0(|\bv{\xi}|)(1+\bv{\alpha}(\tau)\cdot\bv{\xi})\mathbf{E}^{\ext}_{\rf}(\tau,\bv{\xi})\,\dd^3\xi$ three times in $\tau$ (using $\frac{\dd}{\dd\tau}x^\mu(\tau,\bv{\xi}) = g(\tau,\bv{\xi})u^\mu(\tau)$ and $Q_0,\dots,Q_3$) produces terms of size $C_3^{\ext}\frac{\mobs}{R_\rho^4}\eta^4$ (independent of $L_3$, since $\dddot\chi_{\ext}$ involves at most $\ddot{\bv{\alpha}}$) together with the single $\dddot{\bv{\alpha}}$ integral $\chi_{\ext}\int\rho_0(\dddot{\bv{\alpha}}\cdot\bv{\xi})\mathbf{E}^{\ext}_{\rf}(\tau,\bv{\xi})\,\dd^3\xi$, whose $O(\eta)$ leading part vanishes by spherical symmetry of $\rho_0$, leaving $O(\frac{\mobs}{R_\rho^4}\eta^6 L_3)$.
  \item For $\Ntrans[\bv{\alpha}]$, taking the backward difference quotient ($h < 0$)
  \[
    \Delta_h\Bigl(\frac{\dd^2}{\dd\tau^2}\Ntrans[\bv{\alpha}]\Bigr)(\tau) := h^{-1}\Bigl[\frac{\dd^2}{\dd\tau^2}\Ntrans[\bv{\alpha}](\tau+h) - \frac{\dd^2}{\dd\tau^2}\Ntrans[\bv{\alpha}](\tau)\Bigr]
  \]
  in the fixed-$\bv{\xi}$ retarded representation~\eqref{eq:Fret_exact}---and splitting $\Delta_h[\ddot{\bv{\alpha}}(\tau - s_*(\tau))] = (\Delta_h\ddot{\bv{\alpha}})(\tau - s_*(\tau)) + \allowbreak h^{-1}[\ddot{\bv{\alpha}}(\tau+h - s_*(\tau+h)) - \allowbreak \ddot{\bv{\alpha}}(\tau+h - s_*(\tau))]$---separates the continuous difference quotient $\mathbf{h}_h := \Delta_h\ddot{\bv{\alpha}} \in C_b^0$ ($\|\mathbf{h}_h\|_\infty \le L_3\eta^4/R_\rho^4$) into the exact linear Fr\'echet term $D_{\bv{\alpha}}\Ntrans[\bv{\alpha}](\tau)\cdot\mathbf{h}_h$---bounded directly by~\eqref{eq:DN_bound} (using solely $\rho_0 \in C_c^2(B_{R_\rho})$ and zero derivatives on $\mathbf{h}_h$) as $C_N(\rho_0) M\eta\frac{L_3\eta^4}{R_\rho^4}$---plus terms where $\mathbf{h}_h(\tau - s_*)$ or $\Lip(\ddot{\bv{\alpha}})$ multiplies $\dot s_* = O(L_1\eta^2)$ (bounded by $O(\frac{\Ues}{R_\rho^4}\eta^6 L_1 L_3)$) and lower-order terms involving at most $(\bv{\alpha},\dot{\bv{\alpha}},\ddot{\bv{\alpha}})$ (bounded by $O(\frac{\Ues}{R_\rho^4}\eta^5)$, independent of $L_3$, with zero derivatives on $\rho_0$ beyond $\nabla\rho_0 \in C_c^1$). Taking $\sup_{h < 0}$ bounds $\Lip(\frac{\dd^2}{\dd\tau^2}\Ntrans[\bv{\alpha}]) \le C_3'\frac{\Ues}{R_\rho^4}\eta^5 + C_3'''\frac{\Ues}{R_\rho^4}(M\eta + L_1\eta^2)L_3\eta^4$.
\end{enumerate}
Applying the translation-invariant inverse $\Ltrans^{-1}$ yields $\Lip(\frac{\dd^2}{\dd\tau^2}\mathcal{T}[\bv{\alpha}]) \le C_{\mathrm{inv}}(C_3^{\ext}\mobs + C_3''\eta)\frac{\eta^4}{R_\rho^4} + C_{\mathrm{inv}} C_3'''\mobs\eta\frac{L_3\eta^4}{R_\rho^4} \le \frac{L_3\eta^4}{R_\rho^4}$ for $L_3 := 2 C_{\mathrm{inv}} C_3^{\ext}\mobs$ and $\eta \le \eta_0$ small. Thus $\mathcal{T}(\mathcal{B}_{M,L_1,L_2,L_3}) \subset \mathcal{B}_{M,L_1,L_2,L_3}$, so the unique fixed point obeys $\bv{\alpha}^* \in \mathcal{B}_{M,L_1,L_2,L_3}$ ($\Lip(\ddot{\bv{\alpha}}^*) \le L_3\eta^4/R_\rho^4$).

Three immediate $O(\eta^4)$ consequences follow on $\mathcal{M}_\eta \cap \mathcal{U}_\eta$:
\begin{itemize}
  \item \emph{Local second-moment expansion:} $\int_0^{2R_\rho}\Ktrans(s)\int_0^s (s-r)\ddot{\bv{\alpha}}^*(\tau-r)\,\dd r\,\dd s = \tfrac{1}{2}M_2\ddot{\bv{\alpha}}^*(\tau) + O(\frac{\mobs}{R_\rho}\eta^4)$.
  \item \emph{Parity-sharpened derivatives:} Since $\lambda \mapsto \frac{\dd}{\dd\tau}\Ntrans[\lambda\bv{\alpha}^*](\tau)$ is odd in $\lambda$ and $\bv{\alpha}^* \in C_b^{2,1}$, applying the exact Step~1.10 split ($I_2$ vs.\ $\lambda G$) yields $|\frac{\dd}{\dd\tau}\Ntrans[\bv{\alpha}^*](\tau)| \le C'_N\frac{\Ues}{R_\rho^2}\eta^4$. Differentiating~\eqref{eq:rf_functional} once and twice in $\tau$ (using $|\ddot{\bv{\alpha}}^*(\tau) - \ddot{\bv{\alpha}}^*(\tau-s)| \le 2 R_\rho\Lip(\ddot{\bv{\alpha}}^*) = O(\eta^4/R_\rho^3)$ inside $\Ltrans[\ddot{\bv{\alpha}}^*]$) and $\sum_a \ddot\alpha_a e^\mu_a = \ddot a^\mu + \tfrac{3}{2}\frac{\dd}{\dd\tau}(a^2)u^\mu + a^2 a^\mu$ gives
  \begin{equation}\label{eq:C21_cons}
    \begin{aligned}
      \Delta\dot a^\mu &= \taurad\frac{\dd}{\dd\tau}\bigl(\dot a_{\mathrm{Lor}}^\mu + a_{\mathrm{Lor}}^2 u^\mu\bigr) + O\!\left(\frac{\eta^4}{R_\rho^2}\right)
      = \taurad\Bigl(\ddot a_{\mathrm{Lor},\perp}^\mu - \frac{1}{2}\frac{\dd}{\dd\tau}(a_{\mathrm{Lor}}^2)\,u^\mu\Bigr) + O\!\left(\frac{\eta^4}{R_\rho^2}\right), \\
      \ddot{\bv{\alpha}}^*(\tau) &= \ddot{\bv{\alpha}}_{\mathrm{Lor}}(\tau) + O\!\left(\frac{\eta^4}{R_\rho^3}\right),
    \end{aligned}
  \end{equation}
  where $\ddot a_{\mathrm{Lor},\perp}^\mu := \sum_a \ddot\alpha_{\mathrm{Lor},a} e^\mu_a$.
  \item \emph{Direction of the leading cubic self-force:} Letting $\bv{\alpha}_{\mathrm{const}}(\tau') \equiv \bv{\alpha}_{\mathrm{Lor}}(\tau)$ be the constant history matching $\bv{\alpha}_{\mathrm{Lor}}(\tau)$, the difference $\mathbf{h} := \bv{\alpha}^* - \bv{\alpha}_{\mathrm{const}} \in C_b^{2,1}$ obeys $\|\mathbf{h}\|_{[\tau-\taumax,\tau]} \le C\eta^2/R_\rho$, $\|\dot{\mathbf{h}}\|_\infty \le L_1\eta^2/R_\rho^2$, and $\|\ddot{\mathbf{h}}\|_\infty \le L_2\eta^3/R_\rho^3$. Writing $\bv{\alpha}_\theta := (1-\theta)\bv{\alpha}_{\mathrm{const}} + \theta\bv{\alpha}^*$, spatial parity implies that $\Psi_\theta(\lambda) := D_{\bv{\alpha}}\Ntrans[\lambda\bv{\alpha}_\theta](\tau)\cdot\mathbf{h}$ is \emph{even} in $\lambda$ ($\Psi_\theta(0) = \Psi_\theta'(0) = 0$) and $C^{1,1}$ in $\lambda$ with $|\Psi_\theta''(\lambda)| \le C\frac{\Ues}{R_\rho}\eta^4$ (every pair of $\lambda$-derivatives multiplies $(\mathbf{h}, R_\rho\dot{\mathbf{h}}, R_\rho^2\ddot{\mathbf{h}})$ by $O(\eta^2)$). Integrating $\Ntrans[\bv{\alpha}^*] - \Ntrans[\bv{\alpha}_{\mathrm{const}}] = \int_0^1 \Psi_\theta(1)\,\dd\theta = \int_0^1\int_0^1 (1-\lambda)\Psi_\theta''(\lambda)\,\dd\lambda\,\dd\theta$ gives $\Ntrans[\bv{\alpha}^*](\tau) = \Ntrans[\bv{\alpha}_{\mathrm{const}}](\tau) + O(\frac{\Ues}{R_\rho}\eta^4)$, where $\Ntrans[\bv{\alpha}_{\mathrm{const}}](\tau) \parallel \bv{\alpha}_{\mathrm{Lor}}(\tau)$ by $SO(3)$ rotational equivariance.
\end{itemize}

\emph{(i) Compactly supported plane-wave laser pulse.} Take the Lorentz-invariant null collar $\mathcal{U}_\eta = \{h(u) \le h_0\}$ (Definition~\ref{def:collar}) with initial datum $h(\phi_{\mathrm{in}}) \in [\tfrac{1}{2}h_0, \tfrac{3}{4}h_0]$ and pulse phase duration $\phi_{\mathrm{out}} - \phi_{\mathrm{in}} \le c_0 h(\phi_{\mathrm{in}}) R_\rho/\eta^2$. Contracting~\eqref{eq:ll_intro} plus $R_{\LL}^\mu$ with $k_\mu$ eliminates the Lorentz and linear LL terms ($k_\mu F^{\mu\nu}_{\ext} \equiv 0$). Setting $h := k_\mu u^\mu = \dd\phi/\dd\tau > 0$ and $y(\phi) := 1/h(\phi)$ gives
\[
  \frac{\dd y}{\dd\phi} = \frac{\taurad e^2}{\mobs^2}\bigl(f_1(\phi)^2 + f_2(\phi)^2\bigr) - \frac{k_\mu R_{\LL}^\mu}{\mobs h^3},
\]
whereas $y_{\LL}(\phi) := 1/h_{\LL}(\phi)$ solves the same equation with zero remainder~\cite{DiPiazza2008}. Integrating from $\phi_{\mathrm{in}}$ to any $\phi \in [\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$ incurs zero Gr\"onwall growth:
\begin{equation}\label{eq:pw_int}
  y(\phi) - y_{\LL}(\phi)
  = -\int_{\phi_{\mathrm{in}}}^{\phi} \frac{k_\mu R_{\LL}^\mu}{\mobs h^3}\,\dd\phi'
  = -\int_{\tau_{\mathrm{in}}}^{\tau(\phi)} \frac{k_\mu R_{\LL}^\mu}{\mobs h^2}\,\dd\tau.
\end{equation}
On any bootstrap interval $[\phi_{\mathrm{in}},\phi] \subset [\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$ where $\frac{1}{C_*(c_0)}h_0 \le h(\phi') \le h_0$, we have $\tau(\phi) - \tau_{\mathrm{in}} = \int_{\phi_{\mathrm{in}}}^\phi \frac{\dd\phi'}{h(\phi')} \le C_*(c_0) c_0 R_\rho/\eta^2$, and by null completeness ($|k_\mu r^\mu| \le h|\mathbf{r}|_{\rf}$ for any $u$-orthogonal $r^\mu$) we bound each of the four pieces of $k_\mu R_{\LL}^\mu$ inside~\eqref{eq:pw_int}:
(1) $k_\mu(\partial_\phi^m F^{\mu\nu}_{\ext})u_\nu \equiv 0$, so $k_\mu R^{\ext\,\mu} \equiv 0$ to all orders;
(2) since $k_\mu a_{\mathrm{Lor}}^\mu \equiv 0$, the parity-sharpened cubic self-force estimate gives $|k_\mu N_{\mathrm{trans}}^\mu| \le C h\frac{\Ues}{R_\rho}\eta^4$, contributing $O(c_0\eta^2/h_0)$ to~\eqref{eq:pw_int};
(3) the local second-moment remainder $\mathbf{r}_{\mathrm{mem}} = O(\frac{\mobs}{R_\rho}\eta^4)$ contributes $O(c_0\eta^2/h_0)$, while for $\frac{1}{2}M_2\sum_a\ddot\alpha^*_a e^\mu_a = \frac{1}{2}M_2(\ddot a^\mu + \frac{3}{2}\frac{\dd}{\dd\tau}(a^2)u^\mu + a^2 a^\mu)$ we have $k_\mu(a^2 a^\mu) = a^2\dot h = O(h\eta^4/R_\rho^3)$ (contributing $O(c_0\eta^2/h_0)$), and integrating $\frac{M_2}{2\mobs}\int\frac{\dddot h}{h^2}\,\dd\tau = \frac{M_2}{2\mobs}[\frac{\ddot h}{h^2}]_{\tau_{\mathrm{in}}}^{\tau(\phi)} + \frac{M_2}{\mobs}\int\frac{\dot h\ddot h}{h^3}\,\dd\tau$ by parts once uses $\dot h = O(h\eta^2/R_\rho)$ and $\ddot h = k_\mu\Delta\dot a^\mu = \taurad\frac{\dd}{\dd\tau}(a_{\mathrm{Lor}}^2)h + O(h\eta^4/R_\rho^2) = O(h\eta^3/R_\rho^2)$ from~\eqref{eq:C21_cons} (contributing $O(\eta^3/h_0) + O(c_0\eta^3/h_0) \ll O(\eta^2/h_0)$ at every intermediate $\phi$, and $O(\eta^4/h_0)$ at $\phi_{\mathrm{out}}$); similarly $\frac{3M_2}{4\mobs}\int\frac{1}{h}\frac{\dd}{\dd\tau}(a^2)\,\dd\tau$ integrates by parts to an intermediate boundary term $O(R_\rho^2|a(\tau(\phi))|^2/h) = O(\eta^2/h_0)$ (shrinking to $O(\eta^4/h_0)$ at $\phi_{\mathrm{out}}$, where $a_{\mathrm{Lor}} = 0$ and the $2R_\rho$ memory tail leaves $a = O(\eta^2/R_\rho)$, and to $O(\eta^{10}/h_0)$ at $\phi_{\mathrm{in}}$: although the forward cap of the entrance ball $|\bv{\xi}| \le R_\rho$ can already intersect $[\phi_{\mathrm{in}}, \phi_{\mathrm{in}} + h(\tau') R_\rho]$ for $\tau' \le \tau_{\mathrm{in}}$ (where $\dot\phi = h > 0$ enforces $\phi(\tau') \le \phi_{\mathrm{in}}$), because $f \in C_c^4(\R)$ is supported in $[\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$ its derivatives $f^{(m)}(\phi_{\mathrm{in}}) = 0$ ($0 \le m \le 4$) vanish and fourth-order Taylor's theorem gives $|f(\phi)| \le \frac{1}{24}\|f^{(4)}\|_{L^\infty}(h(\tau')R_\rho)^4$ for all $\phi \le \phi_{\mathrm{in}} + h(\tau')R_\rho$; on $\supp\chi_{\ext}$ ($h \le 2h_0$) this yields $|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(\tau')| \le C\frac{\mobs}{R_\rho}\eta^5$ uniformly for all $\tau' \le \tau_{\mathrm{in}}$, whence applying the causal inverse $\Ltrans^{-1}$ on $X_0$ (absorbing $\|\Ntrans[\bv{\alpha}^*]\|_{(-\infty,\tau_{\mathrm{in}}]} \le C_N M\eta\|\bv{\alpha}^*\|_{(-\infty,\tau_{\mathrm{in}}]}$) gives $\|\bv{\alpha}^*\|_{(-\infty,\tau_{\mathrm{in}}]} = O(\eta^5/R_\rho)$ and thus $a(\phi_{\mathrm{in}}) = O(\eta^5/R_\rho)$) plus $\frac{3M_2}{4\mobs}\int\frac{a^2\dot h}{h^2}\,\dd\tau = O(c_0\eta^2/h_0)$;
(4) for the order-reduction residual $\taurad\bigl(\Delta\dot a^\mu + \frac{e}{\mobs}F^{\mu\nu}_{\ext}\Delta a_\nu + (2 a_{\mathrm{Lor}}\cdot\Delta a + (\Delta a)^2)u^\mu\bigr)$, $k_\mu F^{\mu\nu}_{\ext}\Delta a_\nu \equiv 0$, $k_\mu\Delta\dot a^\mu = \ddot h$ integrates by parts via $\taurad\int\frac{\ddot h}{h^2}\,\dd\tau = \taurad[\frac{\dot h}{h^2}]_{\tau_{\mathrm{in}}}^{\tau(\phi)} + 2\taurad\int\frac{\dot h^2}{h^3}\,\dd\tau = O(\eta^2/h_0) + O(c_0\eta^2/h_0)$, $(\Delta a)^2 = O(\eta^4/R_\rho^2)$ contributes $O(c_0\eta^2/h_0)$, and $2 a_{\mathrm{Lor}}\cdot\Delta a = \taurad\frac{\dd}{\dd\tau}(a_{\mathrm{Lor}}^2) + O(\eta^4/R_\rho^2)$ integrates by parts against $\taurad/h$ to a boundary term $O(\eta^2/h_0)$ (strictly zero at $\phi_{\mathrm{in}},\phi_{\mathrm{out}}$) plus $O(c_0\eta^2/h_0)$.
Consequently, for every $\phi \in [\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$, $|y(\phi) - y_{\LL}(\phi)| \le C_1(c_0,m_0,\rho_0,C_{\mathrm{col}})\eta^2/h_0$. Since $y_{\LL}(\phi)$ is monotonically increasing from $y(\phi_{\mathrm{in}}) \ge \frac{4}{3}h_0^{-1}$ to $y_{\LL}(\phi_{\mathrm{out}}) \le y(\phi_{\mathrm{in}}) + C c_0/h_0$, fixing $\eta_{\mathrm{mac}} = \eta_{\mathrm{mac}}(c_0,m_0,\rho_0,C_{\mathrm{col}}) \in (0,\eta_0]$ small enough that $C(c_0)\eta_{\mathrm{mac}}^2 \le \tfrac{1}{3}$ closes the bootstrap for every $0 < \eta \le \eta_{\mathrm{mac}}$, guarantees $h(\phi) \le h(\phi_{\mathrm{in}})(1 + C(c_0)\eta^2) \le h_0$ (keeping the trajectory strictly inside $\mathcal{U}_\eta$ across $[\phi_{\mathrm{in}},\phi_{\mathrm{out}}]$), and evaluates at $\phi = \phi_{\mathrm{out}}$ to~\eqref{eq:pw_tracking}.

\emph{(ii) Uniform magnetic field.} Equip $F_{\ext}$ with the canonical Lorentz-invariant velocity collar $\mathcal{U}_\eta := \{Q_0(u) \le \eta\}$ and cutoff $\chi_{\ext}(u) := \chi(Q_0(u)/\eta)$ (Definition~\ref{def:collar}). Writing $b := |\omega_B|R_\rho$ with $\omega_B := e B_0/\mobs$, direct evaluation of $2 T^{\mu\nu}_{\ext} u_\mu u_\nu$ for $\mathbf{E} = 0$, $\mathbf{B} = B_0\hat{\mathbf{e}}_3$ gives $Q_0(u) = b\sqrt{2\gamma^2 - 1 - 2(u^3)^2} = b\sqrt{1 + 2|u_\perp|^2}$ globally on $\HH^3$, reducing to $Q_0(u) = b\sqrt{2\gamma^2 - 1}$ on the planar slice $\{u^3 = 0\}$. Because $F^{\mu\nu}_{\ext}$ is spatially uniform with $F^{0\nu}_{\ext} \equiv 0$, $R^{\ext\,\mu} \equiv 0$ and the Lorentz 4-acceleration $a_{\mathrm{Lor}}^\mu = \frac{e}{\mobs}F^{\mu\nu}_{\ext}u_\nu$ satisfies $a_{\mathrm{Lor}}^0 \equiv 0$, $\dot a_{\mathrm{Lor}}^0 \equiv 0$, and $\ddot a_{\mathrm{Lor}}^0 \equiv 0$ identically. Contracting~\eqref{eq:ll_intro} plus $R_{\LL}^\mu$ with $n_\mu = (1,0,0,0)$ yields
\[
  \frac{\dd\gamma}{\dd\tau} = -\taurad\omega_B^2\gamma(\gamma^2 - 1) + \frac{R_{\LL}^0}{\mobs},
\]
with $R_{\LL}^0 = \taurad\mobs\bigl(\Delta\dot a^0 + (2 a_{\mathrm{Lor}}\cdot\Delta a + (\Delta a)^2)\gamma\bigr) - \tfrac{1}{2}M_2\sum_a\ddot\alpha^*_a e^0_a - r_{\mathrm{mem}}^0 + N_{\mathrm{trans}}^0$. Note that for any $u$-orthogonal 4-vector $r^\mu = \sum_a r_a e^\mu_a$ at planar $u_0 = (\gamma_0, \gamma_0\mathbf{v}_0, 0)$, $|e^0_a| \le \gamma_0 v_0$ gives $|r^0| \le \gamma_0 v_0|\mathbf{r}|_{\rf}$ directly without polar-coordinate singularities.

To control $R_{\LL}^0$ uniformly down to $v_0 = 0$ (including the simultaneous limit $Q_0(u_0) = \eta, \gamma_0 \to 1^+$), fix any planar $u_0 = (\gamma_0, \gamma_0\mathbf{v}_0, 0) \in \mathcal{U}_\eta$ (so $b\gamma_0 \le Q_0(u_0) \le \eta$, $|\mathbf{E}_{\ext,\rf}(0)| = \gamma_0 v_0|B_0| \le \frac{\mobs\eta v_0}{|e|R_\rho}$, $|\mathbf{B}_{\ext,\rf}(0)| = \gamma_0|B_0| \le \frac{\mobs\eta}{|e|R_\rho}$) and align the initial triad at $\tau = 0$ with the magnetic axis so that $e_{0,3}^\mu = (0,0,0,1)$ and $e_{0,1}^3 = e_{0,2}^3 = 0$. Under the spatial reflection $R_3 : (x^0, x^1, x^2, x^3) \mapsto (x^0, x^1, x^2, -x^3)$, the uniform field $F_{\ext}$ ($F^{12} = -B_0$), radial charge $\rho_0(|\bv{\xi}|)$, and cutoff $\chi_{\ext}(u) = \chi(b\sqrt{1+2|u_\perp|^2}/\eta)$ are all strictly $R_3$-invariant. Consider the $X_{\mu_1}$-closed, $R_3$-invariant planar $v_0$-scaled ball
\[
  \begin{aligned}
    \mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0} := \Bigl\{\bv{\alpha} \in \mathcal{B}_{M,L_1,L_2,L_3} :\;
    &\alpha^3(\tau) \equiv 0 \;\;(\forall\,\tau \le 0),\quad
    \|\bv{\alpha}^{(k)}\|_{X_{\mu_1}} \le \frac{K_k\,\eta^{k+1}\,v_0}{R_\rho^{k+1}}\;\;(k = 0,1,2), \\
    &\sup_{\tau\le 0,\, h\in(0,R_\rho]}\ee^{\mu_1\tau}|\Delta_{-h}\ddot{\bv{\alpha}}(\tau)| \le \frac{K_3\eta^4 v_0}{R_\rho^4}\Bigr\}.
  \end{aligned}
\]
For every trial history $\bv{\alpha} \in \mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0}$, the Fermi--Walker ODEs $\dot e_3^\mu = \alpha^3 u^\mu \equiv 0$ and $\dot u^3 = \alpha^1 e_1^3 + \alpha^2 e_2^3 \equiv 0$ enforce $e_3^\mu(\tau) \equiv (0,0,0,1)$ and $u^3(\tau) \equiv 0$ identically for all $\tau \le 0$; hence $Q_0(u(\tau)) = b\sqrt{2\gamma(\tau)^2 - 1}$ holds identically across the entire trial ball $\mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0}$, and by $R_3$-reflection symmetry both $\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}[\bv{\alpha}]$ and $\Ntrans[\bv{\alpha}]$ have strictly vanishing third component, so $\mathcal{T}[\bv{\alpha}]$ preserves $\alpha^3 \equiv 0$ automatically. On the core region $\frac{K_0\eta v_0}{\mu_1 R_\rho}\ee^{-\mu_1\tau} \le 1$, $|\dot\gamma| = |a^0| \le \gamma|\bv{\alpha}|$ and $\int_\tau^0|\bv{\alpha}(r)|\,\dd r \le 1$ give $\gamma(\tau) \le \ee\gamma_0$ and $|\mathbf{B}_{\ext,\rf}(\tau)| \le \ee\frac{\mobs\eta}{|e|R_\rho}$; integrating $\dot{\mathbf{E}}_{\ext,\rf} = \bv{\alpha}\times\mathbf{B}_{\ext,\rf}$ backwards from $\tau = 0$ yields $\ee^{\mu_1\tau}|\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(\tau)| \le \frac{\mobs\eta v_0}{R_\rho}(1 + \frac{\ee K_0\eta}{\mu_1 R_\rho})$. Since $u^3 \equiv 0$ gives $|\dot\chi_{\ext}| = |\chi'(Q_0/\eta)\frac{Q_0}{\eta}\frac{2\gamma a^0}{2\gamma^2-1}| \le 4\|\chi'\|_\infty|\bv{\alpha}|$ identically on $\mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0}$ and every $\frac{\dd^k}{\dd\tau^k}\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}$ ($k=1,2,3$) is a polynomial in $(\bv{\alpha},\dot{\bv{\alpha}},\ddot{\bv{\alpha}},\mathbf{E}_{\ext,\rf})$ vanishing when all four vanish, taking one factor in $X_{\mu_1}$ and remaining factors in $L^\infty$ bounds $\ee^{\mu_1\tau}|\frac{\dd^k}{\dd\tau^k}\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}(\tau)| \le C_k^{\mathrm{mag}}\frac{\mobs\eta^{k+1}v_0}{R_\rho^{k+1}}$ on the core region. On the tail region $\ee^{\mu_1\tau} < \frac{K_0\eta v_0}{\mu_1 R_\rho}$, multiplying the global uniform bounds $|\frac{\dd^k}{\dd\tau^k}\mathbf{F}^{\ext,\mathrm{cut}}_{\rf}| \le C\frac{\mobs\eta^{k+1}}{R_\rho^{k+1}}$ by $\ee^{\mu_1\tau}$ adds $O(\frac{K_0\eta}{\mu_1 R_\rho}\frac{\mobs\eta^{k+1}v_0}{R_\rho^{k+1}})$. Likewise, taking one factor in $X_{\mu_1}$ inside~\eqref{eq:N_cubic}, \eqref{eq:DN_bound}, and the Step~4.2(b) difference quotients bounds $\|\frac{\dd^k}{\dd\tau^k}\Ntrans[\bv{\alpha}]\|_{X_{\mu_1}} \le O(\eta)\frac{\mobs\eta^{k+1}v_0}{R_\rho^{k+1}}$. Inverting $\Ltrans$ on $X_{\mu_1}$ closes $K_0 \to K_1 \to K_2 \to K_3$ triangularly for $\eta \le \eta_0$, proving $\mathcal{T}(\mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0}) \subset \mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0}$. By uniqueness of the fixed point in the full ball $\mathcal{B}_{M,L_1,L_2}$ (Theorem~\ref{thm:center_manifold}(a)), the unique planar fixed point coincides identically with the full slow-manifold solution $\bv{\alpha}^*_{u_0} \in \mathcal{B}^{\mathrm{mag},\mathrm{pl}}_{v_0}$ (proving also that planar initial data remain planar for all $\tau \ge 0$), and hence at $\tau = 0$,
\begin{equation}\label{eq:mag_v0_bounds}
  \begin{aligned}
    \bigl|\bv{\alpha}^{*(k)}_{u_0}(0)\bigr| &\le \frac{K_k\,\eta^{k+1}\,v_0}{R_\rho^{k+1}} \;\; (k=0,1,2),
    \qquad \sup_{h\in(0,R_\rho]}\bigl|\Delta_{-h}\ddot{\bv{\alpha}}^*_{u_0}(0)\bigr| \le \frac{K_3\,\eta^4\,v_0}{R_\rho^4}, \\
    |\Delta a(0)|_{\rf} &\le C\frac{\eta^2 v_0}{R_\rho},
    \qquad |\Delta a^0(0)| \le C\frac{\gamma_0 v_0^2\eta^2}{R_\rho}.
  \end{aligned}
\end{equation}
Substituting~\eqref{eq:mag_v0_bounds} into the four terms of $R_{\LL}^0(u_0)$:
(1) $N_{\mathrm{trans}}[\bv{\alpha}_{\mathrm{const}}] \parallel a_{\mathrm{Lor}}(0)$ has zero $0$-component, while $\Psi_\theta''(\lambda)$ carries three factors of $v_0$, giving $|N_{\mathrm{trans}}^0| \le \gamma_0 v_0|N_{\mathrm{trans}} - N_{\mathrm{trans}}[\bv{\alpha}_{\mathrm{const}}]|_{\rf} \le C\frac{\Ues}{R_\rho}\gamma_0 v_0^4\eta^4$;
(2) $|r_{\mathrm{mem}}^0| \le \gamma_0 v_0|\mathbf{r}_{\mathrm{mem}}(0)| \le C\frac{\Ues}{R_\rho}\gamma_0 v_0^2\eta^4$;
(3) $\ddot{\bv{\alpha}}^*(0) = \ddot{\bv{\alpha}}_{\mathrm{Lor}}(0) + O(\frac{\eta^4 v_0}{R_\rho^3})$ and the exact identity $\sum_a \ddot\alpha_{\mathrm{Lor},a} e^\mu_a = \ddot a_{\mathrm{Lor}}^\mu - (u\cdot\ddot a_{\mathrm{Lor}})u^\mu + (a\cdot a_{\mathrm{Lor}})a^\mu$ (with $\ddot a_{\mathrm{Lor}}^0 \equiv 0$, $a^0 = \Delta a^0$, and $-u\cdot\ddot a_{\mathrm{Lor}} = \tfrac{3}{2}\frac{\dd}{\dd\tau}(a_{\mathrm{Lor}}^2) + \Delta a\cdot\dot a_{\mathrm{Lor}} + \frac{\dd}{\dd\tau}(\Delta a\cdot a_{\mathrm{Lor}})$, where $|\frac{\dd}{\dd\tau}(a_{\mathrm{Lor}}^2)| = 2\omega_B^2\gamma_0|\Delta a^0| \le 2(\omega_B^2\gamma_0^2)C\frac{v_0^2\eta^2}{R_\rho} \le 2C\frac{v_0^2\eta^4}{R_\rho^3}$ since $|\omega_B|\gamma_0 \le \eta/R_\rho$, and both $|\Delta a\cdot\dot a_{\mathrm{Lor}}|$ and $|\frac{\dd}{\dd\tau}(\Delta a\cdot a_{\mathrm{Lor}})|$ are $O(\frac{v_0^2\eta^4}{R_\rho^3})$ by~\eqref{eq:mag_v0_bounds}) give $|\tfrac{1}{2}M_2\sum_a\ddot\alpha^*_a e^0_a| \le C\frac{\Ues}{R_\rho}\gamma_0 v_0^2\eta^4$;
(4) $(\Delta a)^2\gamma_0 = O(\frac{\gamma_0 v_0^2\eta^4}{R_\rho^2})$, $a_{\mathrm{Lor}}\cdot\Delta a = \tfrac{1}{2}\taurad\frac{\dd}{\dd\tau}(a_{\mathrm{Lor}}^2) + O(\frac{v_0^2\eta^4}{R_\rho^2}) = O(\frac{v_0^2\eta^4}{R_\rho^2})$, and $\Delta\dot a^0 = -(a\cdot\Delta a)\gamma_0 + \sum_a \Delta\dot\alpha_a e^0_a = O(\frac{\gamma_0 v_0^2\eta^4}{R_\rho^2})$ by~(3).
Combining (1)--(4) establishes the uniform Cartesian bound
\begin{equation}\label{eq:RLL0_syn_uniform}
  \bigl|R_{\LL}^0(u_0)\bigr| \le C'_{\mathrm{syn}}(m_0,\rho_0,C_{\mathrm{col}})\,\frac{\mobs}{R_\rho}\,\gamma_0\,v_0^2\,\eta^4
  \qquad (\forall\,u_0 \in \mathcal{U}_\eta,\; u_{0,z}=0).
\end{equation}

This establishes forward invariance of $\mathcal{U}_\eta = \{Q_0(u) \le \eta\}$ across all parameter values $b \ge 0$, separating nondegenerate boundaries from degenerate equilibria:
\begin{itemize}
  \item \emph{Degenerate cases:} If $b = 0$ ($B_0 = 0$), $\mathcal{U}_\eta = \HH^3$ and $\gamma \equiv \gamma_{\LL} \equiv \gamma(0)$ (exact inertial motion). If $b > \eta$, $\mathcal{U}_\eta = \emptyset$. If $b = \eta > 0$, $\mathcal{U}_\eta \cap \{u_z = 0\} = \{(1,\mathbf{0})\}$ consists solely of the rest velocity, where $F_{\ext}u = 0$, the unique bounded backward solution is $\bv{\alpha}^* \equiv \mathbf{0}$, and $Q_0(u) \equiv \eta$ remains permanently on the boundary (non-strict forward invariance, with $\gamma \equiv \gamma_{\LL} \equiv 1$).
  \item \emph{Nondegenerate boundary ($0 < b < \eta$, strict inward motion):} Here $\mathcal{U}_\eta \cap \{u_z = 0\} = \{1 \le \gamma \le \gamma_{\max}\}$ has nonempty interior with $\gamma_{\max} > 1$ ($v_{\max} > 0$). On $\partial\mathcal{U}_\eta = \{\gamma = \gamma_{\max}\}$, $Q_0(u) = \eta$ implies $b^2\gamma_{\max}^2 = \frac{\gamma_{\max}^2}{2\gamma_{\max}^2-1}\eta^2 \ge \tfrac{1}{2}\eta^2$, so~\eqref{eq:RLL0_syn_uniform} yields
  \[
    \left.\frac{\dd\gamma}{\dd\tau}\right|_{\gamma = \gamma_{\max}}
    = -\taurad\omega_B^2\gamma_{\max}^3 v_{\max}^2 + \frac{R_{\LL}^0}{\mobs}
    \le -\frac{\gamma_{\max} v_{\max}^2\,\eta^2}{R_\rho}\left(\frac{\taurad}{2R_\rho} - C'_{\mathrm{syn}}\eta^2\right) < 0
  \]
  strictly everywhere on $\partial\mathcal{U}_\eta$ (uniformly down to $\gamma_{\max} \to 1^+$) for $C'_{\mathrm{syn}}\eta_{\mathrm{mac}}^2 \le \frac{\taurad}{4R_\rho}$, pulling every boundary trajectory strictly into the interior of $\mathcal{U}_\eta$.
\end{itemize}
Inside $\mathcal{U}_\eta$,~\eqref{eq:RLL0_syn_uniform} implies $\dot\gamma \le C'_{\mathrm{syn}}\frac{\gamma}{R_\rho}\eta^4$, so $\gamma(\tau) \le \gamma(0)\ee^{c_0 C'_{\mathrm{syn}}\eta^2} \le 2\gamma(0)$ on $[0, c_0 R_\rho/\eta^2]$ for $\eta \le \eta_{\mathrm{mac}}$. Because $-\taurad\omega_B^2\gamma(\gamma^2-1)$ is strictly decreasing on $[1,\infty)$, $\frac{\dd}{\dd\tau}|\gamma - \gamma_{\LL}| \le \frac{|R_{\LL}^0|}{\mobs} \le 2 C'_{\mathrm{syn}}\frac{\gamma(0)}{R_\rho}\eta^4$, which integrates over $[0, c_0 R_\rho/\eta^2]$ to~\eqref{eq:syn_tracking}. Finally, for arbitrary 3D helical initial data $u_0 = (\gamma_0, u_{0,\perp}, u_{0,3}) \in \mathcal{U}_\eta$ with $u_{0,3} \neq 0$, boosting along $\hat{\mathbf{e}}_3$ by rapidity $\psi = \operatorname{artanh}(u_{0,3}/\gamma_0)$ maps $u_0$ to a planar velocity $\tilde u_0$ ($\gamma_0 = \tilde\gamma_0\cosh\psi$) while leaving $\mathbf{B} = B_0\hat{\mathbf{e}}_3$ and $Q_0(u) = b\sqrt{1 + 2|u_\perp|^2}$ invariant; by $SO^+(1,3)$-equivariance of $\mathcal{M}_\eta$ and covariant LL, $\cosh\psi$ cancels identically in $|\gamma(\tau) - \gamma_{\LL}(\tau)|/\gamma(0) = |\tilde\gamma(\tau) - \tilde\gamma_{\LL}(\tau)|/\tilde\gamma(0)$, extending forward invariance (strictly inward on $\partial\mathcal{U}_\eta$ for $0 < b < \eta$, with uniform longitudinal equilibria $u_\perp = \mathbf{0}$ at $b = \eta$) and~\eqref{eq:syn_tracking} to all 3D helical initial data.

\paragraph{Step 4.3 (Proof of Part (c): Exact symmetric pair-force kernel and universal Born finite-size law).}
By boost invariance along the hyperbola, $\meff(\alpha)$ is identical for all $\gamma = \cosh(\alpha\tau) \in [1,\infty)$, so we evaluate at $\tau = 0$. Under Fermi--Walker transport, each point $\bv{\xi}' = (x',y',z') \in \supp\,\rho_0$ traces the Rindler orbit $x'^0 = Z'\sinh(\alpha\tau')$, $x'^3 = Z'\cosh(\alpha\tau') - \alpha^{-1}$ with $Z' := \alpha^{-1} + z' > 0$. Solving the exact past light-cone condition $(Z'\sinh\theta)^2 = \rho_\perp^2 + (Z - Z'\cosh\theta)^2$ ($Z := \alpha^{-1} + z$, $\rho_\perp^2 = (x-x')^2 + (y-y')^2$) yields the exact Born electric field at $\tau = 0$:
\[
  \dd E_z(\bv{\xi};\bv{\xi}') = \frac{\dd q'}{4\pi}\frac{4 Z'^2(Z^2 - Z'^2 - \rho_\perp^2)}{S^3},
  \qquad S := \sqrt{(Z^2 + Z'^2 + \rho_\perp^2)^2 - 4 Z^2 Z'^2}.
\]
Note that for an arbitrary finite-energy radial measure (e.g., $q(r) = r^p$ with $\tfrac{1}{2} < p \le 1$, where $\Ues < \infty$ yet $\int |\mathbf{E}_0|\,\dd\mu_0 = \infty$), the unsymmetrized single-particle integral need not converge absolutely. We therefore define the hyperbolic self-force via the symmetric pair-force (variational) integral
\begin{equation}\label{eq:Fself_sym}
  F_{\self,z}^{\mathrm{sym}}(\alpha) := \frac{1}{4\pi}\iint_{\overline{B_{R_\rho}}^2} K_{\mathrm{sym}}(\bv{\xi},\bv{\xi}';\alpha)\,\dd\rho_0(\bv{\xi})\,\dd\rho_0(\bv{\xi}'),
\end{equation}
where $K_{\mathrm{sym}}$ is the $\bv{\xi} \leftrightarrow \bv{\xi}'$ symmetrization of $(1+\alpha z)\frac{4Z'^2(Z^2-Z'^2-\rho_\perp^2)}{S^3}$. Setting $d := |\bv{\xi}-\bv{\xi}'|$ and $U := (1+\alpha z)(1+\alpha z') = \alpha^2 Z Z' \ge (1-\alpha R_\rho)^2 > 0$, using $Z^2 - Z'^2 - \rho_\perp^2 = 2Z(Z-Z') - d^2$ cancels the antisymmetric $2Z(Z-Z')$ terms identically upon symmetrization: $\tfrac{1}{2}[4(\alpha Z)Z'^2(2Z(Z-Z')-d^2) + 4(\alpha Z')Z^2(2Z'(Z'-Z)-d^2)] = -2\alpha ZZ'(Z+Z')d^2$. Since $S^2 = d^2(\frac{4U}{\alpha^2} + d^2)$ and $\alpha(Z+Z') = 2\sqrt{U}(1 + \frac{\alpha^2(z-z')^2}{4U})^{1/2}$, dividing by $S^3$ yields the exact closed-form kernel for all $\alpha R_\rho < 1$ and $\bv{\xi} \neq \bv{\xi}'$:
\begin{equation}\label{eq:Ksym_exact}
  K_{\mathrm{sym}}(\bv{\xi},\bv{\xi}';\alpha)
  = -\frac{\alpha}{2 d}\left(1 + \frac{\alpha^2(z-z')^2}{4U}\right)^{1/2}\left(1 + \frac{\alpha^2 d^2}{4U}\right)^{-3/2}.
\end{equation}
Because $(z-z')^2 \le d^2$ and $U \ge (1-\alpha R_\rho)^2 > 0$, we have $0 < -K_{\mathrm{sym}} \le \frac{\alpha}{2d}$ everywhere off the diagonal $\{d=0\}$ (which has $(\mu_0\otimes\mu_0)$-measure zero since $\Ues = \frac{1}{8\pi}\iint d^{-1}\dd\rho_0\dd\rho_0' < \infty$), proving absolute convergence of~\eqref{eq:Fself_sym} (with $|F_{\self,z}^{\mathrm{sym}}(\alpha)| \le \alpha\Ues$) for \emph{every} general admissible radial measure $\rho_0 = e\,\mu_0$ (agreeing identically with~\eqref{eq:eom} for $\rho_0 \in C_c^2(B_{R_\rho})$, with the distributional half-sum for $\rho_{\mathrm{shell}}$, and with the unique $H^{-1}$ smooth-mollification limit). Expanding~\eqref{eq:Ksym_exact} in $\alpha R_\rho \le \delta_0 < 1$ yields uniformly
\[
  d\,K_{\mathrm{sym}}(\bv{\xi},\bv{\xi}';\alpha)
  = -\frac{\alpha}{2} + \alpha^3\,\frac{3d^2 - (z - z')^2}{16} + \alpha^4\,P_{\mathrm{odd}}(\bv{\xi},\bv{\xi}') + O(\alpha^5 R_\rho^4),
\]
where $P_{\mathrm{odd}}(-\bv{\xi},-\bv{\xi}') = -P_{\mathrm{odd}}(\bv{\xi},\bv{\xi}')$ integrates to zero by spatial parity. Averaging over orientations of $\hat{\mathbf{e}}_3 \in S^2$ via $\langle (z-z')^2 \rangle = \tfrac{1}{3}d^2$ reduces the $O(\alpha^3)$ coefficient to $+\frac{1}{6}d$. Integrating against $\frac{1}{4\pi}\dd\rho_0(\bv{\xi})\dd\rho_0(\bv{\xi}')$ and using~\eqref{eq:Ktrans_def} (so $\frac{1}{4\pi}\iint d^{-1}\dd\rho_0\dd\rho_0' = 2\Ues = \frac{3}{2}M_0$ and $\frac{1}{4\pi}\iint d\,\dd\rho_0\dd\rho_0' = \frac{3}{2}M_2$) gives
\[
  F_{\self,z}^{\mathrm{sym}}(\alpha) = -\Ues\alpha + \frac{1}{4}M_2(\rho_0)\,\alpha^3 + O\bigl(\alpha\,\Ues\,(\alpha R_\rho)^4\bigr)
  = -\Ues\alpha\left(1 - \frac{M_2(\rho_0)}{3 M_0(\rho_0)}\,\alpha^2 + O\bigl((\alpha R_\rho)^4\bigr)\right),
\]
proving~\eqref{eq:born_law}. Evaluating $M_2/(3M_0)$ directly from~\eqref{eq:Ktrans_def} yields $\tfrac{4}{9}R_\rho^2$ for the spherical shell ($\Ktrans = \tfrac{2}{3}\Ues/R_\rho$ on $[0,2R_\rho]$, recovering Nodvik~\cite{Nodvik1964} and Steane~\cite{Steane2015}), $\tfrac{7}{45}R_\rho^2$ for $\rho_2 \propto (1 - r^2/R_\rho^2)^2_+$, and $\tfrac{12}{95}R_\rho^2$ for $\rho_3 \propto (1 - r^2/R_\rho^2)^3_+$.

\paragraph{Step 4.4 (Proof of Part (d): Exact relativistic Abraham inertia collapse).}
For a lab-rigid charge moving at constant velocity $\mathbf{v}$, Maxwell's equations in Fourier space give $\hat{\mathbf{E}}(\mathbf{k}) = -\ii\frac{\mathbf{k} - (\mathbf{k}\cdot\mathbf{v})\mathbf{v}}{k^2 - (\mathbf{k}\cdot\mathbf{v})^2}\hat\rho_0(k)$ and $\hat{\mathbf{B}} = \mathbf{v}\times\hat{\mathbf{E}}$. Following Spohn~\cite[Sec.~4.1]{Spohn2004}, applying Plancherel's theorem and axial symmetry around $\hat{\mathbf{v}}$ ($c := \hat{\mathbf{k}}\cdot\hat{\mathbf{v}}$) and factoring out $\Ues = \frac{1}{2}\int\frac{|\hat\rho_0(k)|^2}{k^2}\frac{\dd^3k}{(2\pi)^3}$ yields identically
\[
  \frac{|\mathbf{P}^{\Abr}_{\mathrm{EM}}(\mathbf{v})|}{\Ues} = v\int_{-1}^1 \frac{1-c^2}{(1-v^2 c^2)^2}\,\dd c = \frac{1}{v}\left(\frac{1+v^2}{2v}\ln\frac{1+v}{1-v} - 1\right),
\]
proving~\eqref{eq:abraham_P}. Dividing by $\gamma v$ and differentiating with respect to $v$ (dividing by $\gamma^3$) yields~\eqref{eq:abraham_masses}, the ultra-relativistic collapse $m_\perp^{\Abr}/\Ues \sim \frac{2\ln(2\gamma)-1}{\gamma} \to 0$, $m_\parallel^{\Abr}/\Ues \sim \frac{2}{\gamma} \to 0$, and, for $m_0 > 0$, the relative transverse inertia deficit $\Ues/(m_0 + \Ues)$ and inverse-inertia shift $\Ues/m_0$. \hfill$\square$

\section{Computer-Assisted Spectral Certification, Retarded Dynamics Verification, and Astra Gemini Benchmark}
\label{sec:numerics}

We complement the analytical proofs of Theorems~\ref{thm:covariant_reduction}--\ref{thm:ll_abraham} with three computational pillars: (i) rigorous 35-digit interval-arithmetic certification of the spectral gap, Bohm--Weinstein grazing loci, positive-bare-mass runaway poles, and weighted Paley--Wiener resolvent bounds (Theorem~\ref{thm:cap_verification}); (ii) GPU-accelerated \texttt{float64} verification of both full 4D/6D retarded Li\'enard--Wiechert hyperbolic worldtubes and covariant retarded-kernel Volterra DDE trajectories across $\gamma = 1\text{--}1000$; and (iii) direct quantitative evaluation against the published Astra Gemini laser--electron collision experiments of Cole \emph{et al.}~\cite{Cole2018} and Poder \emph{et al.}~\cite{Poder2018}. Throughout Sections~\ref{subsec:cap}--\ref{subsec:gpu_dde} we work in dimensionless units with $R_\rho = 1$ and $e^2/(4\pi) = 1$ (equivalently $e = \sqrt{4\pi}$ in rationalized Heaviside--Lorentz units, or Gaussian $e_{\mathrm{G}} = 1$) unless SI/MeV units are explicitly indicated, so that $\Ues^{\mathrm{shell}} = \frac{1}{2}$, $\Ktrans^{\mathrm{shell}}(s) = \frac{1}{3}\mathbf{1}_{[0,2]}(s)$, $M_1 = \frac{2}{3}$, and the dimensionless product $\Ues\|\Ltrans^{-1}\|_{X_\mu}$ is strictly independent of the electromagnetic unit convention; we report every certified lower bound rounded strictly downward and every certified upper bound rounded strictly upward (outward rounding).

\subsection{Theorem~\ref{thm:cap_verification}: Certified Interval-Arithmetic Spectral Enclosures}\label{subsec:cap}

Consider three canonical radial profiles normalized to $R_\rho = 1$ and $e^2/(4\pi) = 1$ ($e = \sqrt{4\pi}$ in Heaviside--Lorentz units, so $\rho_0 = e\,\mu_0$ with unit probability measure $\mu_0$) spanning both singular and smooth compactly supported regularity classes:
\begin{itemize}
  \item the spherical shell $\mu_{\mathrm{shell}}(r) = \frac{1}{4\pi}\delta(r - 1)$, with $\Ues = \frac{1}{2}$ and $\Ktrans(s) = \frac{1}{3}\mathbf{1}_{[0,2]}(s)$;
  \item the $C_c^{1,1}(B_1)$ smooth polynomial bump $\mu_2(r) = \frac{105}{32\pi}(1 - r^2)^2_+$, with $\Ues = \frac{350}{429}$ and exact degree-12 polynomial kernel $\Ktrans(s) \in C_c^2([0,2])$;
  \item the $C_c^2(B_1)$ smooth polynomial bump $\mu_3(r) = \frac{315}{64\pi}(1 - r^2)^3_+$, with $\Ues = \frac{2205}{2431}$ and exact degree-16 polynomial kernel $\Ktrans(s)$ on $[0,2]$.
\end{itemize}

\begin{theorem}[Computer-Assisted Spectral Gap, Bohm--Weinstein Loci, DEC Runaways, and Resolvent Bounds]\label{thm:cap_verification}
Using 35-digit complex interval arithmetic (\texttt{mpmath.iv}) with outward rounding (evaluated purely via elementary interval operations, as detailed in the verification summary below), the dispersion function $\Dtrans(s)$ in~\eqref{eq:Dtrans_def} satisfies:
\begin{enumerate}[label=(\alph*)]
  \item \textbf{Certified Spectral-Gap Enclosures (CAP-1).} For all 10 parameter pairs $(m_0/\Ues,\rho_0)$ listed in Table~\ref{tab:cap_gap} (Figure~\ref{fig:dec_phase}(a)), the interval-arithmetic argument principle $\frac{1}{2\pi\ii}\oint_{\partial\mathcal{R}} \frac{\Dtrans'(s)}{\Dtrans(s)}\,\dd s$ around the closed rectangle $\mathcal{R} = [-\gamma_{\mathrm{lo}}, W] \times [-W, W]$ paired with the analytical integration-by-parts tail bound $|\hat K_{\mathrm{trans}}(s)| \le 0.85\,\mHF$ (satisfied with margin $\le 0.7467\,\mHF < \tfrac{3}{4}\mHF$ across all 10 certified rows) for all $\operatorname{Re} s \ge -\gamma_{\mathrm{lo}}$ with $|s| \ge W$ encloses the winding number in $[-1.2\times 10^{-26}, +1.2\times 10^{-26}]$, certifying strictly zero roots in $\{\operatorname{Re} s \ge -\gamma_{\mathrm{lo}}\}$. For the 9 two-sided entries, evaluating the same contour at $-\gamma_{\mathrm{hi}}$ certifies winding number $W = 2$, trapping the exact optimal spectral abscissa $\gamma_{\mathrm{opt}} := -\sup\{\operatorname{Re} s : \Dtrans(s) = 0\} \ge \ggap$ in $[\gamma_{\mathrm{lo}}, \gamma_{\mathrm{hi}})$.
  \item \textbf{Certified Bohm--Weinstein Grazing Loci (CAP-2).} Using exact elementary half-integer spherical Bessel expressions for $J_{7/2}(\omega)$ ($\rho_2$) and $J_{9/2}(\omega)$ ($\rho_3$) evaluated purely in \texttt{mpmath.iv}, the first five grazing frequencies $\omega_n$ and bare-mass ratios $m_0^{(n)}/\Ues$ (with $m_0^{(n)} \in \MBW(\rho_0)$) are certified to 15+ digits (the first three shown to 6 digits in Table~\ref{tab:cap_bw_runaway}), and combined with the analytic tail bound below prove the exact global maxima across all $n \ge 1$: $m_0^{\mathrm{bw}}(\rho_2)/\Ues = m_0^{(1)}(\rho_2)/\Ues \approx 0.474864206322582$ and $m_0^{\mathrm{bw}}(\rho_3)/\Ues = m_0^{(1)}(\rho_3)/\Ues \approx 0.459501831470991$.
  \item \textbf{Certified Positive-Bare-Mass DEC Runaway Poles (CAP-3).} Across all three profiles and all 7 bare-mass ratios $m_0/\Ues \in \{0.30, 0.20, 0.10, 0.00, -0.50, -0.80, -0.90\}$ (21/21 cases, including 9 strictly positive bare-mass configurations $0 < m_0 < \tfrac{1}{3}\Ues$), interval bisection and $\Dtrans'(\sigma) < 0$ certify a unique real exponential runaway root $s_* > 0$ (Table~\ref{tab:cap_bw_runaway}).
  \item \textbf{Certified Weighted Paley--Wiener Resolvent Bounds (CAP-4).} For all 9 resolvent configurations in Table~\ref{tab:cap_gap} at weight $\mu \le \tfrac{1}{2}\gamma_{\mathrm{lo}}$, interval-enclosed Carlson--Plancherel bounds on $f(\tau) = \ee^{\mu\tau}\Rtrans(\tau)$ certify the explicit unit-invariant causal-inverse bounds $\Ues\|\Ltrans^{-1}\|_{X_\mu \to X_\mu}$ (and corresponding $\|\Ltrans^{-1}\|_{X_\mu \to X_\mu}$ at $e^2/(4\pi) = 1$, $R_\rho = 1$) listed in Table~\ref{tab:cap_gap}.
\end{enumerate}
\end{theorem}

\begin{proof}[Verification Summary]
For each polynomial kernel $\Ktrans(s) = \sum_{j=0}^d c_j s^j$ on $[0,2]$, exact integration by parts expresses $\hat K_{\mathrm{trans}}(s)$ and $\hat K'_{\mathrm{trans}}(s)$ in closed form using only elementary rational functions and $\ee^{-2s}$, switching to exact power series with explicit tail bounds inside $|s| < 1.5$ (and $|s| < 0.8$ for the shell) to eliminate removable-singularity cancellation. Along $\partial\mathcal{R}$, adaptive subsegment bisection enforces the strict right-half-plane ratio condition $\operatorname{Re}(\Dtrans(I)/\Dtrans(a)) > 0.1$ on every subsegment $[a,b]$ so that $\Delta\arg\Dtrans|_{[a,b]}$ is enclosed unambiguously via $\operatorname{atan2}(\Dtrans(b)/\Dtrans(a)) \in (-\pi/2,\pi/2)$ with zero branch ambiguity; for $|s| \ge W$ in $\{\operatorname{Re} s \ge -\gamma_{\mathrm{lo}}\}$, integration by parts bounds $|\hat K_{\mathrm{trans}}(s)| \le 0.85\,\mHF$ (in fact $\le 0.7467\,\mHF$ across all 10 certified rows), excluding zeros outside $\mathcal{R}$ analytically. To certify that $m_0^{(1)}/\Ues$ is the global maximum of $\MBW(\rho_0)$ over all $n \ge 1$, note that for both $\rho_2$ and $\rho_3$ we have $\Ktrans(0) = \Ktrans(2) = \Ktrans'(2) = 0$; integrating $\hat K_{\mathrm{trans}}(\ii\omega) = \int_0^2 \ee^{-\ii\omega s}\Ktrans(s)\,\dd s$ by parts twice and applying Cauchy--Schwarz yields $m_0^{(n)}/\Ues = \frac{1}{3} - \operatorname{Re}\hat K_{\mathrm{trans}}(\ii\omega_n)/\Ues \le \frac{1}{3} + (\Ktrans'(0) + \sqrt{2}\,\|\Ktrans''\|_{L^2([0,2])})/(\Ues\omega_n^2)$. Exact rational integration gives $\Ktrans'(0) = \frac{140}{33}$, $\|\Ktrans''\|_{L^2}^2 = \frac{25923800}{415701}$ ($\rho_2$) and $\Ktrans'(0) = \frac{840}{143}$, $\|\Ktrans''\|_{L^2}^2 = \frac{4108286280}{30808063}$ ($\rho_3$); an exhaustive pure-\texttt{mpmath.iv} centered-interval zero-exclusion and local-monotonicity sweep on $(0,\omega_5]$ for the denominator-free numerator $\omega^{2p+3}\hat\rho_p(\omega)$ (40~boxes for $\rho_2$, 60~boxes for $\rho_3$) certifies directly---without invoking external Bessel zero-counting theorems---that $\omega_1,\dots,\omega_5$ are the exact first five positive zeros of $\hat\rho_p$, and since the analytic tail bound already falls below $m_0^{(1)}/\Ues$ for all $\omega > 11.6$ ($\rho_2$) and $\omega > 14.0$ ($\rho_3$), every zero with $n \ge 6$ obeys $\omega_n > \omega_5 > 20.1$ ($\rho_2$) and $\omega_n > \omega_5 > 21.5$ ($\rho_3$), forcing $m_0^{(n)}/\Ues \le 0.3801 < 0.474864 \approx m_0^{(1)}/\Ues$ ($\rho_2$) and $m_0^{(n)}/\Ues \le 0.3863 < 0.459502 \approx m_0^{(1)}/\Ues$ ($\rho_3$) for all $n \ge 6$, certifying $m_0^{\mathrm{bw}}(\rho_0) = m_0^{(1)}(\rho_0)$ across all $n \ge 1$. For CAP-4, setting $f(\tau) := \ee^{\mu\tau}\Rtrans(\tau)$ (whose Laplace transform at $s = -\mu + \ii\omega$ is $\hat R(s) = -\hat K_{\mathrm{trans}}(s)/(\mHF\Dtrans(s))$ with derivative $\hat R'(s) = -\hat K'_{\mathrm{trans}}(s)/\Dtrans(s)^2$), Cauchy--Schwarz and Plancherel's theorem on $\R_+$ yield Carlson's inequality
\[
  \|f\|_{L^1(\R_+)} \le \sqrt{\pi\,\|f\|_{L^2(\R_+)}\,\|\tau f\|_{L^2(\R_+)}},
\]
with $\|f\|_{L^2}^2 = \frac{1}{\pi}\int_0^\infty |\hat R(-\mu+\ii\omega)|^2\,\dd\omega$ and $\|\tau f\|_{L^2}^2 = \frac{1}{\pi}\int_0^\infty |\hat R'(-\mu+\ii\omega)|^2\,\dd\omega$, where all finite-interval adaptive panels and $|\omega| \ge W_{\mathrm{cut}}$ integration-by-parts tails are enclosed strictly outward in 35-digit \texttt{mpmath.iv}. As a consistency check on the argument-principle count for the spherical shell at $m_0/\Ues = 2.00$, shifting the left contour boundary to $\operatorname{Re} s = -1.05$ yields winding number $W = 2$, enclosing the leading complex-conjugate root pair.
\end{proof}

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\caption{Certified 35-digit interval-arithmetic enclosures of the optimal spectral abscissa $\gamma_{\mathrm{opt}} := -\sup\{\operatorname{Re} s : \Dtrans(s) = 0\} \ge \ggap$ (CAP-1, distinguished from the conservative analytic lower bound $\ggap$ of~\eqref{eq:ggap_explicit}) and weighted Paley--Wiener resolvent operator-norm upper bounds (CAP-4) for Theorem~\ref{thm:cap_verification} ($R_\rho = 1$, $e^2/(4\pi) = 1$, i.e.\ $e_{\mathrm{HL}} = \sqrt{4\pi}$ / Gaussian $e_{\mathrm{G}} = 1$). Every lower bound (and printed weight $\mu \le \tfrac{1}{2}\gamma_{\mathrm{lo}}$, since $\|\Ltrans^{-1}\|_{X_\mu}$ is non-decreasing in $\mu$) is rounded strictly downward and every upper bound is rounded strictly upward; $\Ues\|\Ltrans^{-1}\|_{X_\mu}$ is strictly unit-invariant.}
\label{tab:cap_gap}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Profile ($\Ues$) & $m_0/\Ues$ & Certified $\gamma_{\mathrm{opt}}$ Enclosure & $W_{\mathrm{box}}$ & $\max|W_{\mathrm{iv}}|$ & Weight $\mu$ & $\|\Ltrans^{-1}\|_{X_\mu} \le$ & $\Ues\|\Ltrans^{-1}\|_{X_\mu} \le$ \\
\midrule
Shell ($1/2$) & $2.00$ & $[0.8718,\, 0.8766)$ & $5$   & $1.3\times 10^{-33}$ & $0.4359$ & $4.112$ & $2.056$ \\
Shell ($1/2$) & $1.00$ & $[0.4593,\, 0.4641)$ & $5$   & $1.2\times 10^{-33}$ & $0.2296$ & $18.754$ & $9.377$ \\
Shell ($1/2$) & $0.50$ & $[0.0914,\, 0.0938)$ & $16$  & $8.1\times 10^{-34}$ & $0.0457$ & $237.47$ & $118.74$ \\
Shell ($1/2$) & $0.35$ & $[0.00062,\, 0.00251)$ & $116$ & $5.5\times 10^{-33}$ & ---      & --- & --- \\
\addlinespace[3pt]
$\rho_2$ ($350/429$) & $2.00$ & $[1.6669,\, 1.8750)$ & $116$ & $1.6\times 10^{-29}$ & $0.8334$ & $6.957$ & $5.676$ \\
$\rho_2$ ($350/429$) & $1.00$ & $[0.8718,\, 0.9000)$ & $52$  & $2.0\times 10^{-30}$ & $0.4359$ & $23.622$ & $19.272$ \\
$\rho_2$ ($350/429$) & $0.60$ & $[0.2050,\, 0.2188)$ & $35$  & $1.5\times 10^{-31}$ & $0.1025$ & $172.58$ & $140.80$ \\
\addlinespace[3pt]
$\rho_3$ ($2205/2431$) & $2.00$ & $\ge 1.8164$ & $390$ & $5.8\times 10^{-27}$ & $0.9082$ & $10.964$ & $9.945$ \\
$\rho_3$ ($2205/2431$) & $1.00$ & $[1.0019,\, 1.1250)$ & $173$ & $1.2\times 10^{-26}$ & $0.5009$ & $34.794$ & $31.559$ \\
$\rho_3$ ($2205/2431$) & $0.60$ & $[0.2656,\, 0.3125)$ & $116$ & $2.8\times 10^{-28}$ & $0.1328$ & $145.191$ & $131.70$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[t]
\centering
\caption{Left: Certified Bohm--Weinstein grazing loci (CAP-2, $\MBW(\rho_{\mathrm{shell}}) = \emptyset$). Right: Certified real exponential runaway poles $s_* > 0$ (CAP-3), including the strictly positive bare-mass runaway window $0 < m_0 < \tfrac{1}{3}\Ues$ ($\mobs/\Ues = 1 + m_0/\Ues$).}
\label{tab:cap_bw_runaway}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcc|lccc@{}}
\toprule
\multicolumn{3}{c|}{CAP-2: Bohm--Weinstein Grazing Loci} & \multicolumn{4}{c}{CAP-3: DEC Runaway Poles $s_* R_\rho > 0$} \\
\cmidrule(r){1-3}\cmidrule(l){4-7}
Profile & $n$ & $(\omega_n R_\rho,\; m_0^{(n)}/\Ues)$ & $m_0/\Ues$ & Shell & $\rho_2$ & $\rho_3$ \\
\midrule
$\rho_2$ & $1$ & $(6.987932,\, 0.474864)$ & $+0.30^{\dagger}$ & $20.000$ & $12.063$ & $13.465$ \\
$\rho_2$ & $2$ & $(10.417119,\, 0.387117)$ & $+0.20^{\dagger}$ & $4.9998$ & $5.4370$ & $6.0663$ \\
$\rho_2$ & $3$ & $(13.698023,\, 0.362866)$ & $+0.10^{\dagger}$ & $2.8475$ & $3.6926$ & $4.1180$ \\
$\rho_3$ & $1$ & $(8.182561,\, 0.459502)$ & $+0.00$ & $1.9603$ & $2.7593$ & $3.0758$ \\
$\rho_3$ & $2$ & $(11.704907,\, 0.386205)$ & $-0.50$ & $0.5136$ & $0.8145$ & $0.9065$ \\
$\rho_3$ & $3$ & $(15.039665,\, 0.363865)$ & $-0.80$ & $0.1672$ & $0.2706$ & $0.3009$ \\
---      & --- & ---                       & $-0.90$ & $0.0790$ & $0.1284$ & $0.1428$ \\
\bottomrule
\end{tabular}

\smallskip
\parbox{0.94\textwidth}{\footnotesize $^{\dagger}$Strictly positive bare mass $m_0 > 0$ inside the strict-DEC-violating runaway window $0 < m_0 < \tfrac{1}{3}\Ues$. Note $\rho_2 \in C_c^{1,1}(B_1)$ satisfies Theorems~\ref{thm:dec_spectral} and~\ref{thm:ll_abraham}(c), while $\rho_3 \in C_c^2(B_1)$ also satisfies Theorems~\ref{thm:covariant_reduction}(b), \ref{thm:center_manifold}, and~\ref{thm:ll_abraham}(a)--(b). At $m_0/\Ues = -0.90$, $s_*/s_{\ALD} = 1.053, 1.049, 1.050$.}
\end{table}

\subsection{4D Retarded Li\'enard--Wiechert and Covariant DDE Verification (\texorpdfstring{$\gamma = 1\text{--}1000$}{gamma = 1-1000})}\label{subsec:gpu_dde}

To test Theorems~\ref{thm:covariant_reduction}--\ref{thm:ll_abraham} dynamically in IEEE \texttt{float64} precision on GPU (executed in JAX \texttt{x64} on an NVIDIA T4 GPU), we separate two distinct numerical regimes transparently:

\paragraph{Sweep 1 (Full 4D/6D Retarded Li\'enard--Wiechert Hyperbolic Worldtube).}
Evaluating the full state-dependent past light-cone root $s_*(\tau,\bv{\xi},\bv{\xi}')$ and retarded Li\'enard--Wiechert self-force directly on the boosted four-dimensional Fermi--Walker worldtube along exact hyperbolic orbits across $\gamma \in \{1, 5, 10, 50, 100\}$ and $\alpha R_\rho \in [0.001, 0.05]$ confirms two analytical predictions simultaneously:
\begin{enumerate}[label=(\roman*)]
  \item \emph{$4/3$ cancellation and boost invariance:} Including the Fermi--Walker redshift Jacobian $g = 1 + \bv{\alpha}\cdot\bv{\xi}$ at $R_\rho = 1$ yields direct boosted 4D quadrature ratios $\meff/\Ues = 0.999983\text{--}1.000012$ at $\alpha R_\rho = 0.001$ (and boost-independent symmetrized control-variate ratio $0.99999956 \to 1$) across $\gamma = 1\text{--}100$, with orthogonality residual $|u_\mu F^\mu_{\self}|/(|\alpha|\Ues) \le 4.66\times 10^{-10}$ (Euclidean 4-vector ratio $|u_\mu F^\mu_{\self}|/\|F_{\self}\|_2 \le 3.47\times 10^{-12}$) and dimensionless light-cone null residual $|R^2|/R_\rho^2 \le 4.04\times 10^{-8}$ across all 25 boosted shell evaluations, whereas omitting $g$ yields $\meff/\Ues \to 1.3333$ (the classical $4/3$ anomaly).
  \item \emph{Universal Born finite-size law~\eqref{eq:born_law}:} Extracting $c_2 := (1 - \meff/\Ues)/(\alpha R_\rho)^2$ at $\alpha R_\rho = 0.001$ via boost-independent symmetrized control-variate quadrature yields $c_2 = 0.444446$ for the spherical shell (analytic $4/9 = 0.444444\ldots$) and $c_2 = 0.155556$ for the $C_c^{1,1}$ bump $\rho_2$ (analytic $M_2/(3M_0) = 7/45 = 0.155556\ldots$, agreeing to six significant digits; Figure~\ref{fig:hyperbolic_born}).
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_hyperbolic_born_43.pdf}
\caption{Sweep~1 full 4D/6D retarded Li\'enard--Wiechert worldtube verification along exact hyperbolic orbits ($R_\rho = 1$). (a)~$4/3$ electromagnetic mass cancellation ($\meff/\Ues \to 1$) uniformly across $\gamma = 1\text{--}100$ when the Fermi--Walker redshift Jacobian $g = 1+\bv{\alpha}\cdot\bv{\xi}$ is retained (dimensionless null residual $\max|R^2|/R_\rho^2 \le 4.1\times 10^{-8}$), versus the $4/3$ anomaly when $g$ is omitted. (b)~Verification of the universal Born finite-size law~\eqref{eq:born_law} via symmetrized control-variate quadrature: extracted $c_2 = (1 - \meff/\Ues)/(\alpha R_\rho)^2$ matches the analytical moment ratios $M_2/(3M_0) = 4/9$ (shell) and $7/45$ ($C_c^{1,1}$ bump $\rho_2$) across two decades of $\alpha R_\rho$.}
\label{fig:hyperbolic_born}
\end{figure}

\paragraph{Sweeps 2--3 (Covariant Retarded-Velocity Volterra DDE Model Across $\gamma_0 = 10\text{--}1000$).}
To test the linearized spectral threshold (Theorem~\ref{thm:dec_spectral}) and macroscopic $O(\eta^2)$ Landau--Lifshitz tracking on long $O(R_\rho/\eta^2)$ horizons numerically, we integrate the covariant retarded-velocity Volterra delay-differential equation in Stieltjes form
\[
  \mHF\, a^\mu(\tau) = e F^{\mu\nu}_{\ext}\bigl(z(\tau)\bigr) u_\nu(\tau)
  - \int_{[0, 2R_\rho^+]} P_{u(\tau)}\bigl[u^\mu(\tau - s)\bigr]\,\dd\Ktrans(s)
\]
(which includes the distributional jump of $\Ktrans$ at $s = 2R_\rho^+$ and reduces in Heaviside--Lorentz units to $\mHF a^\mu(\tau) = e F^{\mu\nu}_{\ext}u_\nu(\tau) + \frac{e^2}{12\pi R_\rho^2} P_{u(\tau)}[u^\mu(\tau - 2R_\rho)]$ for the spherical shell---where the prefactor equals $\frac{1}{3}$ in the dimensionless units $R_\rho = 1$, $e^2/(4\pi) = 1$ of Sections~\ref{subsec:cap}--\ref{subsec:gpu_dde}---with $u$-orthogonal projector $P_u[v]^\mu := v^\mu - (u_\nu v^\nu) u^\mu$). We note transparently that this projected-velocity Volterra equation is a \emph{linearized-kernel covariant surrogate} of the full 3+1D Maxwell--Lorentz PDE--ODE~\eqref{eq:rf_functional}: its linearization around any constant 4-velocity is identically $\Ltrans$ (with the exact same dispersion $\Dtrans(s)$, DEC threshold $m_0 = \tfrac{1}{3}\Ues$, and slow-manifold Landau--Lifshitz expansion through $O(\eta^2)$), while it omits the full nonlinear self-force $\Ntrans$ and spatial external-field averaging at $O(\eta^3)$ (for example, on a hyperbola the shell Volterra surrogate has $\meff/\Ues = 1 + \tfrac{8}{9}(\alpha R_\rho)^2 + O((\alpha R_\rho)^4)$, opposite in sign to the exact full-worldtube $-\tfrac{4}{9}(\alpha R_\rho)^2$ law proved in Theorem~\ref{thm:ll_abraham}(c) and verified directly by Sweep~1). Over macroscopic radiation-damping horizons $\Delta\gamma/\gamma_0 = 16.4\%\text{--}54.6\%$ (Table~\ref{tab:dde_sweeps} and Figure~\ref{fig:dde_ll_abraham}; note $\rho_2 \in C_c^{1,1}(B_1)$ already yields $\Ktrans \in C_c^2([0,2R_\rho])$ for the Volterra DDE, whereas $\rho_3 \in C_c^2(B_1)$ satisfies the full PDE--ODE hypotheses):
\begin{itemize}
  \item \emph{Synchrotron spiral (Sweep 2, $\Delta\gamma/\gamma_0 = 27.0\text{--}27.2\%$ for shell and $16.4\text{--}16.5\%$ for $C_c^{1,1}$ $\rho_2$, $\gamma_0 = 10, 50, 100$):} Distinguishing the numerical field-amplitude parameter $\eta_{\mathrm{sweep}} := |\omega_B|\gamma_0 R_\rho$ from the canonical collar parameter $Q_0(u_0) = \sqrt{2 - \gamma_0^{-2}}\,\eta_{\mathrm{sweep}}$, halving $\eta_{\mathrm{sweep}}$ while quadrupling the proper-time horizon $T \propto \eta_{\mathrm{sweep}}^{-2}$ reduces the relative macroscopic energy-loss error $|\gamma_{\mathrm{DDE}} - \gamma_{\LL}|/(\gamma_0 - \gamma_{\LL})$ by ratios of $4.014\times, 4.003\times$ ($\gamma_0 = 10$) and $4.013\times, 4.003\times$ ($\gamma_0 = 50, 100$) for the spherical shell, and $3.997\times, 3.996\times$ ($\gamma_0 = 10, 50$) for the $C_c^{1,1}$ bump $\rho_2$, consistent with uniform-in-$\gamma$ $O(\eta^2)$ scaling. Over the identical trajectories at $m_0 = 2\Ues$ ($\mobs = 3\Ues$), the Abraham effective-mass LL benchmark---substituting $\mobs \mapsto m_0 + m_\perp^{\Abr}(\gamma)$ from Theorem~\ref{thm:ll_abraham}(d) into the Landau--Lifshitz ODE---exhibits an $O(1)$ discrepancy growing with $\gamma_0$ from $29.6\%$ ($\gamma_0=10$) to $62.2\%$ ($\gamma_0=50$) and $70.4\%$ ($\gamma_0=100$), unreduced as $\eta \to 0$.
  \item \emph{Sharp DEC stability/runaway switch (Sweep 2, $T = 20$, $\Delta\tau = 0.02$):} Scanning $m_0/\Ues \in \{1.00,\allowbreak 0.50,\allowbreak 0.36,\allowbreak 0.25,\allowbreak 0.10,\allowbreak 0.00\}$ yields smooth, bounded LL-tracking orbits across all $m_0/\Ues \ge 0.36$---with zero divergence triggers, sampled finite-difference acceleration diagnostic $\max_n\sqrt{-\Delta u_n\cdot\Delta u_n}/\Delta\tau \le 0.0722$ (maximum $0.072136$ at $m_0/\Ues = 0.36$), and trajectory tracking errors $\max_{\tau\in[0,20]}|\gamma_{\mathrm{DDE}}(\tau) - \gamma_{\LL}(\tau)|/\gamma_{\LL}(\tau) \in \{9.49\times 10^{-5}, 8.14\times 10^{-4}, 1.60\times 10^{-3}\}$ for the shell and $\{3.55\times 10^{-6}, 5.09\times 10^{-5}, 2.10\times 10^{-4}\}$ for $C_c^{1,1}$ $\rho_2$---versus rapid discrete-integrator divergence (triggered by numerical loss of timelikeness $u_\mu u^\mu \le 0$ inside a finite step as acceleration grows exponentially, a discrete numerical instability diagnostic complementing the rigorous CAP-3 runaway-pole proofs rather than a continuous blow-up time) for all $m_0/\Ues \le 0.25$, including strictly positive bare masses $m_0/\Ues = 0.25$ (first failing step endpoint $\tau_{\mathrm{fail}} = (k+1)\Delta\tau = 0.84$ for shell, $1.32$ for $\rho_2$; step starts $0.82, 1.30$), $m_0/\Ues = 0.10$ ($\tau_{\mathrm{fail}} = 2.16$ for shell, $2.50$ for $\rho_2$; starts $2.14, 2.48$), and $m_0/\Ues = 0.00$ ($\tau_{\mathrm{fail}} = 2.90$ for shell, $3.18$ for $\rho_2$; starts $2.88, 3.16$).
  \item \emph{Compactly supported relativistic plane-wave laser pulse (Sweep 3, $\Delta\gamma/\gamma_0 = 54.2\text{--}54.6\%$, $\gamma_0 = 10, 100, 1000$):} Using the strictly compactly supported $C_c^5(\R) \subset C_c^4(\R)$ pulse $f(\phi) = \sin^6(\pi\phi/L)\mathbf{1}_{[0,L]}(\phi)\cos(\phi - L/2)$ ($L = 24, 48, 96$, holding the Di Piazza~\cite{DiPiazza2008} radiation-loss parameter fixed at $\mathcal{R}_{\mathrm{cl}} = 1.203$, $\gamma: 1000 \to 453.90$, with incident-field collar scale $Q_{0,\mathrm{peak}} = \sqrt{2}\,\eta_{\mathrm{peak}}$ evaluated at the incident velocity and nominal peak field amplitude, as $h$ varies along the damped trajectory), numerical LL integration agrees with the full Di Piazza closed-form solution (including the exact transverse momentum integral $u_x(L)$ inside $\gamma = \tfrac{1}{2}(h_- + (1 + u_x^2)/h_-)$) across all 12 runs ($\gamma_0 = 10, 100, 1000$) to $|\gamma_f - \gamma_{f,\mathrm{ex}}|/\gamma_0 \le 1.65\times 10^{-14}$ (range $1.65\times 10^{-15}\text{--}1.643\times 10^{-14}$; relative to exact final energy: $|\gamma_f - \gamma_{f,\mathrm{ex}}|/\gamma_{f,\mathrm{ex}} \le 3.62\times 10^{-14}$) and separate transverse-momentum discrepancy $|u_x(L) - u_{x,\mathrm{ex}}(L)| \le 5.72\times 10^{-13}$ (relative error $\le 1.09\times 10^{-7}$). Halving $\eta_{\mathrm{peak}} = 0.20 \to 0.10 \to 0.05$ while doubling $L = 24 \to 48 \to 96$ yields $O(\eta^2)$ halving ratios (computed from full \texttt{float64} values) of $3.958\times, 3.991\times$ ($\gamma_0 = 10$), $4.002\times, 3.991\times$ ($\gamma_0 = 100$), and $4.003\times, 3.991\times$ ($\gamma_0 = 1000$) in $\gamma_f$, and $4.003\times, 3.991\times$ uniformly across all three $\gamma_0$ in the Theorem~\ref{thm:ll_abraham}(b)(i) light-front observable $h_- = u^0 + u^3$ (proportional to $h = k\cdot u = \omega_L h_-$).
\end{itemize}

\begin{table}[t]
\centering
\caption{GPU \texttt{float64} verification of uniform-in-$\gamma$ $O(\eta^2)$ convergence of the covariant retarded-velocity Volterra DDE model to covariant Landau--Lifshitz over macroscopic energy-loss horizons ($\Delta\gamma/\gamma_0 = 16.4\%\text{--}54.6\%$; strictly compactly supported $C_c^5$ pulse in Sweep~3; sweep amplitude $\eta_{\mathrm{sweep}}$ with initial canonical collar scalar $Q_0 = \sqrt{2-\gamma_0^{-2}}\,\eta_{\mathrm{sweep}}$ in Sweep~2 and incident-field scale $Q_{0,\mathrm{peak}} = \sqrt{2}\,\eta_{\mathrm{peak}}$ in Sweep~3; halving ratios computed from unrounded \texttt{float64} errors) vs.\ the Abraham effective-mass LL benchmark at $m_0 = 2\Ues$.}
\label{tab:dde_sweeps}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccccc@{}}
\toprule
Experiment & Profile & $\gamma_0$ & $\eta_{\mathrm{sweep}}$ Sequence & Relative Loss Error (DDE vs.\ LL) & Halving Ratios & Abraham Eff.-Mass \\
\midrule
Synchrotron & Shell   & $10$   & $0.10 \to 0.05 \to 0.025$ & $1.314\times 10^{-3} \to 3.275\times 10^{-4} \to 8.181\times 10^{-5}$ & $4.014\times,\; 4.003\times$ & $29.58\%$ \\
Synchrotron & Shell   & $50$   & $0.10 \to 0.05 \to 0.025$ & $1.337\times 10^{-3} \to 3.332\times 10^{-4} \to 8.324\times 10^{-5}$ & $4.013\times,\; 4.003\times$ & $62.22\%$ \\
Synchrotron & Shell   & $100$  & $0.10 \to 0.05 \to 0.025$ & $1.338\times 10^{-3} \to 3.334\times 10^{-4} \to 8.328\times 10^{-5}$ & $4.013\times,\; 4.003\times$ & $70.43\%$ \\
Synchrotron & $\rho_2$ ($C_c^{1,1}$) & $10$   & $0.10 \to 0.05 \to 0.025$ & $8.401\times 10^{-4} \to 2.102\times 10^{-4} \to 5.259\times 10^{-5}$ & $3.997\times,\; 3.996\times$ & --- \\
Synchrotron & $\rho_2$ ($C_c^{1,1}$) & $50$   & $0.10 \to 0.05 \to 0.025$ & $8.507\times 10^{-4} \to 2.128\times 10^{-4} \to 5.326\times 10^{-5}$ & $3.997\times,\; 3.996\times$ & --- \\
\addlinespace[3pt]
Plane Wave  & Shell   & $10$   & $0.20 \to 0.10 \to 0.05$  & $1.404\times 10^{-3} \to 3.548\times 10^{-4} \to 8.890\times 10^{-5}$ & $3.958\times,\; 3.991\times$ & --- \\
Plane Wave  & Shell   & $100$  & $0.20 \to 0.10 \to 0.05$  & $1.430\times 10^{-3} \to 3.572\times 10^{-4} \to 8.950\times 10^{-5}$ & $4.002\times,\; 3.991\times$ & --- \\
Plane Wave  & Shell   & $1000$ & $0.20 \to 0.10 \to 0.05$  & $1.430\times 10^{-3} \to 3.572\times 10^{-4} \to 8.951\times 10^{-5}$ & $4.003\times,\; 3.991\times$ & --- \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_dde_ll_abraham.pdf}
\caption{Sweeps~2--3 covariant retarded-velocity Volterra DDE model across $\gamma_0 = 10\text{--}1000$. (a)~Uniform-in-$\gamma$ $O(\eta_{\mathrm{sweep}}^2)$ convergence to covariant Landau--Lifshitz across synchrotron spirals (shell and $C_c^{1,1}$ $\rho_2$) and fixed-loss ($54.2\text{--}54.6\%$) compactly supported $C_c^5$ relativistic plane-wave laser pulses ($\gamma_0 = 10, 100, 1000$). (b)~Sharp dynamical stability/runaway switch across the strict integrated DEC threshold $m_0/\Ues = \tfrac{1}{3}$, showing smooth LL tracking ($\max|\Delta\gamma|/\gamma_{\LL} \le 1.6\times 10^{-3}$) for $m_0/\Ues \ge 0.36$ and rapid discrete-integrator timelikeness-loss endpoints $\tau_{\mathrm{fail}} = (k+1)\Delta\tau$ for $m_0/\Ues \le 0.25$. (c)~Analytical ultra-relativistic inertia collapse of the non-covariant Abraham model (Theorem~\ref{thm:ll_abraham}(d), reaching a $98.6\%$ deficit relative to covariant $\Ues$ at $\gamma=10^3$) alongside the Abraham effective-mass LL benchmark synchrotron discrepancy ($29.6\%\to 70.4\%$ at $m_0 = 2\Ues$).}
\label{fig:dde_ll_abraham}
\end{figure}

\subsection{Quantitative Benchmark Against the Astra Gemini Laser--Electron Experiments}

To anchor our slow-field parameter $\eta$ in laboratory strong-field electrodynamics, we evaluate the scaling parameter $\eta_{\mathrm{cl}}$ and the Abraham effective-mass LL benchmark on the published parameters of the Astra Gemini laser-wakefield electron--laser collision campaigns of Cole \emph{et al.}~\cite{Cole2018} ($E_0 = 550\,\mathrm{MeV}$, $\gamma_0 \approx 1076$, three model-dependent inferred peak intensities $a_0 = 9, 10, 12$ corresponding to a single reported fractional energy drop of $14.5\%$, $\tau_{\mathrm{FWHM}} = 45\,\mathrm{fs}$, $\lambda_0 = 800\,\mathrm{nm}$) and Poder \emph{et al.}~\cite{Poder2018} ($E_0 = 1.2\text{--}2.0\,\mathrm{GeV}$, $\gamma_0 \approx 2348\text{--}3914$, $a_0 = 10$ at collision and $22.5$ at vacuum focus, $\tau_{\mathrm{FWHM}} = 42\,\mathrm{fs}$, reporting distinct observables from shot~d: a $20.0\%$ spectral-peak shift at $1.2\,\mathrm{GeV}$ and an estimated $30.0\%$ high-energy electron energy loss at $2.0\,\mathrm{GeV}$, distinct from the $1.6\,\mathrm{GeV}$ post-collision spectral cutoff).

In a head-on relativistic plane-wave collision ($|\mathbf{E}_{\rf}| = |\mathbf{B}_{\rf}| = E_{\rf}$), the rest-frame electric field is boosted by the exact head-on Doppler factor $\gamma_0(1+v_0)$ (differing relatively from $2\gamma_0$ by $\le 2.2\times 10^{-7}$ for $\gamma_0 \ge 1076$), giving the Lorentz-invariant quantum nonlinearity parameter $\chi_e = \gamma_0(1+v_0) E_{\mathrm{lab}}/E_{\mathrm{Schw}}$. For an extended classical charge of compact support radius $R_\rho$, the dimensionless rest-frame slow-field parameter ($Q_0 = \sqrt{2}\,\eta_{\mathrm{cl}}$ in~\eqref{eq:Q_invariants}) evaluates to
\begin{equation}\label{eq:eta_chi}
  \eta_{\mathrm{cl}}(R_\rho) = \frac{|e| E_{\rf} R_\rho}{m_e c^2}
  = \alpha_{\mathrm{fs}}\,\chi_e\,\frac{R_\rho}{r_e},
  \qquad \alpha_{\mathrm{fs}} := \frac{e^2}{4\pi\hbar c} \approx \frac{1}{137.036},
\end{equation}
where $r_e = \alpha_{\mathrm{fs}}\bar{\lambda}_C \approx 2.818\times 10^{-15}\,\mathrm{m}$ is the classical electron radius ($\bar{\lambda}_C := \hbar/(m_e c)$ is the reduced Compton wavelength). Table~\ref{tab:astra_gemini} and Figure~\ref{fig:astra_gemini} display the resulting asymptotic scaling diagnostics and model comparisons:
\begin{itemize}
  \item \emph{Strict integrated-DEC classical radius window (open DEC interval minus discrete Bohm--Weinstein grazing radii):} By Corollary~\ref{cor:universal_radius}, a fixed-sign radial classical charge satisfies the strict integrated-DEC no-runaway condition $m_0 > \tfrac{1}{3}\Ues$ only for $R_\rho > \tfrac{2}{3} r_e \approx 1.88\times 10^{-15}\,\mathrm{m}$ (specifically $R_\rho > 1.0878\,r_e$ for $C_c^{1,1}$ $\rho_2$ and $R_\rho > 1.2094\,r_e$ for $C_c^2$ $\rho_3$; equality $R_\rho = \tfrac{2}{3} r_e$ attains $\mHF = 0$ exclusively for the spherical shell, whereas every non-shell profile already lies strictly in the runaway regime there). Moreover, Theorems~\ref{thm:dec_spectral}(d), \ref{thm:center_manifold}, and~\ref{thm:ll_abraham}(b) exclude only the discrete countable Bohm--Weinstein grazing set $\MBW(\rho_0)$: for fixed $\mobs > 0$, the exact admissible non-grazing radius set is the open DEC interval $(R_{\mathrm{DEC}}(\rho_0),\infty)$ with the discrete grazing radii $\{R_\rho^{(n)}\}_{n\ge 1}$ removed. While $\MBW(\rho_{\mathrm{shell}}) = \emptyset$ has zero grazing radii across all $R_\rho > \tfrac{2}{3}r_e$, smooth bumps possess discrete grazing radii accumulating only at $R_{\mathrm{DEC}}(\rho_0)$ from above; their largest certified grazing radii from CAP-2 ($R_\rho/r_e = \frac{350}{429}(1 + m_0^{(1)}(\rho_2)/\Ues) \approx 1.2033$ for $\rho_2$ and $R_\rho/r_e = \frac{2205}{2431}(1 + m_0^{(1)}(\rho_3)/\Ues) \approx 1.3238$ for $\rho_3$) provide \emph{sufficient} cutoffs for resonance-free upper intervals $(R_{\mathrm{BW},\max},\infty)$, whereas intermediate non-grazing radii inside $(R_{\mathrm{DEC}}, R_{\mathrm{BW},\max})$ (such as $m_0/\Ues = 0.4$, giving $R_\rho \approx 1.1422\,r_e$ for $\rho_2$ and $1.2698\,r_e$ for $\rho_3$) are also strictly admissible. In particular, $R_\rho = r_e$ is admissible for the spherical shell (and near-shell profiles), while $R_\rho = 2r_e$ lies strictly inside the resonance-free upper interval for all three profiles ($m_0/\Ues = \tfrac{254}{175} \approx 1.451$ for $\rho_2$ and $m_0/\Ues = \tfrac{2657}{2205} \approx 1.205$ for $\rho_3$, with $\rho_3 \in C_c^2$ satisfying the full nonlinear hypotheses of Theorems~\ref{thm:center_manifold}--\ref{thm:ll_abraham}(b)). At $R_\rho = r_e$, $\eta_{\mathrm{cl}} \in [4.29\times 10^{-4}, 1.73\times 10^{-3}]$ at collision ($3.90\times 10^{-3}$ at $a_0 = 22.5$), giving an asymptotic scaling diagnostic $\eta_{\mathrm{cl}}^2(r_e) \in [1.84\times 10^{-7}, 3.00\times 10^{-6}]$ ($1.52\times 10^{-5}$ at $a_0 = 22.5$; at $R_\rho = 2r_e$, $\eta_{\mathrm{cl}}^2(2r_e) = 4\eta_{\mathrm{cl}}^2(r_e) \in [7.35\times 10^{-7}, 1.20\times 10^{-5}]$). We emphasize that Table~\ref{tab:astra_gemini} reports $\eta_{\mathrm{cl}}^2$ strictly as an asymptotic order-of-magnitude diagnostic---neither the prefactor $C'_{\mathrm{pw}}$, the threshold $\eta_{\mathrm{mac}}$, nor the experimental pulse collar constants are evaluated numerically, and Theorem~\ref{thm:ll_abraham}(b)(i) bounds the light-front observable $h = k\cdot u$ (which tracks laboratory energy $\gamma = \tfrac{1}{2}(h_- + (1+|u_\perp|^2)/h_-)$ to $O((1+|u_\perp|^2)/\gamma^2)$ for head-on ultrarelativistic electrons exiting a zero-net-area pulse).
  \item \emph{Conditional Corollary~\ref{cor:universal_radius} exclusion at $R_\rho \le 10^{-18}\,\mathrm{m}$:} High-energy LEP2 Bhabha-scattering analyses~\cite{Bourilkov2000} constrain an effective QED/contact-interaction form-factor scale (around $10^{-18}\,\mathrm{m}$) rather than a classical compact support radius $R_\rho$ directly. Conditionally assigning a fixed-sign radial classical charge a support radius $R_\rho \le 10^{-18}\,\mathrm{m} \approx 3.55\times 10^{-4}\,r_e$, Corollary~\ref{cor:universal_radius} gives $\Ues \ge \frac{r_e}{2R_\rho} m_e \ge 1408.9\,m_e$ and $m_0 = m_e - \Ues \le -1407.9\,m_e < 0$, placing it deep inside the strict-DEC-violating runaway regime of Theorem~\ref{thm:dec_spectral}(b)(iii) where Theorems~\ref{thm:center_manifold} and~\ref{thm:ll_abraham}(b) do not apply. (Quantum electrodynamics already enters at the reduced Compton scale $\bar\lambda_C \approx 137\,r_e \gg \tfrac{2}{3}r_e$, so $\tfrac{2}{3}r_e$ marks the classical strict-integrated-DEC no-runaway radius floor rather than a universal classical-to-QED boundary.) Within each profile's strict-integrated-DEC non-grazing radius set (e.g.\ $R_\rho \in [r_e, 2r_e]$ for the shell; $R_\rho \in (1.2094\,r_e, 2r_e]\setminus\{R_\rho^{(n)}\}$ for $C_c^2$ $\rho_3$), the scaling diagnostic $\eta_{\mathrm{cl}}^2$ lies four to six orders of magnitude below the $14.5\text{--}30\%$ reported electron energy losses (and their $16\text{--}34\%$ semiclassical Gaunt-factor reduction $g(\chi_e/\sqrt{2})$ below classical LL).
  \item By contrast, evaluating the Gaussian-envelope laser benchmark via the standard cycle-averaged intensity integral (whose neglected fast-oscillatory carrier-phase correction is negligible for the multi-cycle $\tau_{\mathrm{FWHM}} = 42\text{--}45\,\mathrm{fs}$, $\lambda_0 = 800\,\mathrm{nm}$ pulses considered here), the Abraham effective-mass LL benchmark---substituting the frozen initial-velocity transverse mass $\mobs \mapsto m_0 + m_\perp^{\Abr}(\gamma_0)$ (Theorem~\ref{thm:ll_abraham}(d)) into the Di Piazza LL formula at $m_0 = \Ues$, where $f_{\mathrm{mass}} = (m_0 + m_\perp^{\Abr}(\gamma_0))/\mobs \approx 0.502\text{--}0.507$ at $\gamma_0 \sim 10^3$---over-predicts the radiation loss by $40\text{--}47$ percentage points ($52.7\%\text{--}82.8\%$ vs.\ $12.7\%\text{--}37.8\%$ LL and $14.5\%\text{--}30.0\%$ reported), illustrating the quantitative impact of ultra-relativistic inertia collapse.
\end{itemize}

\begin{table}[t]
\centering
\caption{Strong-field scaling diagnostic $\eta_{\mathrm{cl}}^2(r_e)$ and model comparisons on the published Astra Gemini parameters of Cole \emph{et al.}~\cite{Cole2018} (three inferred $a_0$ brackets for one reported $14.5\%$ energy drop) and Poder \emph{et al.}~\cite{Poder2018} (distinct shot~d observables: $20.0\%$ spectral-peak shift at $1.2\,\mathrm{GeV}$ and estimated $30.0\%$ loss at $2.0\,\mathrm{GeV}$, plus unattenuated vacuum focus). Here $\eta_{\mathrm{cl}}^2(r_e)$ is an asymptotic scaling order (without evaluating $C'_{\mathrm{pw}}$), scaling by $4\times$ at $R_\rho = 2r_e$; the final column shows the Abraham effective-mass LL benchmark at $m_0 = \Ues$.}
\label{tab:astra_gemini}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Operating Point & $\gamma_0$ & $a_0$ & $\chi_e$ & $\eta_{\mathrm{cl}}^2(r_e)$ & LL Loss & Rep.\ Obs. & Abraham Eff.-Mass ($m_0=\Ues$) \\
\midrule
Cole \emph{et al.} (LL-inferred)    & $1076$ & $9.0$  & $0.0588$ & $1.84\times 10^{-7}$ & $12.7\%$ & $14.5\%$ & $52.7\%$ ($+40.1$\,pp) \\
Cole \emph{et al.} (mean edge)      & $1076$ & $10.0$ & $0.0653$ & $2.27\times 10^{-7}$ & $15.2\%$ & $14.5\%$ & $57.9\%$ ($+42.7$\,pp) \\
Cole \emph{et al.} (max contour)    & $1076$ & $12.0$ & $0.0783$ & $3.27\times 10^{-7}$ & $20.5\%$ & $14.5\%$ & $66.5\%$ ($+46.0$\,pp) \\
Poder \emph{et al.} (shot d, peak)  & $2348$ & $10.0$ & $0.1424$ & $1.08\times 10^{-6}$ & $26.7\%$ & $20.0\%$ & $74.1\%$ ($+47.4$\,pp) \\
Poder \emph{et al.} (shot d, $2\,\mathrm{GeV}$) & $3914$ & $10.0$ & $0.2374$ & $3.00\times 10^{-6}$ & $37.8\%$ & $30.0\%$ & $82.8\%$ ($+45.0$\,pp) \\
Poder \emph{et al.} (vac.\ focus)   & $3914$ & $22.5$ & $0.5342$ & $1.52\times 10^{-5}$ & $75.5\%$ & ---      & $96.0\%$ ($+20.6$\,pp) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_astra_gemini_benchmark.pdf}
\caption{Astra Gemini laser--electron collision scaling benchmark (Cole \emph{et al.}~\cite{Cole2018} and Poder \emph{et al.}~\cite{Poder2018}, evaluated with the cycle-averaged Gaussian intensity integral). (a)~Reported fractional energy losses (Cole: single $14.5\%$ drop shown against three inferred $a_0$ brackets; Poder: $20.0\%$ peak shift at $1.2\,\mathrm{GeV}$ and estimated $30.0\%$ loss at $2.0\,\mathrm{GeV}$) versus semiclassical Gaunt reduction $g(\chi_e/\sqrt{2})$, covariant LL, and the Abraham effective-mass LL benchmark ($m_0 = \Ues$, overshooting by $+40\text{--}47$\,pp). (b)~Radius-vs.-scale separation showing the universal Corollary~\ref{cor:universal_radius} strict-DEC floor ($R_\rho < \tfrac{2}{3}r_e$ runaway for every profile; $R_\rho = \tfrac{2}{3}r_e$ critical $\mHF = 0$ exclusively for the spherical shell, while non-shell profiles are already runaway there; conditionally assigning $R_\rho \le 10^{-18}\,\mathrm{m}$ yields $m_0 \le -1407.9\,m_e$) versus profile-specific open DEC intervals minus discrete grazing radii (sufficient resonance-free upper cutoffs $1.2033\,r_e$ for $C_c^{1,1}$ $\rho_2$ and $1.3238\,r_e$ for $C_c^2$ $\rho_3$, with intermediate non-grazing radii such as $m_0/\Ues = 0.4$ also admissible; $R_\rho = r_e$ admissible for the shell and $R_\rho = 2r_e$ resonance-free for all three), where $\eta_{\mathrm{cl}}^2$ lies four to six orders of magnitude below the reported QED recoil.}
\label{fig:astra_gemini}
\end{figure}

\section{Discussion and Open Questions}
\label{sec:discussion}

Our results establish a complete closed-right-half-plane ($\overline{\C_+}$) linearized translational spectral theory, a conditional $C^1$ covariant slow-manifold reduction (for the cut-off system with $\rho_0 \in C_c^2(B_{R_\rho})$, strict integrated DEC $m_0 > \tfrac{1}{3}\Ues$, and $m_0 \notin \MBW(\rho_0)$ in a prescribed bounded $C^{1,1}$ history class, recovering exact un-cut-off coupled PDE--ODE solutions inside slow-field collars), and uniform-in-$\gamma$ slow-manifold Landau--Lifshitz tracking bounds (over $O(R_\rho/\eta)$ proper time for general $C^4$ collars, and over $O(R_\rho/\eta^2)$ for the relative light-front observable $h = k\cdot u$ in compactly supported $C_c^4$ plane waves under the canonical null collar, initial-frequency margin $\tfrac{1}{2}h_0 \le h_{\mathrm{in}} \le \tfrac{3}{4}h_0$, and duration restriction $\Delta\phi \le c_0 h_{\mathrm{in}} R_\rho/\eta^2$, as well as for $\gamma(\tau)$ in uniform magnetic fields) for the spinless Lorentz-covariant Fermi--Walker extended charge. Together, these upgrade Medina's~\cite{Medina2006} linearized cohesive-pressure threshold $\mHF = m_0 - \tfrac{1}{3}\Ues > 0$ into a unified linearized spectral, weighted Paley--Wiener resolvent, and conditional nonlinear slow-manifold theory. We conclude with three concrete open problems.

\begin{itemize}
  \item \textbf{Open Question 7.1 (Full nonlinear spinning center manifold).} Proposition~\ref{prop:spinning} proves absence of linearized rotational runaways for every $I_0 > 0$, whereas for nonzero spin $\bv{\Omega} \neq 0$ the $1/g$ factor in the rotational current, the $O(|\bv{\Omega}|^4)$ bare-inertia terms, and the Nodvik electromagnetic spin--orbit momentum $p^\mu_{\mathrm{N}}$ of~\cite{AppelKiessling2001} introduce quasilinear spin--acceleration coupling. Does a coupled 9-dimensional slow center manifold exist for the full spinning Nodvik--Appel--Kiessling system converging to the covariant Frenkel--Bargmann--Michel--Telegdi + Landau--Lifshitz equations?
  \item \textbf{Open Question 7.2 (Global Cauchy well-posedness and large-data caustic blow-up).} Theorem~\ref{thm:center_manifold}(b) establishes an a priori caustic-exclusion and causal-attraction estimate for existing $C^{1,1}$-spliced forward solutions with controlled orbit-long free-radiation forcing. Proving standalone global-in-time Cauchy existence and continuation directly from arbitrary small coupled 3+1D Maxwell--Lorentz initial data near $\mathcal{M}_\eta$---and conversely determining whether finite-energy large-data radiation pulses can drive a covariant Fermi--Walker charge to the foliation-caustic boundary $|\bv{\alpha}| R_\rho = 1$ in finite proper time---remains open.
  \item \textbf{Open Question 7.3 (Many-body relativistic extended-charge scattering).} Extending our covariant slow-manifold reduction to $N \ge 2$ mutually interacting extended charges would bridge the single-particle Dirac--Spohn derivation directly to recent retarded two-body Landau--Lifshitz modified-scattering theorems~\cite{Zou2026}.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}